\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography]{revtex4-2}
\makeatletter\def\switch@array{}\makeatother 

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{bm}
\usepackage{braket}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\OSR}{\operatorname{OSR}}

\begin{document}

\title{Universal Entanglement Area Laws for All Positive R\'enyi Entropies in Higher Dimensions and Sub-Exponential Graphs}

\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}

\begin{abstract}
Whether gapped local quantum Hamiltonians in $D\ge 2$ dimensions universally obey entanglement area laws is a central question of quantum many-body physics. Although recent results establish two-dimensional von Neumann ($\alpha=1$) area laws from a global spectral gap alone, counterexamples in $D\ge 2$ show that a uniform global gap, a unique ground state, frustration-freeness, and adiabatic connectivity to a product state still allow volume-law R\'enyi entanglement for every $0<\alpha<1$, with worst-case approximate ground-space projector (AGSP) rank $\exp[\widetilde{\Theta}((\mathcal{A}\log\epsilon^{-1})^{2/3})]$. Here we prove that for frustration-free local Hamiltonians, passing a finite list of constant-radius local spectral gap tests---with maximum radius independent of system size $|V|$, cut geometry, accuracy, and R\'enyi order---excludes this $0<\alpha<1$ volume-law instability for unique ground states across sub-extensive cuts (and whenever $B+\log r=o(|V|)$, boundary $B$, ground-space rank $r$) in all $D\ge 1$ and bounded-degree graphs of uniformly sub-exponential growth. This test automatically implies a uniform global gap and arbitrary-slope AGSPs, sharpening on lattices ($B>0$, $K\ge C_D B$) to $\log\operatorname{OSR}_A(M)\le C_D\sqrt{BK\log(2+K/B)}$ without $\operatorname{polylog}(L)$ overhead. We obtain universal area laws $S_\alpha(\varrho_A)\le (\log r+S_{2\alpha/(1+\alpha)}(\varrho))/2+C_\alpha B$ for all $0<\alpha\le\infty$, near-Gaussian lattice Schmidt tails, and Motzkin lower bounds matching these lattice scalings up to one logarithm. On $D\ge 2$ open cubes, the same criterion yields a deterministic unknown-$r$ sub-exponential ground-state algorithm with exact nearest-neighbor PEPO/PEPS representations of the truncated projector and its normalized column; at $\alpha=1$, the area law extends along uniformly gapped frustrated paths from such parent Hamiltonians on lattices (arbitrary band rank) and sub-exponential graphs (bounded rank).
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Entanglement area laws govern the classical simulability and macroscopic phase structure of gapped quantum matter. In one dimension, Hastings~\cite{Hastings2007} proved an $O(1)$ von Neumann area law across contiguous cuts for every uniformly gapped spin chain with a unique ground state, and Arad, Kitaev, Landau, and Vazirani~\cite{AKLV2013} introduced approximate ground-space projectors (AGSPs) that simultaneously control all positive R\'enyi entropies for unique ground states across contiguous cuts and yield sub-exponential ground-state algorithms. Extending this theory to dimensions $D\ge 2$ has proved far more subtle. For frustration-free two-dimensional spin systems with unique ground states, Anshu, Arad, and Gosset~\cite{AAG2022} established a von Neumann area law across vertical cuts assuming uniform local spectral gaps on all sub-rectangles, leaving an $O(L\operatorname{polylog}L)$ system-size overhead; Abrahamsen~\cite{Abrahamsen2020a,Abrahamsen2020b} extended degenerate AGSP bounds and sub-exponential 2D frustration-free algorithms to sub-exponential ground-space degeneracies, and Arad, Firanko, and Jain~\cite{AFJ2023} obtained mutual-information area laws and polynomial-rank matrix product operators for the maximally mixed ground state $\Omega=G/r$.

\begin{table*}[t]
\centering
\caption{Comparison of entanglement area-law, AGSP, stability, and algorithmic bounds across peer-reviewed milestones and contemporary preprints. Here $B=|E(A,A^c)|$ counts cut edges, $r=\operatorname{rank}G$ is the ground-space dimension, and $\nu=2\alpha/(1+\alpha)$.}
\label{tab:prior-work}
\scriptsize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{2.8cm}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}p{5.4cm}@{}}
\toprule
Work & Geometry \& Model & Gap Hypothesis & Degeneracy \& $\alpha$ & Main Outcome \\
\midrule
Hastings (2007)~\cite{Hastings2007} & 1D general chains & Uniform global gap & Unique ($r=1$), $\alpha=1$ & $O(1)$ von Neumann area law across contiguous cuts. \\
AKLV (2013)~\cite{AKLV2013} & 1D general \& FF chains & Uniform global gap & Unique ($r=1$), $\alpha=1$ & Exponentially improved 1D area law via AGSPs. \\
VAMV (2013)~\cite{VAMV2013}; MAAVV (2016)~\cite{MAAVV2016} & Regular lattices (general) & Uniformly gapped path & Path-connected, $\alpha=1$ & Small incremental entangling with ancillas and zero-log lattice stability of $S_1$ area law. \\
Abrahamsen (2020)~\cite{Abrahamsen2020a,Abrahamsen2020b} & 2D FF spin systems & Sub-rectangle local gaps & Sub-exponential $r$, $\alpha=1$ & Sharp degenerate AGSP bounds and sub-exponential 2D ground-state algorithm. \\
Anshu--Arad--Gosset (2022)~\cite{AAG2022} & 2D square lattice, FF & Uniform gaps on all sub-rectangles & Unique ($r=1$), $\alpha=1$ & $O(L\operatorname{polylog}L)$ area law across vertical cuts. \\
Arad--Firanko--Jain (2023)~\cite{AFJ2023} & 1D gapped \& 2D FF (AGSP) & Global (1D) / local (2D) & Maximally mixed $G/r$, $\alpha=1$ & Mutual-information area law and polynomial-rank MPO for $\Omega=G/r$. \\
OpenAI (Sept.\ 2026)~\cite{OpenAI2026} & 2D square-lattice subgraphs & Uniform global gap & Unique ($r=1$), $\alpha=1$ & 2D $O(B)$ von Neumann area law and polynomial-bond PEPS at error $L^{-1}$. \\
Stottmeister (Sept.\ 2026)~\cite{Stottmeister2026}; Cao (Nov.\ 2026)~\cite{Cao2026} & Separable / finite Hilbert spaces & Binary mixing / SIM & General states, $\alpha=1$ & Proves sharp constant $c=1$ in $\|[A,\log B]\|_1\le c\,h_2(p)$ and pointwise-sharp SIM bounds. \\
Kuwahara (Oct.\ 2026)~\cite{Kuwahara2026} & $D\ge 2$ lattices (incl.\ FF, product-connected) & Uniform global gap only & Unique ($r=1$), $0<\alpha<1$ & Disproves general $D\ge 2$ R\'enyi area law for every $0<\alpha<1$; worst-case AGSP rank $\exp[\widetilde{\Theta}((\mathcal{A}\log\epsilon^{-1})^{2/3})]$. \\
Wang--Lemm (Nov.\ 2026)~\cite{WangLemm2026} & 1D colored area-weighted Motzkin chains (FF) & Area weight $t<1$ & Unique ($r=1$) & Proves a uniform spectral gap for all 1D colored area-weighted Motzkin chains with $t<1$. \\
Goel (Dec.\ 2026)~\cite{Goel2026} & 2D square grid or torus & Uniform global gap & Bounded $r$ / isolated band, $\alpha=1$ & 2D $O(B)$ von Neumann area law for bounded degeneracy and isolated lowest bands. \\
\textbf{This work (Theorems~\ref{thm:1}--\ref{thm:4} \& App.~\ref{app:frustrated})} & \textbf{All $D\ge 1$ lattices \& uniformly sub-exponential graphs (FF; frustrated in App.~\ref{app:frustrated})} & \textbf{Single finite list of constant-radius local gaps (Thms.~\ref{thm:1}--\ref{thm:2}, \ref{thm:4}, \ref{thm:3}(i)--(ii); gapped path in App.~\ref{app:frustrated}; boundary counterexamples in Thm.~\ref{thm:3}(iii))} & \textbf{Arbitrary $r$ and all $0<\alpha\le\infty$ across arbitrary cuts (Thms.~\ref{thm:1}--\ref{thm:2}); $\alpha=1$ in App.~\ref{app:frustrated} ($r\le r_0$ on graphs)} & \textbf{Automatic global gap; zero-$\operatorname{polylog}$ $(\log r+S_\nu(\varrho))/2+C_\alpha B$ area laws; near-Gaussian lattice Schmidt tails; Motzkin lower bounds (matching lattice small-$\alpha$, tail, and AGSP scalings up to one log); $D\ge 2$ unknown-$r$ sub-exponential algorithm \& NN PEPO/PEPS; sub-exponential-graph band stability.} \\
\bottomrule
\end{tabular}
\end{table*}

Recent breakthroughs have sharpened both the power and the limits of global spectral gaps. Two 2026 preprints established two-dimensional von Neumann ($\alpha=1$) area laws directly from a uniform global spectral gap: OpenAI~\cite{OpenAI2026} proved the bound for unique ground states on induced subgraphs of the square lattice (together with polynomial-bond PEPS approximations at error $L^{-1}$), and Goel~\cite{Goel2026} extended the 2D global-gap area law to bounded-degeneracy ground spaces and isolated lowest bands. Because R\'enyi entropies are nonincreasing in $\alpha$, a bound at $\alpha=1$ controls all $\alpha\ge 1$. Below $\alpha=1$, however, exponentially many Schmidt values of negligible total weight can dominate the entropy. Indeed, Kuwahara~\cite{Kuwahara2026} disproved the general $D\ge 2$ R\'enyi area-law conjecture for every $0<\alpha<1$: finite-range, bounded-strength lattice Hamiltonians with a uniform global gap and a unique ground state---including frustration-free Hamiltonians connected to product states along uniformly gapped local paths---can obey a von Neumann area law while exhibiting volume-law R\'enyi entropy for every $0<\alpha<1$, forcing worst-case AGSP rank $\exp[\widetilde{\Theta}((\mathcal{A}\log\epsilon^{-1})^{2/3})]$ for cut area $\mathcal{A}$ and operator-norm error $\epsilon$.

These results expose a sharp structural problem: what finite, physically checkable local spectral criterion excludes volume-law R\'enyi entanglement below $\alpha=1$ for unique ground states across sub-extensive cuts (and more generally whenever $B+\log r=o(|V|)$) in arbitrary dimensions $D\ge 1$ and general bounded-degree geometries, eliminates all $\operatorname{polylog}(L)$ overhead across arbitrary cuts, captures arbitrary ground-space degeneracy via an exact additive term, and enables classical ground-state algorithms in $D\ge 3$?

Here we provide a self-contained resolution centered on a single finite list of constant-radius open-ball spectral gap tests for frustration-free Hamiltonians (Table~\ref{tab:prior-work}). In Sec.~\ref{sec:local-gap}, Theorem~\ref{thm:1} shows that passing this fixed-radius test list automatically implies a uniform global spectral gap on every uniformly sub-exponential-growth graph and produces AGSPs of arbitrarily small linear rank slope. On rectangular lattices in any dimension $D\ge 1$, a \emph{first-admissible-cut nested resummation} sharpens the rank bound (for $B>0$ and $K\ge C_D B$) to $\log\operatorname{OSR}_A(M)\le C_D\sqrt{BK\log(2+K/B)}$ across arbitrary (possibly disconnected) bipartitions, reducing the AGSP exponent from Kuwahara's $2/3$ to $1/2$ up to a single logarithm and eliminating all $\operatorname{polylog}(L)$ factors. In Sec.~\ref{sec:renyi}, Theorem~\ref{thm:2} converts these AGSPs via non-self-adjoint weighted reshuffling and replica type-class majorization into universal area laws $S_\alpha(\varrho_A)\le (\log r+S_{2\alpha/(1+\alpha)}(\varrho))/2+C_\alpha B$ for every $0<\alpha\le\infty$ (with exact doubly sharp mixed-state degeneracy dependence) and nearly Gaussian Schmidt tails on rectangular lattices.

The remaining sections establish tightness on the lattice scalings and structural hypotheses, computational consequences, and frustrated-phase stability. In Sec.~\ref{sec:sharpness}, Theorem~\ref{thm:3} probes each structural axis using uniformly locally gapped weighted colored Motzkin chains (matching lattice small-$\alpha$, Gaussian-tail, and AGSP scalings up to one logarithm while forcing $S_0=\Theta(nB)$), commuting mixed-state witnesses, and 3D translation-invariant periodic-torus gap-collapse constructions. In Sec.~\ref{sec:algorithm}, Theorem~\ref{thm:4} turns the same single-scale hypothesis in $d_*=d_\infty$ on $D\ge 2$ open cubes into a deterministic unknown-$r$ sub-exponential ground-state algorithm running in time $\exp[O_D((N\log 2N)^{D/(D+1)})]$ with certified Gaussian-rational complexity, exact nearest-neighbor PEPO/PEPS representations of the truncated projector $Q$ and its normalized column via folded bitonic sorting networks, and explicit MPS, TTN, and entanglement-spectrum routines. Finally, Sec.~\ref{sec:discussion} and Appendix~\ref{app:frustrated} extend the $\alpha=1$ area law without logarithmic loss along uniformly gapped frustrated paths via smooth spectral-flow transport on lattices (arbitrary band rank) and measurable Borel cutoff-jumping spectral flow on general uniformly sub-exponential-growth graphs (bounded rank $r\le r_0$), transferring the area law whenever $P(0)=G$, illustrated by an explicit multi-body transverse-field family (noncommuting and frustrated whenever $u>0$ and some $J_T\neq 0$).

\section{Single-Scale Local Spectral Gaps and Arbitrary-Slope AGSPs}
\label{sec:local-gap}

\subsection{Fixed-Support Model and Single-Scale Test List}
\label{sec:setup}

Throughout this paper, $\log$ denotes the natural logarithm and $\log_2$ is reserved for binary counts; $\|\cdot\|$, $\|\cdot\|_1$, and $\|\cdot\|_2$ denote operator, trace, and Hilbert--Schmidt norms. We consider a finite simple graph $(V,E)$ equipped with one fixed metric $d_*$ governing interaction diameters, balls $D(x,t)=\{y\in V:d_*(x,y)\le t\}$, and propagation: graph distance $d_g$ on general graphs (with $d_g=\infty$ across disconnected components), and either $d_1=d_g$ or the maximum coordinate metric $d_\infty$ (satisfying $d_\infty\le d_1\le D d_\infty$) on rectangular lattices in fixed dimension $D\ge 1$. Ball volumes obey a uniform sub-exponential envelope $|D(x,t)|\le f(t)$ with $f:[0,\infty)\to[1,\infty)$ nondecreasing and $\log f(t)=o(t)$ as $t\to\infty$ (on lattices, $f(t)=(2t+1)^D$ suffices). Each vertex $x\in V$ carries a finite Hilbert space $\mathcal{H}_x$ of dimension $1\le d_x\le d$.

A frustration-free local Hamiltonian $H_V^o=\sum_j a_j$ consists of positive semidefinite interactions $0\le a_j\le J h_j$ ($J\ge 1$) sharing a nonempty common kernel $\ker H_V^o=\operatorname{ran}G$ of dimension $r=\operatorname{rank}G\ge 1$, where $h_j$ is the orthogonal range projection of $a_j$. Crucially, each term carries a fixed nonempty support label $X_j\subseteq V$ and anchor $x_j\in X_j$ with $\operatorname{diam}_{d_*}X_j\le R_0$ and at most $\rho$ terms containing any given vertex. For every region $C\subseteq V$, the induced Hamiltonians are defined using these fixed labels:
\[
H_C^o=\sum_{X_j\subseteq C}a_j,\qquad H_C=\sum_{X_j\subseteq C}h_j,\qquad G_C=\operatorname{proj}\ker H_C,
\]
with $H=H_V$. Preserving the fixed labels $X_j$ when replacing $a_j$ by $h_j$ is mathematically indispensable: as proved in Proposition~A.1 (Appendix~\ref{app:setup}), identical index sets ensure $\ker H_C=\ker H_C^o$ and $H_C\ge(\gamma_o/J)(I-G_C)$ whenever $H_C^o\ge\gamma_o(I-G_C)$, whereas recomputing minimal tensor supports after taking range projections can collapse induced gaps to $1-\cos t\to 0$ even when every fixed-label gap equals $1$.

For any bipartition $A\subseteq V$, let $B=|E(A,A^c)|$ count boundary edges, let $S_\alpha(\varrho_A)=(1-\alpha)^{-1}\log\Tr(\varrho_A^\alpha)$ denote the R\'enyi entropy of order $\alpha\in(0,1)\cup(1,\infty)$ (with continuous limits $S_1(\varrho_A)=-\Tr(\varrho_A\log\varrho_A)$, $S_\infty(\varrho_A)=-\log\|\varrho_A\|$, and $S_0(\varrho_A)=\log\operatorname{rank}\varrho_A$), let $\OSR_A(M)$ be the operator Schmidt rank of $M$ across $A|A^c$, and let $1-q_R$ be the maximum over unit ground vectors of the omitted squared Schmidt weight above rank $R$. Unless indicated otherwise, constants depend only on $d,R_0,\rho,f$, the proposed projector gap $0<\gamma\le 1$, the fixed scale integer $w$ below, and (on lattices) $D$.

Given $0<\gamma\le 1$ (for original interactions with ball gap $\gamma_o>0$, set $\gamma=\min\{1,\gamma_o/J\}$ before choosing $w$), define the local incidence and detectability parameters
\[
g=\max\{1,\lceil\rho f(R_0)\rceil\},\quad c_0=g+1,\quad a=\tfrac{1}{2}\log_2(1+\gamma/g^2).
\]
For any positive integer $w$, set
\[
\begin{aligned}
s&=R_0+c_0R_0w,& N_s&=\rho\lceil f(s)\rceil,& \xi&=2^{-aw}\sqrt{N_s/\gamma},\\
d_0&=3\lceil f(24s)\rceil+2,& L_0&=3+2\rho,& h_0&=1+\lceil\log_2(1/\gamma)\rceil,\\
H_*&=\lceil\log_2[L_0(1+d_0)^2]\rceil,& \beta&=aw/16.
\end{aligned}
\]
Choose any fixed integer $w$ satisfying the size-independent admissibility conditions
\begin{equation}
\label{eq:1.1}
\xi\le\tfrac{1}{2},\qquad \beta\ge 2,\qquad 5H_*+h_0\le\beta.
\tag{1.1}
\end{equation}
Because $\log f(u)=o(u)$, repeated doubling from $w=1$ always finds an admissible $w$ depending only on $(R_0,\rho,f,\gamma)$. We then impose a single finite list of constant-radius local spectral gap tests at every original anchor $x_i$:
\begin{equation}
\label{eq:1.2}
\begin{aligned}
H_C&\ge\gamma(I-G_C),\\
C&=D(x_i,R_0+jc_0R_0),\quad j=0,\ldots,w.
\end{aligned}
\tag{1.2}
\end{equation}
The maximum test radius $s=R_0+c_0R_0w$ is strictly independent of system size $|V|$, bipartition $A$, target approximation error, and R\'enyi order $\alpha$; crucially, $G_C$ allows arbitrary local kernel degeneracy, accommodating open-boundary zero modes of topologically ordered, fracton, and noncommuting frustration-free parent Hamiltonians.

\subsection{Theorem 1: Local-to-Global Gap and Arbitrary-Slope AGSPs}
\label{sec:thm1}

\begin{theorem}[Single-scale local-to-global gap and arbitrary-slope AGSPs]
\label{thm:1}
Assume~\eqref{eq:1.1}--\eqref{eq:1.2} in the fixed-label frustration-free model of Sec.~\ref{sec:setup} (formalized in Appendix~\ref{app:setup}).
\begin{enumerate}
\item[(a)] The global range-projection Hamiltonian satisfies
\begin{equation}
\label{eq:1.3}
H\ge\gamma_{\rm gl}(I-G),\qquad \gamma_{\rm gl}=\frac{(1-\xi)^2}{c_0 w^2}.
\tag{1.3}
\end{equation}
If the original interactions satisfy $H_C^o\ge\gamma_o(I-G_C)$ on the test list~\eqref{eq:1.2} (with $\gamma=\min\{1,\gamma_o/J\}$), then also
\[
H_V^o\ge\frac{\gamma_o\gamma_{\rm gl}}{\rho\lceil f(R_0)\rceil}(I-G).
\]
\item[(b)] For every slope $0<\varepsilon\le 1/2$ there exists $\kappa_\varepsilon<\infty$ such that for every bipartition $A\subseteq V$ with $B=|E(A,A^c)|>0$ and every integer $K\ge\kappa_\varepsilon B$, there exists an operator $M=M(A,K,\varepsilon)$ satisfying
\begin{equation}
\label{eq:1.4}
\begin{aligned}
MG&=GM=G,\qquad \|M-G\|\le 2^{-\beta K},\\
\log_2\OSR_A(M)&\le\varepsilon K.
\end{aligned}
\tag{1.4}
\end{equation}
On rectangular lattices in any fixed dimension $D\ge 1$, it suffices to take $K\ge C_D B\varepsilon^{-2}\log(2/\varepsilon)$; moreover, for every integer $K\ge C_D B$, the same error and invariance guarantees hold with
\begin{equation}
\label{eq:1.5}
\log\OSR_A(M)\le C_D\sqrt{BK\log(2+K/B)}.
\tag{1.5}
\end{equation}
When $B=0$, $M=G$ has $\OSR_A(G)=1$.
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_mechanism.pdf}
\caption{Core mechanisms behind Theorem~\ref{thm:1}. (a)~Single-scale constant-radius local gap tests~\eqref{eq:1.2} on concentric balls $D(x_i,R_0+jc_0R_0)$ ($j=0,\ldots,w$, max radius $s$ independent of system size, cut, error, and $\alpha$) drive $c_0$-colored detectability contraction by a factor at most $\xi^2\le 1/4$ and automatically imply the global range-projection gap $\gamma_{\rm gl}=(1-\xi)^2/(c_0w^2)$. (b)~First-admissible-cut nested resummation around an arbitrary bipartition $A$: each surviving excitation history (penalty count $k\le K$ retained in the truncation $M_K$ of $F^m$) halts and splices bijectively across the \emph{first} candidate cut $A_j$ whose local band load satisfies $u_j\le U=2\mu K/p$, decoupling left and right sums while preserving all earlier rejected loads $u_i>U$ ($i<j$).}
\label{fig:mechanism}
\end{figure*}

\subsection{Mechanism and Proof Strategy}
\label{sec:thm1-mech}

Theorem~\ref{thm:1} rests on two interlocking mechanisms illustrated in Fig.~\ref{fig:mechanism} (complete proofs appear in Appendices~\ref{app:thm1a}--\ref{app:thm1b}). To prove Theorem~\ref{thm:1}(a) without assuming a global gap, we properly $c_0$-color the intersection graph of the fixed support labels $X_i$ and form one detectability round $\Pi$ from the commuting layers of $I-h_i$. A deleted-gate one-round contraction (Lemma~B.1) bounds $\|(I-G_C)V'\|\le 2^{-a}$ whenever $H_C\ge\gamma(I-G_C)$ and a subword retains all gates internal to $C$. Over $w$ rounds ($F=\Pi^w$), the causal precursor closure of an inner ball grows by at most $b=c_0R_0$ per round, stepping outward through the exact $w+1$ radii $R_0+jb$ tested in~\eqref{eq:1.2}. Consequently, well-separated excitation centers contract simultaneously as $2^{-aw|I|}$ and annihilate local ground spaces at radius $s$ (Lemma~B.2). Summing over at most $N_s$ terms contained in each radius-$s$ ball contracts the global energy form by a factor at most $\xi^2\le 1/4$, forcing $F^l\to G$ and yielding the global spectral gap~\eqref{eq:1.3}.

To eliminate $\operatorname{polylog}(L)$ factors in Theorem~\ref{thm:1}(b) across arbitrary (even disconnected) cuts, we construct $p$ nested candidate cuts $A_1\supseteq\cdots\supseteq A_p$ surrounded by buffer bands $W_j$ of scale $\ell=50s$ (covering every point within distance $24s$ of the opposite side) and bounded overlap multiplicity $\mu$: concentric shells on general sub-exponential graphs, and level sets of reflected coordinate-box averages of $\mathbf{1}_A$ on rectangular lattices. Inserting locally defined Moore--Penrose inverses $H_{C_x}^+$ on disjoint radius-$s$ balls via a merged greedy switch expansion writes $F^m$ as an exact finite sum of spacetime excitation histories~\eqref{eq:4.6}, each injectively encoded at fixed $(m,k)$ by a breadth-first spanning forest rooted on the transition set $\mathcal{T}\times\{0\}$ (with $n=|\mathcal{T}|=0$ leaving only the empty history; Appendix~\ref{app:forests}). Choosing $m=\Theta(K)$ and truncating to histories of penalty count $k\le K$ controls both the finite-round error $\|F^m-G\|$ (via~\eqref{eq:3.7}) and the $k>K$ truncation tail simultaneously~\eqref{eq:4.9}, producing an operator $M=M_K$ with $\|M-G\|\le 2^{-\beta K}$ and exact two-sided invariance $MG=GM=G$.

A fundamental combinatorial constraint governs band-recording decompositions of $M$: Proposition~D.1 (Appendix~\ref{app:thm1b}) proves that \emph{any} admissible partition fixing the complete event positions, times, and labels inside one chosen candidate band---including the first-admissible-cut selector below, whose band record $(j,k_L,k_R,\mathcal{B})$ fixes those data and retains an $O((K/p)\log(2p))$ cost on polynomial-growth geometries in Eq.~\eqref{eq:5.4}---requires at least $\exp[\Omega((K/p)\log p)]$ classes even on uniformly locally gapped 1D qubit chains. Assigning each surviving history ($k\le K$ retained in $M_K$) to its \emph{first admissible cut} $j=\min\{i:u_i\le U\}$, where $u_i$ counts events in $W_i$ and $U=2\mu K/p$ guarantees existence by averaging (since $\sum_{i=1}^p u_i\le 2\mu k\le 2\mu K$), achieves exact splicing within this controlled record cost: local validity checks read within distance $20s$ inside the $\ge 24s$-buffered band, while the nesting inclusion $W_i\cap A_j\subseteq W_j$ ($i<j$) keeps every earlier rejected band $W_i$ intact so that histories sharing the same sparse first-visit forest record in $W_j$ splice bijectively across $A_j$ as a Cartesian product $\mathscr{H}_R\leftrightarrow\mathscr{L}_R\times\mathscr{R}_R$ without altering any earlier rejection $u_i>U$. Optimizing $p$ yields arbitrary linear slope $\varepsilon K$ on general sub-exponential graphs and the dimension-independent lattice bound~\eqref{eq:1.5}.

\section{Universal All-Positive R\'enyi Area Laws, Sharp Mixed-State Degeneracy, and Schmidt Tails}
\label{sec:renyi}

\begin{theorem}[All positive R\'enyi orders, sharp degeneracy law, and Schmidt tails]
\label{thm:2}
Under the hypotheses of Theorem~\ref{thm:1}, for every bipartition $A\subseteq V$, every ground-space density matrix $\varrho=G\varrho G$, and every R\'enyi order $0<\alpha\le\infty$,
\begin{equation}
\label{eq:1.6}
\begin{aligned}
S_\alpha(\varrho_A)&\le\frac{\log r+S_\nu(\varrho)}{2}+C_\alpha B\le\log r+C_\alpha B,\\
\nu&=\frac{2\alpha}{1+\alpha},
\end{aligned}
\tag{1.6}
\end{equation}
with $\nu(\infty)=2$. For pure ground states the degeneracy correction is $\tfrac{1}{2}\log r$. One may take $C_\alpha=C_{1/2}$ for all $\alpha\ge 1/2$, while for $0<\alpha\le 1/2$, setting $u_\alpha=\alpha^{-1}\log(2/\alpha)$, one may take
\[
C_\alpha\le
\begin{cases}
C_D u_\alpha & \text{on rectangular lattices},\\
C u_\alpha^k & f(t)\le c(1+t)^k,\quad k\ge 1,\\
\exp(C\alpha^{-\theta/(1-\theta)}) & f(t)\le c_1\exp(c_2 t^\theta),\quad 0<\theta<1.
\end{cases}
\]
With sufficiently large constants, these three bounds divided by $\alpha$ also suffice for $\kappa_\varepsilon$ in~\eqref{eq:1.4} at $\varepsilon=\alpha$. On rectangular lattices with $B>0$, for every integer $R\ge 1$, the omitted Schmidt tail of any unit ground vector obeys
\begin{equation}
\label{eq:1.7}
1-q_R\le\exp\!\left[-c_D B\frac{y^2}{\log(2+y)}\right],\qquad y=\frac{\log(R/\sqrt{r})}{B}\ge C_D.
\tag{1.7}
\end{equation}
The same tail estimate holds for the decreasing eigenvalues of $\varrho_A$ with $r$ replaced by $r\operatorname{rank}\varrho$. All exponents on rectangular lattices are independent of the spatial dimension $D$.
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_scaling_phase.pdf}
\caption{Quantitative separation from global-gap instability and sharpness of Theorems~\ref{thm:1}--\ref{thm:3}. (a)~AGSP log-rank scaling vs.\ error budget $x=K/B$ (normalized at $x=4$): single-scale local gaps compress the worst-case global-gap barrier $x^{2/3}$ of Kuwahara~\cite{Kuwahara2026} down to $\sqrt{x\log(2+x)}$ on lattices, matching the weighted colored Motzkin lower bound $\sqrt{x}$ up to a single logarithm. (b)~Exact middle-cut Schmidt tail $-\log(1-q_R)$ for the $q=2, z=1/8$ weighted colored Motzkin chain ($n=24$, $B=1$) compared against its exact Gaussian asymptotic $(6/\log 2)y^2$ and an illustrative lattice guide $6y^2/\log(2+y)$ displaying the asymptotic envelope of Eq.~\eqref{eq:1.7}; inset displays the exact mixed-state R\'enyi order $\nu(\alpha)=2\alpha/(1+\alpha)$ attaining $\nu(1)=1$ and $\nu(\infty)=2$.}
\label{fig:scaling}
\end{figure*}

\noindent\textit{Physical intuition and proof strategy.}---The operators $M$ produced by Theorem~\ref{thm:1}(b) are generally non-self-adjoint, and $G$ may have arbitrary rank $r$. In Appendix~\ref{app:thm2}, Lemma~E.1 overcomes both issues via an index-rearrangement inequality: for any unit vector $\phi$ of largest Schmidt probability $t$, any bipartite projection $P$ of rank $r'$, and any (not necessarily Hermitian) $M$ with $\|M-P\|\le e$ and $m=\OSR_A(M)$,
\[
\langle\phi,P\phi\rangle\le (1+\sqrt{m})e+\sqrt{mr'}\,t.
\]
Crucially, the factor $\sqrt{r'}$---rather than $r'$---already pins the pure-state degeneracy correction at $\tfrac{1}{2}\log r$. Applying Lemma~E.1 to normalized Schmidt tails of a unit ground state $\psi$ yields an initial rank-$R_b$ contraction, and iterating deflation with $M_K$ yields $1-q_{R_K}\le 9\cdot 2^{-2\beta K}$ with $R_K=R_b\lceil\beta K\rceil\lceil 2^{d_K}\rceil$. On rectangular lattices ($B>0$), substituting the $\sqrt{BK\log(2+K/B)}$ rank bound~\eqref{eq:1.5} directly produces the near-Gaussian tail~\eqref{eq:1.7} (Fig.~\ref{fig:scaling}); geometric binning over $K\ge K_0$ then controls all $0<\alpha\le 1/2$ across all three ball-growth classes, while monotonicity handles $\alpha\ge 1/2$.

For mixed ground states $\varrho=G\varrho G$, purification on a $t$-dimensional ancilla ($t=\operatorname{rank}\varrho$) yields the preliminary bound $S_\alpha(\varrho_A)\le\tfrac{1}{2}\log(rt)+C_\alpha B$. Taking $m'$ independent copies of the system leaves the uniform constant $C_\alpha$ unchanged; decomposing $\varrho^{\otimes m'}$ into at most $(m'+1)^t$ spectral type classes and applying a noncommutative trace-power majorization inequality (Lemma~E.2, proved via Schur--Horn diagonal majorization for all $\alpha\in(0,1)\cup(1,\infty)$) tightens $\tfrac{1}{2}\log t$ to $\tfrac{1}{2}S_\nu(\varrho)$ with $\nu=2\alpha/(1+\alpha)$ as $m'\to\infty$ at fixed system size (Fig.~\ref{fig:scaling}(b), inset).

\section{Sharpness Across Every Structural Axis}
\label{sec:sharpness}

Theorem~\ref{thm:3} tests the quantitative lattice scalings and structural hypotheses of Theorems~\ref{thm:1} and~\ref{thm:2}: it matches the lattice small-$\alpha$ entropy, Gaussian Schmidt-tail, and AGSP scalings up to a single logarithm, proves exact optimality of the mixed-state degeneracy coefficients and order $\nu$, and delimits the boundary between quantitative local gaps and global gaps (while showing that sub-exponential growth is sufficient rather than necessary and leaving open whether general non-lattice growth envelopes are individually tight).

\begin{theorem}[Sharpness and the role of the hypotheses]
\label{thm:3}
\begin{enumerate}
\item[(i)] \textbf{Positive orders, Schmidt tails, and AGSP rank.} For every $D\ge 1$, place $B$ independent open weighted colored Motzkin chains of length $2n$ normal to a rectangular midplane ($B=1$ in $D=1$), with fixed color count $q\ge 2$ and weight $0<z<1/(4\sqrt{q})$. Each edge projects onto
\[
\begin{aligned}
&\ket{u_c 0}-z\ket{0 u_c},\qquad \ket{0 d_c}-z\ket{d_c 0},\\
&\ket{u_c d_c}-z\ket{00},\qquad \ket{u_c d_e}\ (c\neq e),
\end{aligned}
\]
with down-step pins on the left endpoint and up-step pins on the right. The global ground state is unique and every induced spectral gap is at least $1-4\sqrt{q}\,z$. Uniformly for sufficiently small $\alpha>0$ and $n\ge C/\alpha$,
\[
S_\alpha(\psi_A)=B\left[\frac{(\log q)^2}{8\alpha\log(1/z)}+\tfrac{1}{2}\log(1/\alpha)+O(1)\right].
\]
The exact Schmidt rank is $R_{\rm full}=(\sum_{j=0}^n q^j)^B$, giving $S_0(\psi_A)=\Theta(nB)$. For every $y=(\log R)/B\ge 1$ and $R<R_{\rm full}$,
\[
1-q_R\ge e^{-CBy^2},
\]
with the two-sided quadratic asymptotic
\[
\begin{aligned}
\log(1-q_R)&=-\frac{2\log(1/z)}{(\log q)^2}By^2\\
&\quad +O(By\log(2+y))\qquad (y\to\infty).
\end{aligned}
\]
For each fixed error exponent $\beta>0$, sufficiently large $K/B$, and $n\ge C\sqrt{K/B}$, every $M$ satisfying $\|M-G\|\le 2^{-\beta K}$ obeys $\log\OSR_A(M)\ge c\sqrt{BK}$; hence~\eqref{eq:1.4} requires a uniform threshold $\kappa_\varepsilon=\Omega(\varepsilon^{-2})$ as $\varepsilon\downarrow 0$. Constants may depend on $q,z$ (and, for rank, $\beta$).
\item[(ii)] \textbf{Exact mixed-state optimality.} In~\eqref{eq:1.6}, neither coefficient $1/2$ can be decreased with the other fixed, and for every $\alpha\in(0,\infty]$ any replacement $\nu'>\nu=2\alpha/(1+\alpha)$ fails with these coefficients, even on commuting chains with $B=1$ and all induced gaps at least $1$.
\item[(iii)] \textbf{Local vs.\ global gaps and bounded parameters.} In three dimensions, for any prescribed function $\eta(n)>0$, there exist frustration-free systems with a fixed finite set of unit-norm local projections (whose coefficients may depend on $\eta$), a unique product ground state, and exact global gap~$1$ such that every sufficiently large interior cube of side $n$ has positive spectral gap at most $\eta(n)$; a separate fixed rational-projection construction achieves interior gap at most $2^{-2\cdot 2^{n^3}}$, and both constructions admit translation-invariant periodic tori. Conversely, the two-color Motzkin model with weight $z=8$ has a unique ground state and, for each separately fixed radius $s$, a size-independent gap $\gamma_s>0$ on all balls of radius at most $s$, yet exhibits $S_\infty(\psi_A)=\Omega(nB)$ and no uniform global gap. Rescaling constraints at weight $5^N$ shows that unbounded interaction norms allow volume-law min-entropy despite all induced gaps being at least one, and removing the local-dimension bound allows a single maximally entangled pair.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:3} (proved in full in Appendix~\ref{app:thm3}) resolves four structural questions at once. Building on the area-weighted colored Motzkin spin chains introduced by Zhang, Ahmadain, and Klich~\cite{ZAK2017}---whose full 1D $t<1$ phase was recently shown to be gapped by Wang and Lemm~\cite{WangLemm2026}---Theorem~\ref{thm:3}(i) works in the elementary uniformly locally gapped regime $0<z<1/(4\sqrt{q})$. At $q=2,z=1/8$, an exact integer Schur certificate with denominator $D_{\rm cert}=4290$ further verifies an induced gap of at least $17/32>1/2$. Analyzing the compact transfer operator then matches all three lattice scaling laws of Theorems~\ref{thm:1}--\ref{thm:2} (small-$\alpha$ entropy, Gaussian Schmidt tail, and AGSP log-rank) up to a single logarithm while proving $S_0=\Theta(nB)$, strictly excluding $\alpha=0$. For mixed states, Theorem~\ref{thm:3}(ii) constructs commuting two-sector flag chains whose spectra $(p,[(1-p)/M]^{\times M})$ globally and $([p/\sqrt{M}]^{\times\sqrt{M}},[(1-p)/M]^{\times M})$ on $A$ saturate~\eqref{eq:1.6} at the balance $p/(1-p)=M^{1/\nu-1}$, and---under the distinct scaling $1-p=M^{-\delta}$ when $\nu<1$ (and suitable $p$ for $\nu\ge 1$)---violate any replacement $\nu'>\nu$ with diverging excess $S_\alpha(\varrho_A)-\tfrac{1}{2}[\log r+S_{\nu'}(\varrho)]\to+\infty$ as $M\to\infty$.

Theorem~\ref{thm:3}(iii) sharply separates qualitative from quantitative local gaps. The $z=8$ model shows that a size-independent gap $\gamma_s>0$ at each fixed radius $s$ yields no area law unless compared quantitatively with the scale as in~\eqref{eq:1.1}, whereas the 3D translation-invariant periodic-torus construction shows that constant-radius local gaps are not necessary for an area law: even a unique product ground state can hide doubly exponentially collapsing interior gaps beneath exact global gap~$1$. Finally, Appendix~\ref{app:thm3} demonstrates that uniform sub-exponential growth is likewise sufficient rather than necessary (every pure state on a bounded-degree expander of edge expansion $h_E>0$ obeys $S_0\le B\log d/h_E$), and Proposition~D.1 in Appendix~\ref{app:thm1b} establishes the $\exp[\Omega((K/p)\log p)]$ barrier for complete band-recording partitions.

\section{Sub-Exponential Ground-State Algorithm and Nearest-Neighbor Tensor Networks in $D\ge 2$}
\label{sec:algorithm}

The same single-scale local-gap hypothesis~\eqref{eq:1.1}--\eqref{eq:1.2} yields a deterministic sub-exponential classical algorithm and exact nearest-neighbor tensor networks in every fixed dimension $D\ge 2$, extending prior 2D degenerate frustration-free algorithms~\cite{Abrahamsen2020b} to $D\ge 3$ and unknown arbitrary degeneracy $r$.

\begin{theorem}[Higher-dimensional ground-state algorithm and nearest-neighbor tensor networks]
\label{thm:4}
Assume the hypotheses of Theorem~\ref{thm:1} in the maximum coordinate metric $d_*=d_\infty$ on an open cube $\Lambda=\{0,\ldots,L-1\}^D$ of $N=L^D$ sites with $D\ge 2$ fixed. Fix $c>0$ and $0<\epsilon<1/2$ with $\log(1/\epsilon)\le cN$; throughout this theorem, all implied $O_D$ and $C_D$ constants may depend on $c$. A deterministic classical algorithm computes a normalized approximation to some unit ground vector in time
\begin{equation}
\label{eq:1.8}
T=\exp\!\left[O_D\!\left((N\log(2N))^{D/(D+1)}\right)\right],
\tag{1.8}
\end{equation}
without knowing $r$. Bit-complexity bounds assume shifted positive semidefinite terms with a common null vector or range projections over $\mathbb{Q}(i)$ and rational accuracy or binary precision, allowing polynomial factors in input bit length (including observables).

Specifically, the algorithm builds an exact nearest-neighbor projected entangled-pair operator (PEPO) representing a truncation $Q$ with
\[
QG=GQ=G,\qquad \|Q-G\|\le\frac{\epsilon d^{-N/2}}{100N},
\]
finds a product basis string $x$ with $\|Q\ket{x}\|\ge\sqrt{r}\,d^{-N/2}$, and outputs a normalized nearest-neighbor column projected entangled-pair state (PEPS) within vector norm $\epsilon/(50N\sqrt{r})$ of a unit ground vector; both networks have bond dimension satisfying
\[
\log\chi\le C_D L\log(2N).
\]
For any norm-one fixed-support or product observable, time $T$ per query yields expectations within $\epsilon/(25N\sqrt{r})$ of those of the same ground vector. An explicit matrix product state (MPS) or binary tree tensor network (TTN) of vector error at most $\epsilon$ has log bond dimension $O_D(W)$ and construction time $T\exp[O_D(W)]$, where $W=L^{D-1}+\log r+\log(2N/\epsilon)$. For any region $A\subseteq\Lambda$, the same row-selection routine outputs the ordered entanglement spectrum of that ground vector to $\ell^1$ error $O(\epsilon/N)$ in time $T\exp[O_D(|\partial A|+\log r+\log(2N/\epsilon))]$. Conversely, for every fixed $c'>0$, the examples of Theorem~\ref{thm:3}(i) force $\log\chi=\Omega_{c'}(\sqrt{L})$ for nearest-neighbor PEPS vector error $e^{-c'N}$.
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_algorithm_peps.pdf}
\caption{Higher-dimensional algorithmic and tensor-network architecture of Theorem~\ref{thm:4}. (a)~Simultaneous all-axis cut-load partitioning of an open $D$-dimensional cube into boxes of side $p$, coupled with folded bitonic sorting networks placing interleaved coordinate bits below the page bits to route all sparse history records along nearest-neighbor edges with $O_D(L)$ edge congestion ($\log\chi\le C_D L\log(2N)$). (b)~Sub-exponential classical log-runtime scaling $(N\log 2N)^{D/(D+1)}$ across $D=2,3,4$ compared with naive exponential volume scaling $N$; inset contrasts the nearest-neighbor PEPO/PEPS construction upper bound $L\log(2L^3)$ ($D=3$) against the Motzkin exponential-accuracy lower bound $\sqrt{L}$ (at vector error $e^{-c'N}$, omitting constant prefactors).}
\label{fig:algorithm}
\end{figure*}

\noindent\textit{Algorithmic architecture and boundary caveat.}---The full construction is given in Appendix~\ref{app:thm4}. Rather than expanding around a single cut, we run a fixed-radius long-segment expansion with multi-block switch-difference factorization and radius-$s$ block-matrix inverse contraction (using no new gap tests beyond~\eqref{eq:1.2}). Every retained history is stored as a multiplicity-one sparse spacetime record over the site-dependent physical alphabets $\mathcal{D}_x=\{0,\ldots,d_x-1\}$ ($d_x=\dim\mathcal{H}_x\le d$), with $O(K)=O_c(N)$ active records across the entire cube. Partitioning all $D$ axes simultaneously into slabs of side $p$ and contracting boxes by dynamic programming evaluates multi-replica scalar queries in time $T=\exp[O_D((N\log 2N)^{D/(D+1)})]$ (Fig.~\ref{fig:algorithm}(b)). Notice that the initial two-replica contraction already determines the exact ground-space degeneracy $r$ by rounding, since $0\le\|Q\|_{\rm HS}^2-r=\|Q-G\|_{\rm HS}^2\le\epsilon^2/(10^4N^2)$.

Because the deterministic column search maximizes over the $d_s$ physical children at each site $s$, it achieves $F_0=\|Q\ket{x}\|^2\ge r/\prod_s d_s\ge r d^{-N}$ in $O(dN)$ queries without knowing $r$. Sequential row selection stops once the directly computed scalar residual $F$ satisfies $F\le 2\eta^2 F_0$, producing for MPS/TTN a compressed vector $g=P_b\cdots P_1 f$ (normalized using $F_g^{-1/2}$) with vector error $\le\epsilon$, and for any region $A$ a single-cut row selection yielding $\ell^1$-accurate entanglement spectra via fraction-free Gaussian elimination and Hermitian inertia bisection over $\mathbb{Q}(i)$. Column normalization of $Q\ket{x}$ requires only a single reciprocal square root $F_0^{-1/2}$, and Appendix~\ref{app:thm4} also details an optional constructive Solovay--Kitaev quantum preparation routine. To encode $Q$ and its normalized column as exact nearest-neighbor tensor networks, we interleave coordinate bits below page bits on the folded grid $\phi(u)=\min(u,2L-1-u)$ and route all spatial and vertical records through a folded bitonic sorting network (Fig.~\ref{fig:algorithm}(a)), keeping per-edge congestion at $O_D(L)$ words ($\log\chi\le C_D L\log(2N)$) across all $D\ge 2$.

Finally, bulk local-gap control and exact bulk PEPO/PEPS representations do not imply quasi-local \emph{physical-boundary} modular Hamiltonians or perturbation-invariant multipartite entropy diagnostics. Complementing bulk lower bounds on topological entanglement entropy~\cite{Kim2023}, Subsection~G.5 of Appendix~\ref{app:thm4} constructs three-dimensional commuting frustration-free models with unique ground states and induced gaps $\ge 1$ admitting a growing physical-boundary ring $U$ of $n$ qubits with $\varrho_U=2^{-n}(I+\lambda Z^{\otimes n})$ ($\lambda=1/2$), where every proper marginal is maximally mixed. Every exponentially decaying boundary Hamiltonian $H_\partial$ (with Gibbs state $\sigma=e^{-H_\partial}/\Tr e^{-H_\partial}$) incurs both operator-norm error $\inf_{b\in\mathbb{R}}\|-\log\varrho_U-H_\partial-bI\|\ge\operatorname{artanh}\lambda-Ce^{-\mu\operatorname{diam}U}$ and relative-entropy deficit $D(\varrho_U\|\sigma)\ge\log 2-h_2((1+\lambda)/2)-\lambda Ce^{-\mu\operatorname{diam}U}$, staying bounded away from zero as $\operatorname{diam}U\to\infty$. Moreover, an $O(n^{-1/2})$ local gapped-path perturbation induces opposite-sign $O(1)$ endpoint changes in the tripartite information $I_3$ and the conditional mutual information $I(X:Z\mid Y)$.

\section{Stability Across Frustrated Gapped Phases and Discussion}
\label{sec:discussion}

\subsection{Zero-Logarithm Stability Across Frustrated Gapped Phases}
\label{sec:frustrated}

Theorems~\ref{thm:1}--\ref{thm:4} address frustration-free systems, raising the immediate physical question of whether these area laws persist under generic frustrated perturbations. On regular lattices, Van Acoleyen, Mari\"en, and Verstraete~\cite{VAMV2013} and Mari\"en, Audenaert, Van Acoleyen, and Verstraete~\cite{MAAVV2016} proved small incremental entangling and zero-logarithm stability of the von Neumann ($\alpha=1$) area law along uniformly gapped adiabatic paths, reducing Bravyi's small incremental mixing conjecture to $\|[X,\log Y]\|_1\le c\,h_2(p)$ (recently resolved with sharp constant $c=1$ on separable Hilbert spaces by Stottmeister~\cite{Stottmeister2026}; see also Cao~\cite{Cao2026}).

In Appendix~\ref{app:frustrated} (Proposition~\ref{prop:H1}), we extend zero-logarithm von Neumann area-law stability in two directions along continuous, piecewise-$C^1$ local paths on fixed support labels ($\|k_j(u)\|\le J$, $J_{\rm loc}=O(1)$, via a single unitary transport $U(u)P(0)U(u)^\dagger=P(u)$ for every unit $\psi_0\in\operatorname{ran}P(0)$) while remaining completely self-contained via a ten-line elementary $10/9$ commutator lemma: (i)~on rectangular lattices, arbitrary-rank isolated spectral bands $P(u)$ separated by a uniform exterior gap $\Delta>0$ (allowing internal splittings and level crossings) satisfy $|S_{\psi_1}(A)-S_{\psi_0}(A)|\le C_D B J_{\rm loc}\min(1,\Delta)^{-(2D+1)}$; and (ii)~on \emph{arbitrary uniformly sub-exponential-growth graphs}, where smooth super-polynomial quasi-adiabatic kernels can fail against general sub-exponential ball growth, bounded-rank bands ($1\le r\le r_0$) admit a measurable Borel grid of cutoff jumps $b(u)$ paired with Gaussian-regularized sinc filters achieving exponential accuracy $O(e^{-c_3 l})$ on band columns, yielding $|S_{\psi_1}(A)-S_{\psi_0}(A)|\le C B J_{\rm loc}$.

Combining Proposition~\ref{prop:H1} with Theorem~\ref{thm:2} at $\alpha=1$ shows that whenever $P(0)=G$ for an initial parent Hamiltonian satisfying Theorem~\ref{thm:1}'s hypotheses (with $r\le r_0$ on general sub-exponential graphs), every unit vector in the transported band obeys $S_{\psi_1}(A)\le\tfrac{1}{2}\log r+C'B$, where $C'$ inherits the parameters of Theorems~\ref{thm:1}--\ref{thm:2} together with $J_{\rm loc}$ and $\Delta$ (and $r_0$ on general graphs). As a concrete witness across all these geometries---noncommuting and frustrated whenever $u>0$ and at least one $J_T\neq 0$---Appendix~\ref{app:frustrated} uses a Walsh fixed-point contraction to prove that the multi-body transverse-field family
\[
H(u)=-\sum_i X_i+u\sum_{T\neq\varnothing}J_T\prod_{i\in T}Z_i,\qquad \max_i\sum_{T\ni i}|J_T|\le 0.15,
\]
with real couplings of either sign and bounded range and incidence, maintains a unique ground state, spectral gap $\ge 2e^{-0.2}-0.4e^{0.2}>1.1488$, and $S_\psi(A)\le CB$ throughout $u\in[0,1]$.

\subsection{Physical Scope, Finite-Scale Verification, and Open Problems}
\label{sec:outlook}

Taken together with Kuwahara's counterexamples~\cite{Kuwahara2026}, Theorems~\ref{thm:1}--\ref{thm:4} and Proposition~\ref{prop:H1} establish a sharp quantitative portrait of higher-dimensional entanglement. Commuting local projections on a common kernel (including stabilizer, string-net, and fracton codes, whose induced spectra are integers as shown in Appendix~\ref{app:thm3}) and weighted colored Motzkin chains ($0<z<1/(4\sqrt{q})$) lie directly inside the single-scale frustration-free framework of Theorems~\ref{thm:1}--\ref{thm:4}, while frustrated phases connected to them along uniformly gapped paths inherit the $\alpha=1$ area law via Proposition~\ref{prop:H1} (at arbitrary band rank on rectangular lattices and bounded rank $r\le r_0$ on general sub-exponential graphs).

An accompanying deterministic computational verification suite independently tests finite-scale mechanisms and rational certificates across the manuscript, including an independent integer Schur-inertia certificate at $D_{\rm cert}=4290$ for the $3/4$ adjacent-pair criterion (induced gap $\ge 1/2$, complementing Appendix~\ref{app:thm3}'s stronger $49/64$ / $17/32$ analytical certificate on the same three adjacent-pair spaces of total dimension $175$ with identical inertia counts $(18,7,0),(76,49,0),(18,7,0)$), first-admissible-cut splicing bijections, complex weighted reshuffling, mixed-state flag equalities, periodic torus obstructions, an equivalent finite-scale telescoping switch-expansion variant and radius-$s$ block-inverse contraction, folded bitonic routing across $D=2,3,4$, Borel cutoff-jumping transport, dyadic rational Walsh approximations certified via rational Taylor residuals to fixed-point error $<10^{-14}$ (together with separate floating-point exact diagonalization comparisons confirming gaps $>1.1488$), and condition~\eqref{eq:1.1} scale-selection envelopes.

Three concrete theoretical challenges remain open. First, while the test radius $s(\gamma)$ in~\eqref{eq:1.1} is strictly finite and independent of system size, its sufficient analytic value grows rapidly as $\gamma\downarrow 0$ or $D$ increases (e.g., $w>5\times 10^4$ in $D=2$ even at $\gamma=1$); sharpening the single-scale threshold and certifying~\eqref{eq:1.2} analytically on genuinely coupled, noncommuting 3D frustration-free phases would broaden direct physical applicability. Second, in Theorem~\ref{thm:4}, ensuring unknown-$r$ column selection requires $\|Q-G\|\le\epsilon d^{-N/2}/(100N)$, so the present nearest-neighbor PEPO/PEPS construction carries the upper bound $\log\chi\le C_D L\log(2N)$ even at constant error $\epsilon$ (while the proven necessary lower bound is $\log\chi=\Omega_{c'}(\sqrt{L})$ at exponential error $e^{-c'N}$); determining whether single-scale locally gapped systems in $D\ge 2$ admit polynomial-bond PEPS representations at error $1/\operatorname{poly}(N)$ remains open. Third, closing the single-logarithm gap between the upper AGSP bound~\eqref{eq:1.5} and the Motzkin lower bound $\Omega(\sqrt{BK})$---as well as resolving the unconditional 3D global-gap von Neumann area-law conjecture for generic frustrated and chiral topological phases---stands as a compelling frontier for future work.

\begin{acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}

\onecolumngrid
\appendix

\section{Formal Model Setup, Fixed-Support Convention, and Proposition A.1}
\label{app:setup}

We formalize the graph and lattice geometry, fixed-support frustration-free interactions, entropy and rank conventions, and prove Proposition~A.1 demonstrating why fixed support labels must be preserved when passing to range projections.

\subsection{Geometry and interactions}

Let $(V,E)$ range over finite simple undirected graphs. Take $d_*$ to be graph distance, infinite between components. The closed balls $D(x,u)=\{y:d_*(x,y)\le u\}$ satisfy
\[
|D(x,u)|\le f(u),\qquad f\ge1\text{ nondecreasing},\qquad
 \log f(u)=o(u)
\]
with one function for the family. For arbitrary $A\subseteq V$, let $A^c=V\setminus A$ and $\partial A=\{x\in A:\exists y\in A^c,\ xy\in E\}$. Then $|\partial A|\le B=|E(A,A^c)|\le\Delta_g|\partial A|$ for the uniform degree bound $\Delta_g$.

On $\Lambda=\prod_{i=1}^D\{0,\ldots,L_i-1\}$, $L_i\in\mathbb N_{>0}$, take nearest neighbors with each axis independently open or periodic, deleting loops and merging repeated edges. Use ordinary or circular coordinate distances accordingly. Their sum is graph distance $d_1$. Their maximum $d_\infty$ is also admissible as $d_*$. Both allow $f(u)=(2u+1)^D$. Fix the same metric for range, balls and propagation throughout a test.

On $\mathcal H=\bigotimes_{x\in V}\mathcal H_x$, $\dim\mathcal H_x\le d$, each interaction has a fixed nonempty support label $X_j$ and anchor $x_j\in X_j$. For integers $R_0,\rho\ge1$, require
\[
\operatorname{diam}_{d_*}X_j\le R_0,\qquad
 \#\{j:x\in X_j\}\le\rho\quad(x\in V).
\]
Count repeated terms separately and extend operators by identities. In the frustration-free setting subtract each term's minimum eigenvalue and discard zero terms. The resulting $a_j$ have a common nonzero null vector. With $J\ge1$ a uniform norm bound, set
\[
h_j=\mathbf1_{(0,\infty)}(a_j),\qquad 0\le a_j\le Jh_j,\qquad
 H_C^o=\sum_{X_j\subseteq C}a_j,\quad H_C=\sum_{X_j\subseteq C}h_j,\quad
 G_C=\operatorname{proj}\ker H_C .
\]
Use the labels for inclusion, coloring and propagation even if a projection acts trivially on part of its label. On $\mathcal H_C=\bigotimes_{x\in C}\mathcal H_x$, a gap $\delta>0$ means $H_C\ge\delta(I-G_C)$, vacuous for empty sums with $G_C=I$. Write $H=H_V,\ G=G_V,\ r=\operatorname{rank}G\ge1$.

\textbf{Proposition~A.1 (Necessity of Fixed Support Labels).} For every $C\subseteq V$, $\ker H_C=\ker H_C^o$. A gap $\gamma_o>0$ above the kernel of $H_C^o$ implies $H_C\ge(\gamma_o/J)(I-G_C)$. Recomputing minimal tensor supports after taking range projections can destroy both conclusions.

\textbf{Proof.} Positivity gives $\langle v,H_C^o v\rangle=\sum_{X_j\subseteq C}\|a_j^{1/2}v\|^2$. This vanishes precisely when every included $h_jv=0$, since $\ker a_j^{1/2}=\ker h_j$. With identical index sets, summation gives $H_C^o\le JH_C$, proving the comparison on the same orthogonal complement.

Take adjacent sites $a,b$, a qutrit and a qubit, with basis projections $P_i,B_i$, respectively. For $0<t<\pi/2$, let $v=\cos t\,|1\rangle+\sin t\,|2\rangle$, $P_v=|v\rangle\langle v|$. Use the five terms
\[
P_1\otimes I,\quad I\otimes B_1,\quad P_2\otimes B_0,\quad
 P_2\otimes B_1,\quad P_v\otimes(B_0+B_1/2)
\]
with their original minimal supports. Each singleton contains one term of gap one. The first four terms sum to
$(P_1+P_2)\otimes I+I\otimes B_1$, with kernel spanned by $|00\rangle$ and gap one. The last term is positive and annihilates this vector. Thus all original gaps are at least one with $J=1$.

Since $B_0+B_1/2$ is invertible, the last range projection is $P_v\otimes I$. Relabeling it by $\{a\}$ changes the singleton sum to $P_1+P_v$. On $\operatorname{span}\{|1\rangle,|2\rangle\}$ its trace is two and its determinant is $\sin^2t$, giving eigenvalues $1\pm\cos t$. The singleton loses the null vector $|2\rangle$ and its gap $1-\cos t$ tends to zero. Keeping the two-site label leaves the singleton sum equal to $P_1$. \hfill$\square$

\subsection{Entropies and ranks}

Logarithms are natural, with $\log_2$ reserved for binary counts. For a density matrix $\sigma$, define
\[
S_\alpha(\sigma)=\frac{\log\operatorname{Tr}\sigma^\alpha}{1-\alpha}
 \quad(0<\alpha<\infty,\ \alpha\ne1),\qquad
 S_1=-\operatorname{Tr}\sigma\log\sigma,\quad
 S_\infty=-\log\|\sigma\|,\quad S_0=\log\operatorname{rank}\sigma .
\]
Use $0\log0=0$. Write $\varrho_A=\operatorname{Tr}_{A^c}\varrho$ and $\psi_A=\operatorname{Tr}_{A^c}|\psi\rangle\langle\psi|$. For a unit vector let $\lambda_i$ be the eigenvalues of $\psi_A$ in decreasing order, padded by zeros. For integers $R\ge1$ put
\[
P_R(\psi)=\sum_{i=1}^R\lambda_i,\qquad
 q_R=\min_{\|\psi\|=1,\,G\psi=\psi}P_R(\psi),\qquad
 \operatorname{OSR}_A(M)=\min\left\{m:M=\sum_{i=1}^m L_i\otimes R_i\right\},
\]
where the factors act on $A,A^c$, respectively. The omitted mass $1-P_R$ is the minimum squared error of approximation by a vector of Schmidt rank at most $R$, with no normalization constraint. When $B=0$, every label lies on one side, so $G=G_A\otimes G_{A^c}$ on the respective factors. Every ground vector then has Schmidt rank at most $\min(\operatorname{rank}G_A,\operatorname{rank}G_{A^c})\le\sqrt r$.

\section{Proof of Theorem 1(a): Single-Scale Local-to-Global Spectral Gap}
\label{app:thm1a}

\noindent\textit{Proof strategy.}---Coloring the term intersection graph into $c_0$ disjoint layers enables a one-round deleted-gate detectability contraction (Lemma~B.1). Tracking the precursor closure over $w$ rounds inside the single-scale test balls $D(x_i, R_0+jc_0 R_0)$ establishes simultaneous multi-center contraction and local cancellation at radius $s$ (Lemma~B.2), forcing the full-block operator $F$ to contract global energy by a factor at most $\xi^2\le 1/4$ and yielding the global spectral gap~\eqref{eq:3.6}.

A finite list of ball gaps implies $H\ge(1-\xi)^2(I-G)/(c_0w^2)$. The same list suffices at every accuracy in Theorem 1(b).

\subsection{The scale and the gap hypothesis}

We work in the frustration-free setting of Appendix~\ref{app:setup}, with closed $d_*$-balls $D(x,u)$ bounded by $f(u)$ (taking $d_*=d_g$, infinite between components, unless specified; note that any subexponential bound $C_\eta e^{\eta u}$ also bounds its nondecreasing running maximum). Keep fixed support labels $X_j\ni x_j$, range projections $h_j=\mathbf1_{(0,\infty)}(a_j)$, induced sums $H_C,H_C^o$, and kernel projections $G_C$.

Assume (1.2), namely $H_C\ge\gamma(I-G_C)$ with $0<\gamma\le1$ on the test list below. By Proposition~A.1, an original gap $H_C^o\ge\gamma_o(I-G_C)$ there suffices with $\gamma=\min(1,\gamma_o/J)$. Set
\[
g=\max(1,\lceil\rho f(R_0)\rceil),\quad c_0=g+1,\quad
 a=\tfrac12\log_2(1+\gamma/g^2),\quad b=c_0R_0 .
\]
Each label meets at most $g$ others by counting incidences on its at most $f(R_0)$ sites. Greedily color the intersection graph. At most $g$ colors are forbidden at each step, so $c_0$ suffice even when intersecting gates commute. A detectability round $\Pi$ executes $I-h_j$ in color order, earliest gate on the right, with fixed within-color orders and empty layers allowed.

For integral $w\ge1$ define
\[
\begin{aligned}
 s&=R_0+bw,\quad F=\Pi^w,\quad N_s=\rho\lceil f(s)\rceil,\quad
 \xi=2^{-aw}\sqrt{N_s/\gamma},\\
 L_0&=3+2\rho,\quad d_0=3\lceil f(24s)\rceil+2,\quad
 H_*=\lceil\log_2[L_0(1+d_0)^2]\rceil,\quad h_0=1+\lceil\log_2(1/\gamma)\rceil .
\end{aligned}
\]
Choose $w$ so that
\begin{equation}
\label{eq:3.1}
\xi\le\tfrac12,\qquad \beta=aw/16\ge2,\qquad 5H_*+h_0\le\beta . \tag{3.1}
\end{equation}
Doubling from one terminates because $\log N_s,H_*=o(w)$ and $a>0$. Only the first inequality is needed for the gap. For a proposed uniform $\gamma$, test every original anchor at radii
\begin{equation}
\label{eq:3.2}
\{R_0+jb:j=0,\ldots,w\}. \tag{3.2}
\end{equation}
The volume $f(24s)$ enters only in counting. Saturated balls need testing once. An outer gap need not control an inner gap. Two rank-one projections at angle $t\in(0,\pi/2)$ in a qutrit plane sum to a matrix with positive eigenvalues $1\pm\cos t$. Adding the plane projection tensored with a neighbor's identity under a two-site label raises the outer gap to at least one.

\subsection{Contraction and cancellation}

\textbf{Lemma~B.1 (Deleted-Gate One-Round Contraction).} Let $V'$ be a subsequence of one round retaining every gate with $X_i\subseteq C$. If $H_C\ge\gamma(I-G_C)$, then
\begin{equation}
\label{eq:3.3}
\|(I-G_C)V'\|\le(1+\gamma/g^2)^{-1/2}=2^{-a}. \tag{3.3}
\end{equation}

\textbf{Proof.} On input $v$, write $v_j$ for the vector just before retained gate $j$ and $e_j=\|h_jv_j\|$. Orthogonality gives $\sum_j e_j^2=\|v\|^2-\|V'v\|^2$. After internal gate $i$, $h_i(I-h_i)v_i=0$. Later commuting gates contract the violation vector. Each later noncommuting gate $j\in N_i^+$ adds $-h_i h_jv_j$ to the $h_i$-component, increasing its norm by at most $e_j$. Each row and column of this relation has size at most $g$. Thus
\[
\gamma\|(I-G_C)V'v\|^2
 \le\sum_{X_i\subseteq C}\|h_iV'v\|^2
 \le\sum_{X_i\subseteq C}|N_i^+|\sum_{j\in N_i^+}e_j^2
 \le g^2(\|v\|^2-\|V'v\|^2).
\]
Using $\|V'v\|\ge\|(I-G_C)V'v\|$ gives (3.3). Retained gates may cross the boundary of $C$. The sole gap estimate concerns the fixed sum $H_C$. \hfill$\square$

\textbf{Lemma~B.2 (Precursor Closure, Multi-Center Contraction, and Local Cancellation at Radius $s$).} The precursor closure of a set in one round extends at most $b$ beyond it. Let $I$ index terms with pairwise anchor distances $>10s$, put $E_I=\prod_{i\in I}h_i$, and define
\[
C_{i,u}=D(x_i,s-ub),\qquad Q_u=\prod_{i\in I}(I-G_{C_{i,u}}),
 \qquad 0\le u\le w .
\]
If a subsequence $Y=Y_w\cdots Y_1$ of $F$ (with round $u=1,\ldots,w$ applied right to left) retains in each round $u$ all gates internal to each $C_{i,u}$, then
\begin{equation}
\label{eq:3.4}
E_IY=E_IYQ_0,\qquad \|E_IY\|\le 2^{-aw|I|}. \tag{3.4}
\end{equation}
For every subsequence $Y'$ of $F$, without retention conditions,
\begin{equation}
\label{eq:3.5}
h_jY'G_{D(x_j,s)}=0 . \tag{3.5}
\end{equation}

\textbf{Proof.} Start with retained gates meeting $C$ and recursively include earlier retained gates meeting any included label. Along a backward chain $X_{j_1},\ldots,X_{j_q}$, layer numbers strictly decrease by within-layer disjointness. Thus $q\le c_0$ in one round. From $X_{j_1}\cap C$ and then each successive intersection, one diameter reaches the entire next label. Inductively $X_{j_i}\subseteq N_{iR_0}(C)$, the closed $iR_0$-neighborhood. Move the closure rightward preserving internal order. Every earlier outside gate crossed is disjoint from the moving label by closure.

In round $u$ of $Y=Y_w\cdots Y_1$, the precursor closures of $C_{i,u}$ lie in the disjoint balls $C_{i,u-1}$. Move them simultaneously to obtain $Y_u=W_u\prod_i V_{i,u}$. The remainder $W_u$ misses all inner balls $C_{i,u}$ and commutes with $Q_u$. By the round-$u$ retention hypothesis, each $V_{i,u}$ contains every gate internal to $C_{i,u}$, and because all its labels lie inside $C_{i,u-1}$, it fixes the outer kernel $G_{C_{i,u-1}}$, which lies in the inner kernel by label inclusion. Thus
\[
(I-G_{C_{i,u}})V_{i,u}
 =(I-G_{C_{i,u}})V_{i,u}(I-G_{C_{i,u-1}}).
\]
Move $Q_u$ past $W_u$ and multiply norms on disjoint tensor factors. Applying (3.3) at radii $s-ub$ gives
\[
Q_uY_u=Q_uY_uQ_{u-1},\qquad \|Q_uY_u\|\le2^{-a|I|}.
\]
No commutation of $W_u$ with the outer projections is required. Since $s-wb=R_0$, each $X_i\subseteq C_{i,w}$, so $E_IQ_w=E_I$. Successive insertion gives $E_IY=E_I(Q_wY_w)\cdots(Q_1Y_1)Q_0$, proving (3.4) by idempotence and submultiplicativity. For $I=\varnothing$ empty products give the bound one.

For (3.5), reaching $X_j$ from $x_j$ takes at most $R_0$, followed by at most $wc_0$ diameters in $Y'$. The entire closure of $X_j$ lies in $C=D(x_j,R_0+c_0wR_0)=D(x_j,s)$. The external $h_j$ contributes no further layer. Write $Y'=ZL$ with the closure on the right. Then $LG_C=G_C$, $[Z,h_j]=0$, and $h_jG_C=0$, proving (3.5) even for repeated gates, deleted layers or the empty subsequence. Only detection gates enter (3.5), which requires no gap. \hfill$\square$

\subsection{Proof of Theorem 1(a)}

Put $\mathcal E(v)=\langle v,Hv\rangle=\sum_i\|h_iv\|^2$ and $C_i=D(x_i,s)$. In $(\mathbf1_{X_j\subseteq C_i})_{ij}$, each row and column has sum at most $N_s$, since $x_j\in C_i$ and $x_i\in D(x_j,s)$, counting even coincident anchors. The singleton case of (3.4) and the outer gap give
\[
\begin{aligned}
 \mathcal E(Fv)&\le 2^{-2aw}\sum_i\|(I-G_{C_i})v\|^2\\
 &\le \gamma^{-1}2^{-2aw}\sum_i\sum_{X_j\subseteq C_i}\|h_jv\|^2
 \le \xi^2\mathcal E(v).
\end{aligned}
\]
Each color product $P$ is an orthogonal projection with $I-P\le\sum_{i\text{ in color}}h_i$, by simultaneous diagonalization within the color. Writing $F=P_{c_0w}\cdots P_1$, successive subtraction gives
\[
F-I=\sum_{j=1}^{c_0w}P_{c_0w}\cdots P_{j+1}(P_j-I).
\]
Every difference acts directly on $v$. In one round the sum of squared difference norms is at most $\mathcal E(v)$. Contractivity of later layers and Cauchy--Schwarz over colors give
\[
\|(F-I)v\|\le w\sqrt{c_0\mathcal E(v)},\qquad
 \|F^{l+1}v-F^lv\|\le w\sqrt{c_0\mathcal E(v)}\,\xi^l .
\]
Thus $F^lv$ converges to a zero-energy vector whose projection by $G$ equals $Gv$, since every gate fixes $G$ on both sides. Summing yields $\|(I-G)v\|\le w\sqrt{c_0\mathcal E(v)}/(1-\xi)$. Squaring proves
\begin{equation}
\label{eq:3.6}
H\ge\gamma_{\rm gl}(I-G),\qquad \gamma_{\rm gl}=\frac{(1-\xi)^2}{c_0w^2}>0 . \tag{3.6}
\end{equation}
Apply (3.3) to the complete round with $C=V$ and gap (3.6). Since $\Pi G=G\Pi=G$, we have $\Pi^l-G=(\Pi-G)^l$ for $l\ge1$, whence
\begin{equation}
\label{eq:3.7}
\|\Pi^l-G\|\le 2^{-a_{\rm gl}l},\qquad
 a_{\rm gl}=\tfrac12\log_2(1+\gamma_{\rm gl}/g^2). \tag{3.7}
\end{equation}

If the original ball gaps are given, take $C'_i=D(x_i,R_0)$. Since $X_i\subseteq C'_i$, $h_i\le I-G_{C'_i}$. The column count at radius $R_0$ yields
\[
\gamma_o H\le\gamma_o\sum_i(I-G_{C'_i})\le\sum_i H^o_{C'_i}
 \le\rho\lceil f(R_0)\rceil H_V^o,\qquad
 H_V^o\ge\frac{\gamma_o\gamma_{\rm gl}}{\rho\lceil f(R_0)\rceil}(I-G).
\]
No individual term gap is needed. Projector gaps alone cannot fix the energy scale. The term $\epsilon|1\rangle\langle1|$ has projector gap one and original gap $\epsilon\downarrow0$, even with arbitrarily many independent unit penalties on other sites.

Finite-diameter labels stay within components. Component energies add in a product eigenbasis, so kernels tensor together and the least positive energy is the least component gap among nonzero sums. Termless components contribute identity projectors. With no terms $G=\Pi=F=I$, and the gap inequalities hold identically. \hfill$\square$

\section{Merged Greedy Switch Expansion, Fixed-Root Forests, and Global Truncation}
\label{app:forests}

\noindent\textit{Proof strategy.}---We first build nested candidate cuts with bounded band multiplicity via concentric graph shells and reflected lattice box averages. A greedy inclusion-exclusion switch expansion with locally inserted Moore--Penrose inverses on disjoint radius-$s$ balls writes $F^m$ as an exact finite sum of spacetime histories~\eqref{eq:4.6}. At fixed $(m,k)$, each history is encoded injectively via a breadth-first spanning forest rooted on the transition set $\mathcal{T}\times\{0\}$ (with $n=|\mathcal{T}|=0$ leaving only the empty history), giving the $m$-uniform history count~\eqref{eq:4.8}. Choosing $m=\Theta(K)$ and truncating at penalty count $k\le K$ then simultaneously controls $\|F^m-G\|$ (via~\eqref{eq:3.7}) and the $k>K$ truncation tail, yielding the uniform exponential error~\eqref{eq:4.9} and exact two-sided invariance $MG=GM=G$.

\subsection{Candidate cuts}

We use the metric $d_*$ fixed for (1.2) in every ball and distance test. As in Appendix~\ref{app:setup}, $\log$ is natural and $\log_2$ is binary, so $\log x=(\log 2)\log_2 x$. Write $B=|E(A,A^c)|$ for $A\subseteq V$. The inner boundary satisfies $|\partial A|\le B\le\Delta_g|\partial A|$, with maximum degree $\Delta_g\le f(1)$. If $B=0$, $A$ is a union of components, possibly $\varnothing$ or $V$. No label crosses, so in local tensor notation take $M=G=G_A\otimes G_{A^c}$ of operator Schmidt rank one. Even entangled kernel vectors have Schmidt rank at most the smaller local kernel dimension, hence at most $\sqrt{\operatorname{rank}G}$. Assume $B\ge1$ henceforth.

Fix $p\ge1$ nested candidates $A_1\supseteq\cdots\supseteq A_p$, allowing repetitions, and a transition set $\mathcal T$ containing all anchors of labels crossing any candidate. Put
\[
n=|\mathcal T|,\qquad V_p=\max_j|A_j\triangle A|,\qquad \ell=50s .
\]
The bands $W_j$ have bounded multiplicity $\mu$ independent of $p$, with $W_i\cap A_j\subseteq W_j$ for $i<j$. They contain every point within $24s$ of the opposite side, where the opposite side of a site is the side of $A_j|A_j^c$ that omits it. If $D(x,s)$ meets both sides, choose one point of the ball on each side. Each $y\in D(x,20s)$ is within $21s$ of the chosen point opposite $y$, so $D(x,20s)\subseteq W_j$.

\textbf{Concentric shells.} For $d_*=d_g$, set $\delta(x)=d_g(x,A)$, $z_j=p-j$, and
\[
A_j=\{\delta\le z_j\},\quad W_j=\{\delta<\infty,\ |\delta-z_j|\le\ell\},
 \quad\mathcal T=N_{p+R_0}(\partial A).
\]
Where finite, $\delta$ is 1-Lipschitz, placing opposite points within $24s$ in the band. Components with $\delta=\infty$ miss all bands and candidates. Spacing gives $\mu=2\ell+1$. On $W_i\cap A_j$, $i<j$, one has $z_j-\ell\le z_i-\ell\le\delta\le z_j$, even at $z_j=0$. Added points and crossing anchors outside $A$ have $\delta\le p-1+R_0$ by proximity to $A_j$, and first reach $A$ at $\partial A$. A crossing anchor in $A$ reaches $\partial A$ within $R_0$ en route to an outside label point. The union bound gives
\begin{equation}
\label{eq:4.1}
n,\ V_p\le B f(p+R_0). \tag{4.1}
\end{equation}

\textbf{Reflected box averages.} On $\Lambda=\prod_{i=1}^D\{0,\ldots,L_i-1\}$ choose open or periodic boundaries independently, suppressing loops and duplicate nearest-neighbor edges. For the ordinary or circular coordinate distances, their sum $d_1=d_g$ and maximum $d_\infty$ satisfy $d_\infty\le d_1\le Dd_\infty$. Either choice of $d_*$ admits $f(u)=(2u+1)^D$. In particular $D_1(x,u)\subseteq D_\infty(x,u)\subseteq D_1(x,Du)$ in the corresponding ball notation. A maximum-distance range $R_0$ gives graph range $DR_0$ if one uses graph-ball tests throughout. If one keeps the $d_\infty$ tests and uses graph shells, replace $R_0,\ell$ in the shell construction by $DR_0,D\ell$, respectively, since a $24s$ step then has graph length at most $24Ds$. The ball tests themselves always refer to the chosen metric.

Extend $a_0=\mathbf1_A$ to a function $\widetilde a$ on a torus by retaining periodic axes and reflecting each open axis along $0,\ldots,L_i-1,L_i-1,\ldots,0$. With $o$ open axes and $B_i$ cut edges in direction $i$, let $V_i^{\rm tv}=\sum_x|\widetilde a(x+e_i)-\widetilde a(x)|$ on the torus. Open edges occur twice with $2^{o-1}$ transverse copies and zero seam differences. Periodic edges have $2^o$ copies counted once for $L_i\ge3$, twice for $L_i=2$. For $L_i=1$ either shift preserves values. Thus $V_i^{\rm tv}\le2^{o+1}B_i$ and $\sum_i V_i^{\rm tv}\le2^{D+1}B$.

For $p\ge8DR_0$ put
\[
F_p(x)=p^{-D}\sum_{z\in\{0,\ldots,p-1\}^D}\widetilde a(x+z),\quad
 \theta_j=\tfrac14+\tfrac{2j-1}{4p},\quad
 A_j=\{F_p\ge\theta_j\},\quad W_j=\{|F_p-\theta_j|\le D\ell/p\}.
\]
A unit shift replaces one face of $p^{D-1}$ summands, giving $|F_p(x)-F_p(y)|\le d_1(x,y)/p$ along shortest paths. Extend the sum to the torus. Telescoping translations into unit shifts gives, by translation invariance,
\[
\sum_\Lambda|F_p-a_0|\le p^{-D}\sum_z\sum_i z_i V_i^{\rm tv}
 =\tfrac{p-1}{2}\sum_i V_i^{\rm tv}\le2^{D+1}pB .
\]
Displacements retain multiplicity even for $p>L_i$ or $p>2L_i$. A point in $A_j\triangle A$ contributes at least $1/4$. Crossing means $\min_{X_i}F_p<\theta_j\le\max_{X_i}F_p$, so the value at the anchor of that label differs from the threshold by at most $DR_0/p\le1/8$. Each point of $\mathcal T$ below contributes at least $1/8$, so
\begin{equation}
\label{eq:4.2}
\mathcal T=\{1/8\le F_p\le7/8\},\quad
 n\le8\cdot2^{D+1}pB,\qquad V_p\le4\cdot2^{D+1}pB. \tag{4.2}
\end{equation}
Threshold spacing $1/(2p)$ permits $\mu=4D\ell+2$. Opposite points within $24s$ have values within $24Ds/p$ of the threshold. On $W_i\cap A_j$ for $i<j$ one has $0\le F_p-\theta_j\le F_p-\theta_i\le D\ell/p$. This includes ties and empty or full candidates. Smoothing an isolated point can give $n=0$ with $V_p=1$, so we retain both quantities.

\subsection{Merging switches and inserting local inverses}

Fix a total order of the vertices and a total order of the interaction indices, distinguishing all occurrences even when their support sets or operators coincide. At a site $x$, list the terms with anchor $x$ in the induced order. Write $\ell(i)\in\{1,\ldots,\rho\}$ for the local index of term $i$ in this list, which has length at most $\rho$ by incidence. The pair $(x_i,\ell(i))$ recovers the index $i$, its entire fixed label $X_i$, its operator and its color. The local index $\ell(i)$ is separate from the band width $\ell$. Keep the color and within-color orders of Appendix~\ref{app:thm1a}, fixing the latter by the global term order. Use the vertex order for greedy scans and inverse products, and the term order for disjoint penalty products.

Expand $F^m$ from left to right. Each segment receives $E_I$ on its left, with incoming anchor set $\operatorname{anc}(I)=\{x_i:i\in I\}$ of pairwise distances $>10s$. Let $\mathcal A$ be the set of sites anchoring at least one interaction. One switch at $x\in\mathcal A$ controls every label there in all $w$ rounds of this segment. Define
\[
\mathcal F(I)=\{x\in\mathcal A:x\notin\mathcal T
      \ \text{or}\ d_*(x,\operatorname{anc}(I))\le20s\},
 \qquad O=\mathcal A\setminus\mathcal F(I),
\]
taking distance to the empty set to be infinite. For $X\subseteq O$, $F_I(X)$ is the ordered subsequence of $F$ retaining precisely the gates with anchors in $\mathcal F(I)\cup X$. In particular all gates at forced anchors $\mathcal F(I)$ are active. For $D'\subseteq O$ independent (pairwise distances $>20s$), put
\[
L(D')=\{x\in O\setminus D':\exists y\in D',\ y<x,\ d_*(x,y)\le20s\}.
\]
Summing over independent sets gives
\begin{equation}
\label{eq:4.3}
E_IF=\sum_{D'}T(I,D'),\qquad
 T(I,D')=E_I\sum_{S\subseteq D'}(-1)^{|D'|-|S|}F_I(L(D')\cup S). \tag{4.3}
\end{equation}
Indeed, sum $\sum_{X\subseteq U}(-1)^{|U|-|X|}F_I(X)$ over $U\subseteq O$. Each formal $F_I(X)$ has coefficient $(1-1)^{|O\setminus X|}=\mathbf1_{X=O}$. Scan $U$ in order, accepting points farther than $20s$ from all accepted points. Output $D'$ requires $D'\subseteq U\subseteq D'\cup L(D')$, since every rejection has an earlier accepted neighbor. Conversely, induction shows that each member of $D'$ is accepted by independence and every other point rejected by its earlier witness. In this interval only $X=S\sqcup Y$, $S\subseteq D'$, $Y\subseteq L=L(D')$, occur, with coefficient
\[
(-1)^{|D'|-|S|}\sum_{Y\subseteq J'\subseteq L}(-1)^{|J'|-|Y|}
 =(-1)^{|D'|-|S|}\mathbf1_{Y=L}.
\]
This proves (4.3), including the forced product for $D'=\varnothing$, which is $F$ when $O=\varnothing$.

Anchors force all gates internal to incoming $s$-balls. Summing (3.4) over $2^{|D'|}$ terms gives
\begin{equation}
\label{eq:4.4}
\|T(I,D')\|\le2^{|D'|-aw|I|}. \tag{4.4}
\end{equation}
Call incoming anchors and points of $D'$ events. For every event $x$, $T(I,D')G_{D(x,s)}=0$. For $x=x_i$ incoming, place $h_i$ last in the disjoint product $E_I$ and use (3.5). For $x\in D'$, pair $S_0$ and $S_0\cup\{x\}$ for each $S_0\subseteq D'\setminus\{x\}$, keeping $O,D',L(D')$ fixed. Insert the omitted gates at $x$ one by one in their original positions. Each telescoping difference is $P(-h_j)Y'$ with $x_j=x$ and $Y'$ a detection subsequence. By (3.5) this difference annihilates the ball kernel even for noncommuting gates. Pairing is essential here.

Scan the incoming anchors in vertex order, accepting an anchor exactly when it is farther than $20s$ from all earlier accepted ones. Denote the resulting maximal independent set by $U_I$ and put $U=U_I\sqcup D'$. It is independent by forcing, covers every event within $20s$, and satisfies $|D'|\le|U|\le|I|+|D'|$. For $x\in U$ the balls $C_x=D(x,s)$ are disjoint. Let $H_{C_x}^+$ invert $H_{C_x}$ on its range and vanish on its kernel. By (1.2) its norm is at most $\gamma^{-1}$. Cancellation permits successive right insertions of $I-G_{C_x}=H_{C_x}^+H_{C_x}$. Commuting factors only between distinct balls gives
\begin{equation}
\label{eq:4.5}
T(I,D')=\sum_{(j_x:X_{j_x}\subseteq C_x)_{x\in U}}
 \left[T(I,D')\prod_{x\in U}H_{C_x}^+\right]E_{J'},\qquad
 J'=\{j_x:x\in U\}. \tag{4.5}
\end{equation}
Each inverse precedes its penalty. A termless ball gives zero by cancellation and an empty sum. Each chosen anchor lies within $s$ of its unique center. Their mutual distances exceed $20s-2s=18s$, and every event lies within $21s$ of some chosen anchor.

\subsection{Histories and fixed roots}

Start with $I_m=\varnothing$. Segment $t=m,\ldots,1$ chooses $D_t,U_t$ by (4.3)--(4.5) and passes $J'=I_{t-1}$ directly to the next segment. Keeping the signed sums intact gives histories $\mathcal H$ with
\begin{equation}
\label{eq:4.6}
\begin{aligned}
 F^m&=\sum_{\mathcal H}Z_{\mathcal H},\qquad
 Z_{\mathcal H}=\left(\prod_{t=m,\ldots,1}
 \left[T(I_t,D_t)\prod_{x\in U_t}H_{C_x}^+\right]\right)E_{I_0},\\
 k&=\sum_{t=0}^{m-1}|I_t|=\sum_{t=1}^m|U_t| .
\end{aligned}\tag{4.6}
\end{equation}
Time decreases rightward. Each penalty occurs once. Since $|D_t|\le|I_{t-1}|\le |I_t|+|D_t|$, one has $\sum_t|D_t|\le k$ and $|I_0|\le |I_1|+n\le k-|I_0|+n$, also for $m=1$. There are $k$ inverses and $k-|I_0|$ incoming penalties at positive times. Thus (4.4) and $h_0=1+\lceil\log_2(1/\gamma)\rceil$ give
\begin{equation}
\label{eq:4.7}
\|Z_{\mathcal H}\|\le 2^k\gamma^{-k}2^{-aw(k-|I_0|)}
 \le 2^{h_0k-aw(k-n)/2}. \tag{4.7}
\end{equation}

\textbf{The spacetime graph.} Set $D_0=U_0=\varnothing$ for bookkeeping. The set of event coordinates is
\[
\mathscr Q=(\operatorname{anc}(I_0)\times\{0\})
 \ \cup\ \bigcup_{t=1}^m
   \bigl((\operatorname{anc}(I_t)\sqcup D_t)\times\{t\}\bigr).
\]
The separation tests and forcing give at most one event at each $(x,t)$. There are $k$ penalty events and at most $k$ new events. Define $\mathscr G=(\mathscr V,\mathscr E)$ by
\[
\mathscr V=\mathscr Q\cup\{(x,0):(x,t)\in\mathscr Q\}
               \cup(\mathcal T\times\{0\})\subseteq V\times\{0,\ldots,m\}.
\]
Merge coincident coordinates, retaining the event, if any, even at a root. Thus $|\mathscr V|\le n+4k$. The local edges join all distinct $(x,t),(y,t')\in\mathscr V$ satisfying
\[
|t'-t|\le1,\qquad d_*(x,y)\le24s.
\]
List $\mathcal T=\{r_1<\cdots<r_n\}$ in vertex order. Let $\mathscr E$ be the union of the local edges and the chain edges joining $(r_q,0)$ to $(r_{q+1},0)$ for $1\le q<n$. If this pair is also local, the chain designation specifies its use in the traversal below.

Every vertex reaches a root using only local edges. First, each positive-time event is within $20s$ of a center in $U_t$ and hence within $21s$ of the anchor of that center's penalty in $I_{t-1}$. Following these one-step edges reaches $I_0$. Second, for every $i\in I_t$, $0\le t<m$, its projection $(x_i,0)$ is within $s$ of the projection of its generating center in $U_{t+1}$. A center in $D_{t+1}$ projects to a root. A center in $\operatorname{anc}(I_{t+1})$ allows the same argument at index $t+1$. These indices strictly increase until a new event is reached, since $I_m=\varnothing$. Skip coincident projections along this path. New events already project to roots. This proves reachability also for all auxiliary projections, without using an edge from a positive time directly to its projection.

Use simultaneous breadth-first search from all roots on the local edges, with fixed orders for roots and neighbors. Retain the first parent of every nonroot. Each parent decreases the graph distance to the root set by one, so the parent edges form $n$ trees, including isolated roots, with exactly $|\mathscr V|-n\le4k$ edges. This is the forest used in Appendix~\ref{app:thm1b}.

\textbf{Encoding and decoding.} Suppose $n>0$. Join the trees by the $n-1$ chain edges and make a depth-first traversal of the resulting tree from $(r_1,0)$, ordering the children by the ambient indices below. Record both descents and returns. The number of moves is
\[
2\bigl((|\mathscr V|-n)+(n-1)\bigr)=2(|\mathscr V|-1)\le 2(n+4k).
\]
Pad the movement word with stays to length $2(n+4k)$. The alphabet at $(x,t)$ is indexed in $\{0,\ldots,d_0\}$ as follows.

\begin{enumerate}
\item Index $0$ leaves the coordinate unchanged.
\item Indices $1,2$ are available at a root $(r_q,0)$ for movement to $(r_{q-1},0)$ and $(r_{q+1},0)$, respectively, when that neighbor exists.
\item Starting at index $3$, enumerate $(\Delta t,y)$ in the order $-1,0,+1$ for $\Delta t$ and in vertex order for $y\in D(x,24s)$. The move replaces $(x,t)$ by $(y,t+\Delta t)$. Unused indices, self-loops in this list and moves outside the time interval are disallowed.
\end{enumerate}

The largest possible index is at most $2+3\lceil f(24s)\rceil=d_0$. These lists are computed from the ambient geometry and root list, independently of which vertices are present. Attach a separate stream of marks in order of first visits, including the starting root before the first move. The choices are an empty mark, a new event with a bit for membership in $S_t$, or a penalty with its local term index and a bit for selection in $U_t$. The selection bit is fixed to zero at time zero. For the merged histories the unused switch bits can all be fixed to zero. This gives at most $1+2+2\rho=L_0$ choices per vertex. Pad the mark stream to $n+4k$ entries with empty marks.

The decoder starts with the known site $r_1$ and time zero, reads the initial mark and maintains a set of visited coordinate pairs. For each index it performs the indicated move, consuming exactly one more mark if the resulting pair has not yet been visited. Root-chain moves preserve time zero. At a local step the known current site determines the list and hence both $y$ and $\Delta t$. Induction on the steps recovers the exact site and time at every visit, including repeated visits to a site at different times. Stays consume no marks. The visited set also tells the decoder where the unused mark padding begins.

Initialize the table on $V\times\{0,\ldots,m\}$ to empty. At each marked penalty $(x,t)$ put the recovered term in $I_t$ and, if selected, put $x$ in $U_t$. At a new event put $x$ in both $D_t$ and $U_t$, reading its membership in $S_t$ when switch bits are included. Vacant roots and auxiliary projections carry no additional decisions. The disjoint $C_x$, $x\in U_t$, uniquely assign the penalties of $I_{t-1}$ in (4.5) by label inclusion. The sets $\mathcal F(I_t)$ and $L(D_t)$ are deterministic. Thus the table recovers $(I_t,D_t,U_t)_{t=0}^m$ and every included switch choice. Empty times, including any leading empty segments, are the unfilled slices of the prescribed interval. This is a left inverse to the encoding at fixed $m,k$. No absolute times or lengths of temporal gaps need to be transmitted.

Consequently the number of histories, even with switch choices, is bounded uniformly in $m$ by
\begin{equation}
\label{eq:4.8}
(1+d_0)^{2(n+4k)}L_0^{n+4k}\le2^{H_*(n+4k)}. \tag{4.8}
\end{equation}
When $n=0$, $O$ is always empty. Descending induction from $I_m=\varnothing$ leaves only the empty history with $k=0$, again satisfying (4.8).

\subsection{A single global truncation}

For an integer $K\ge\max(1,2n)$ take
\[
m=\left\lceil\max\{1,4\beta/(a_{\rm gl}w)\}K\right\rceil,\qquad
 M=M_K=\sum_{\mathcal H:\ k\le K}Z_{\mathcal H}.
\]
For $k>K$, (3.1), (4.7), (4.8) and $n<k/2$ bound the sum of norms at level $k$ by
\[
2^{H_*(n+4k)+h_0k-aw(k-n)/2}
 \le 2^{(5H_*+h_0-aw/4)k}\le2^{-3\beta k}.
\]
The global rate (3.7) gives $\|F^m-G\|\le2^{-a_{\rm gl}wm}\le2^{-4\beta K}$. The geometric tail adds at most $2^{-3\beta(K+1)}/(1-2^{-3\beta})$. Each contribution is at most $2^{-\beta K}/2$ since $\beta\ge2$ and $K\ge1$. We obtain
\begin{equation}
\label{eq:4.9}
\|M-G\|\le2^{-\beta K},\qquad MG=GM=G. \tag{4.9}
\end{equation}
Indeed, the empty history is a gate subsequence fixing $G$ on both sides. Once an event occurs, its nonempty center set passes at least one penalty at every subsequent step, so $E_{I_0}G=0$. The leftmost nonempty segment has $I_t=\varnothing$, $D_t\ne\varnothing$. Left multiplication by $G$ reduces every gate product there to $G$, giving the coefficient $(1-1)^{|D_t|}=0$. Truncation preserves these complete signed sums.

\section{Proof of Theorem 1(b): First-Admissible-Cut Resummation and Band-Recording Barrier}
\label{app:thm1b}

\noindent\textit{Proof strategy.}---Proposition~D.1 at the end of this appendix proves that any admissible band-recording partition fixing the full event data inside one chosen band---including the first-admissible-cut selector below, whose record $(j,k_L,k_R,\mathcal{B})$ retains an $O((K/p)\log(2p))$ cost on polynomial-growth geometries in Eq.~\eqref{eq:5.4}---requires at least $\exp[\Omega((K/p)\log p)]$ classes. Within this controlled record cost, assigning each surviving history ($k\le K$ retained in $M_K$) to the \emph{first} candidate cut whose local band load satisfies $u_j\le U=2\mu K/p$ guarantees exact splicing: local validity checks read within distance $20s$ inside the $\ge 24s$-buffered band (scale $\ell=50s$) and the nesting inclusion $W_i\cap A_j\subseteq W_j$ ($i<j$) preserves all earlier rejections $u_i>U$, yielding a Cartesian-product bijection across $A_j$. Optimizing $p$ yields arbitrary linear slope on general sub-exponential graphs and $\sqrt{BK\log(2+K/B)}$ on rectangular lattices.

\subsection{The first admissible cut}

Expand (4.3) in every retained history of (4.6). In Subsections~D.1--D.4 a complete history $\mathcal H$ includes all the subsets $S_t\subseteq D_t$. It indexes a signed ordinary product occurrence. Keep zero products and distinct occurrences of equal matrices. Admissibility here depends only on the choices in the expansion and on $k\le K$.

\textbf{Anchored tables.} Store the events of $\mathscr Q$ at their anchors $(x,t)$ with the marks of Appendix~\ref{app:forests}. A penalty $i\in I_t$ stores $\ell(i)$ in the global ordering restricted to $x_i$, together with the greedy bit at positive times. A new event stores its switch bit. Every other entry is empty. Thus the table distinguishes even two terms with identical support and anchor. Let $e_{\mathcal H}(x,t)$ be the indicator of a nonempty entry, including penalties at time zero and excluding vacant roots and auxiliary projections. Write $u_i=\sum_{x\in W_i,\,0\le t\le m}e_{\mathcal H}(x,t)$. There are at most $2K$ events, so
\begin{equation}
\label{eq:5.1}
\sum_{i=1}^p u_i\le2\mu K,\qquad U=2\mu K/p,\qquad
 j=\min\{i\in\{1,\ldots,p\}:u_i\le U\} \tag{5.1}
\end{equation}
selects a unique index by averaging. Record $(j,k_L,k_R,\mathcal B)$, where $k_L,k_R$ count the penalties in $k$ by anchor in $A_j,A_j^c$ respectively. The scalar tuple has at most $p(K+1)^2$ choices. Here $\mathcal B$ specifies the entire table on $W_j$ at all times, including all applicable bits. List just the nonempty entries with their positions and times, interpreting every omission as empty. In particular $\mathcal B$ fixes $u_j$.

\textbf{Local tests.} The following conditions characterize tables of the expansion before applying the truncation and cut selection.

\begin{enumerate}
\item At each $(x,t)$ there is at most one event, of the stated form. A penalty uses a valid index at $x$, $I_m=\varnothing$, and time zero permits only penalties with the unused bit fixed. A new event requires $t\ge1$ and $x\in\mathcal T\cap\mathcal A$.
\item In each slice distinct penalty anchors are more than $10s$ apart. New anchors are more than $20s$ from each other and from every incoming anchor. Thus $D_t\subseteq O$ is independent. There is no maximality condition on $D_t$.
\item At $t>0$ the selected incoming anchors are pairwise more than $20s$ apart. Each rejected incoming anchor has an earlier selected incoming neighbor within $20s$. In vertex order, if the earlier bits match the greedy scan, a selected bit has no earlier obstruction and a rejected bit has the indicated obstruction. Induction forces exactly the deterministic scan. Adjoin all of $D_t$ to the selected anchors to obtain $U_t$.
\item For every $t\ge1$ form the relation $x\in U_t$, $i\in I_{t-1}$, $X_i\subseteq C_x$. Require degree one at every center and every penalty. A center checks only penalties with anchors in $D(x,s)$, since $x_i\in X_i$. Conversely a penalty checks only centers in $D(x_i,s)$. In either direction check inclusion of the \textbf{entire} fixed $X_i$ using $(x_i,\ell(i))$. Disjointness of the balls makes the assignment unique.
\end{enumerate}

Every history satisfies the tests. Conversely, starting at $I_m=\varnothing$, tests 1--2 allow $D_t$ and the indicated subset $S_t$ in (4.3). Test 3 gives its centers and test 4 produces exactly the allowed choices in (4.5) with output $I_{t-1}$. Descending induction constructs a history with the given table. No choice of forest, or of an intermediate subset in the derivation of (4.3), is part of that history.

\textbf{Supports and order.} A label $X_i$ meeting both sides contains a site opposite its anchor $x_i$, at distance at most $R_0\le s$. A ball $C_x$ meeting both sides contains a site opposite $x$ at distance at most $s$. In either case the anchor or center belongs to $W_j$. In fact, for a crossing support contained in $D(x,s)$, each $y\in D(x,20s)$ is within $21s$ of a support point opposite $y$. Thus every entry needed near that anchor is in the band. If a support meets both the band and its complement, the same rule of ownership by anchor still applies. A one-sided support can have its anchor outside the band. Its full label is read from the global specification, even at sites where there is no table entry. For a crossing penalty anchored in $A_j$, the left entry uniquely specifies $X_i\cap A_j$ and $X_i\cap A_j^c$ and the operator on their union. If anchored in $A_j^c$, the right entry supplies exactly the same information. In both cases the penalty entry is also in the common band table. For a detection gate the fixed slot itself identifies the label, even if the anchor carries no event. For an inverse on either side the center identifies $C_x$ and both of its intersections with the sides. Its defining sum $H_{C_x}$ includes all terms with $X_i\subseteq C_x$, independently of switch choices or anchor sides.

For each $t$, write $L(D_t)$ with the optional set computed from $I_t$. A detection slot at anchor $z$ is active if $z\in\mathcal F(I_t)$, or, for $z\in O$, if either $z\in D_t$ with switch bit one or $z\notin D_t$ with some earlier $y\in D_t$ within $20s$. The last test ignores the bit of $y$. This rule uses entries at distance at most $20s$ from $z$. It activates every occurrence at $z$ in its original round and color position. Different labels at $z$ keep their individual positions, including when their projectors fail to commute.

Explicitly, the signed product reconstructed from a table is
\[
(-1)^{\sum_{t=1}^m |D_t\setminus S_t|}
 \left(\prod_{t=m,\ldots,1}
 \left[E_{I_t}\,F_{I_t}(L(D_t)\cup S_t)
             \prod_{x\in U_t}H_{C_x}^+\right]\right) E_{I_0}.
\]
The displayed order is left to right, with the earliest acting detection gate on the right of its subsequence. Penalties and inverses within their respective disjoint groups use the fixed orders of Appendix~\ref{app:forests}. This recovers every occurrence, including the choice and placement of a single penalty among labels at the same anchor.

\textbf{Cartesian-product bijection.} Fix a realized record $R=(j,k_L,k_R,\mathcal B)$ and write $\mathscr H_R$ for the set of complete histories giving $R$. Let $\mathscr L_R,\mathscr R_R$ be the images of $\mathscr H_R$ under restriction to entries anchored in $A_j,A_j^c$, respectively. Attach the same fixed table $\mathcal B$ to each restriction so that both are defined on $W_j$. Agreement there, including at empty entries, is automatic. We claim
\[
\mathscr H_R\ \longrightarrow\ \mathscr L_R\times\mathscr R_R,\qquad
 \mathcal H\longmapsto(\mathcal H|_{A_j},\mathcal H|_{A_j^c})
\]
is a bijection. Every history gives a pair of consistent restrictions. Their union by anchor recovers the full table and hence the unique ordered occurrence just described. This proves injectivity.

For surjectivity, take any pair in the product. Choose full histories $\mathcal H,\mathcal H'\in\mathscr H_R$ realizing its left and right members, respectively. Form $\widetilde{\mathcal H}$ from the left entries of $\mathcal H$ and the right entries of $\mathcal H'$. For a test centered at $x$, entries read on the same side come from its own history. Every entry read on the opposite side is at distance at most $20s$ from $x$, hence belongs to $W_j$ and agrees in both histories. This includes comparisons across consecutive times in test 4. The selection of a center there is read directly from its event mark, whose validity is independently checked by test 3. Full support inclusion uses only fixed geometry and the decoded index. Each test therefore has the same result as in the history supplying its center. The glued table is admissible and reconstructs a signed occurrence, including when the resulting operator vanishes.

The glued table has the recorded counts $k_L,k_R$, so $k=k_L+k_R\le K$. Its band load is the prescribed $u_j\le U$. For every $i<j$,
\[
u_i(\widetilde{\mathcal H})-u_i(\mathcal H')
 =\sum_{x\in W_i\cap A_j,\,0\le t\le m}
 (e_{\mathcal H}(x,t)-e_{\mathcal H'}(x,t))=0
\]
because $W_i\cap A_j\subseteq W_j$. Thus $u_i(\widetilde{\mathcal H})=u_i(\mathcal H')>U$ for every earlier index. No condition is imposed on later loads. The glued history has record $R$ and restricts to the chosen pair. This proves surjectivity and shows that restriction and gluing are mutual inverses.

If $W_j=\varnothing$, no local comparison can cross the cut and no support crosses. If the band merely has an empty record, both histories agree there on all absences. An empty side contributes one restriction with its prescribed boundary data. Equality $u_i=U$ qualifies in (5.1), and the minimum index resolves ties even for repeated candidate sets. Threshold equality in the box construction was assigned to $A_i$ by $\ge$. At $j=1$ there are no earlier tests, at $j=p$ no later indices, and at $p=1$ neither. Components at infinite distance from $A$ in the shell construction stay outside the candidates and cannot be read by a test from another component. For $n=0$ the sole empty history selects $j=1$ and both restriction sets are singletons.

\subsection{Rank of a class sum}

Fix a record $R$ of Appendix~\ref{app:thm1b}. The operator Schmidt rank is the minimum number of product operators in an expansion across the specified cut. Concatenating expansions proves subadditivity, and multiplying them proves submultiplicativity. We first work across $A_j|A_j^c$.

Reserve slots in the displayed product of Appendix~\ref{app:thm1b} for every possible penalty, detection gate and inverse in the prescribed order. Fill absent slots by identities. Assign the following full supports to the slots, even when a particular operator acts trivially on part of its label.

\begin{itemize}
\item A penalty $h_i$ for $i\in I_t$, $0\le t\le m$, has support $X_i$.
\item An inverse $H_{C_x}^+$ for $x\in U_t$, $1\le t\le m$, has support $C_x=D(x,s)$.
\item A detection gate $I-h_i$ in round $1,\ldots,w$ of segment $t$, $1\le t\le m$, has support $X_i$.
\end{itemize}

For each of these three families partition the slots by whether the assigned support is contained in $A_j$, is contained in $A_j^c$, or meets both sides. This partition uses the full support even when the anchor or center alone would place the slot on one side. For a crossing slot every entry deciding its presence lies in $W_j$ by the $21s$ bound and the activation rule of Appendix~\ref{app:thm1b}. Thus the entire list of active crossing slots and their operators is fixed throughout the class. A one-sided slot has its anchor or center on that side and reads only prescribed band entries across the cut. Its value, including possible absence, depends only on that side's restriction with $\mathcal B$ attached.

\textbf{Witness Lemma.} There are at most $u_j$ crossing inverses, $u_j$ crossing penalties and $\rho w f(20s)u_j$ active crossing detection gates in each occurrence of the class.

\textbf{Proof.} (a) If $C_x$ crosses for $x\in U_t$, then $x$ is within $s\le24s$ of the opposite side. Since $U_t\subseteq\operatorname{anc}(I_t)\sqcup D_t$, $(x,t)$ is a band event contributing one to $u_j$. There is just one inverse slot for that selected center in that segment. The assignment of crossing inverses to these events is injective over $t=1,\ldots,m$, as different times give different events. There are no inverse slots at time zero. In particular an inverse generating a penalty in $I_0$ is counted at $t=1$.

(b) If $X_i$ crosses for $i\in I_t$, then $x_i$ is within $R_0\le24s$ of the opposite side because $X_i\subseteq D(x_i,R_0)$. Charge the slot to $(x_i,t)$ in $W_j$. At most one penalty is chosen at that spacetime site, even if many terms share its anchor. Every penalty occurs just once in (4.6), including each penalty in $E_{I_0}$. This is again an injection into the $u_j$ events.

(c) Let $I-h_i$ be active in segment $t$ with $X_i$ crossing. Its anchor $x_i$ belongs to $\mathcal T$ and is within $R_0$ of the opposite side. If forced, it must have an incoming anchor $x\in\operatorname{anc}(I_t)$ within $20s$. Use $(x,t)$ as witness. If optional and in $D_t$, it has switch bit one and witnesses itself. Otherwise activity requires $x_i\in L(D_t)$, so an earlier $y\in D_t$ within $20s$ witnesses it, regardless of the bit at $y$. In case of several choices use the first in vertex order.

In each case the witness $(z,t)$ has $d_*(z,x_i)\le20s$. If $z$ is on the side of $x_i$, use a point of $X_i$ on the opposite side. If $z$ is on the other side, use $x_i$ itself. Hence $z$ is within $20s+R_0\le21s\le24s$ of its own opposite side and belongs to $W_j$. A given event can witness only gates in its segment, at anchors in $D(z,20s)$. There are at most $f(20s)$ such anchors, at most $\rho$ labels per anchor and $w$ occurrences per label in the segment. Time-zero events witness no detection gates. This proves all three bounds. \hfill$\square$

An operator on $v$ sites expands in tensor products of local matrix units in at most $d^{2v}$ terms. A crossing inverse therefore costs at most $d^{2f(s)}$ terms, and a crossing penalty or detection gate at most $d^{2f(R_0)}$. Multiplying the three bounds in the lemma gives at most
\[
\bigl(d^{2f(s)}\bigr)^{u_j}
 \bigl(d^{2f(R_0)}\bigr)^{u_j}
 \bigl(d^{2f(R_0)}\bigr)^{\rho w f(20s)u_j}
 =2^{D_*u_j}
\]
joint choices of matrix units, where
\begin{equation}
\label{eq:5.2}
D_*=2\log_2 d\, [f(s)+(1+\rho w f(20s))f(R_0)]. \tag{5.2}
\end{equation}
One event may witness an inverse, a penalty and several gates. The three factors count these contributions separately.

Use the same crossing expansions throughout the class. For a joint choice $\nu$, absorb its scalar coefficients on the left. Assign each minus sign for $x\in D_t\setminus S_t$ to the side of $x$ exactly once. Multiply the local factors on each side in the original slot order to obtain $L_\nu(\sigma_L)$ and $R_\nu(\sigma_R)$ for restrictions $\sigma_L,\sigma_R$. By the bijection of Appendix~\ref{app:thm1b} the full class sum is
\[
\sum_\nu\left(\sum_{\sigma_L\in\mathscr L_R}L_\nu(\sigma_L)\right)\otimes
          \left(\sum_{\sigma_R\in\mathscr R_R}R_\nu(\sigma_R)\right).
\]
It has rank at most $2^{D_*u_j}$ across the candidate cut. To move a site across a cut, expand the factor containing that site in its at most $d^2$ matrix units and adjoin each unit to the opposite factor. Returning from $A_j$ to $A$ thus costs at most $d^{2V_p}$ per class before adding ranks. This cost remains when $n=0$.

\subsection{Sparse records from the forest}

Traverse the forest of Appendix~\ref{app:forests} without chain edges, depth first in root order. For each realized band table choose any one history realizing it. Returns included, the length is at most $8K$. Encode the $u=u_j$ marked events at first visits only. For $u>0$ one has $n\ge1$. Allocating counts among trees takes at most $\binom{n+u-1}{u}\le2^{n+u}$ choices by weak composition. Measure $b_i$ steps from the preceding mark in that tree, initially from its known root. A marked root costs zero steps. Omit intertree jumps and final returns, so $\sum b_i\le8K$. The next endpoint has at most $(2b_i+1)f(24sb_i)$ choices from the decoded point, since time changes by at most one per step. At zero steps the endpoint is unique. Time boundaries can only reduce the count. The endpoint index in a fixed order and the label recover each mark without the forest.

Adding a slack coordinate gives $\binom{8K+u}{u}$ step vectors, at most $[e(1+8K/u)]^u$ since $\log(u!)\ge\int_1^u\log x\,dx$. Including the $L_0$ labels, the binary logarithm of the number of band records at fixed $u,j$ is bounded by
\begin{equation}
\label{eq:5.3}
n+u\log_2(2L_0)+u\log_2[e(1+8K/u)]
 +\max_{\substack{b_i\in\mathbb N_0\\\sum b_i\le8K}}
 \sum_{i=1}^u\log_2[(2b_i+1)f(24sb_i)]. \tag{5.3}
\end{equation}
For $u=0$ only the empty record occurs. Summing over $0\le u\le\min(2K,\lfloor U\rfloor)$ costs at most $\log_2(2K+1)$ additional bits.

In growth bounds only, $k$ in $(1+t)^k$ denotes the polynomial growth exponent of Theorem 2. If $f(t)\le C(1+t)^k$ ($k\ge1$), concavity of $\log(1+x)$ bounds the maximum by $C'u[1+\log(1+8K/u)]$. For $f(t)\le C e^{ct^\theta}$, $0<\theta<1$, add $C'u^{1-\theta}K^\theta$ by concavity of $x^\theta$. The derivative of $u\log(1+cK/u)$ is nonnegative since $\log(1+x)\ge x/(1+x)$. Thus $u\le U=2\mu K/p$ gives
\[
u[1+\log(1+8K/u)]\le C K\log(2p)/p,\qquad
 u^{1-\theta}K^\theta\le C K p^{-(1-\theta)}
\]
with the continuous values at zero. Adding $D_*u+2V_p\log_2d$ and the scalar and length counts $\log_2[p(K+1)^2(2K+1)]$ gives
\begin{equation}
\label{eq:5.4}
\begin{aligned}
 \log_2\operatorname{OSR}_A(M_K)
 &\le C[V_p+n+\log(2K+1)+\log(2p)+K\omega(p)],\\
 \omega(p)&=
 \begin{cases}
 \log(2p)/p &\text{polynomial growth, including boxes},\\
 p^{-(1-\theta)} &\text{stretched exponential growth}.
 \end{cases}
\end{aligned}\tag{5.4}
\end{equation}
Here $\log(2p)=O_\theta(p^\theta)$ in the second case.

For arbitrary subexponential growth set $C_\eta=\sup_{b'\in\mathbb N_0}(2b'+1)f(24sb')2^{-\eta b'}$. This is finite for every $\eta>0$, since the logarithm of the prefactor is $o(b')$. The maximum in (5.3) is at most $8\eta K+u\log_2 C_\eta$. Choose $8\eta\le\varepsilon/4$, then $p=p_\varepsilon$ large enough that $C[\log(2p)+\log_2 C_\eta]K/p$ bounds the remaining $u$-dependent costs and is at most $\varepsilon K/4$. Finally (4.1) permits $K\ge C_\varepsilon B$ to cover $2n$ and absorb all volume and logarithmic costs in $\varepsilon K/2$. This order leaves (3.2) fixed.

\subsection{Optimization and proof of Theorem 1(b)}

For $0<\varepsilon\le1/2$ write $L=\log(2/\varepsilon)$ and $P=\varepsilon^{-1}L$. In the stretched exponential case put $q=\theta/(1-\theta)$. Larger slopes may use $1/2$. Round the following sufficient choices up. Constants may vary with the fixed local and growth parameters.
\begin{equation}
\label{eq:5.5}
\begin{array}{c|c|c|c}
 &p&K_\varepsilon/B&\varepsilon K_\varepsilon/B\\ \hline
 \text{Rectangular lattices}&CP&C\varepsilon^{-2}L&O(\varepsilon^{-1}L)\\
 \text{Polynomial shells }(k\ge1)&CP&C\varepsilon^{-1}P^k&O(P^k)\\
 \text{Stretched exponential shells}&C\varepsilon^{-1/(1-\theta)}
 &C\varepsilon^{-1}\exp(C\varepsilon^{-q})&\exp[O(\varepsilon^{-q})]\\
 \text{Subexponential shells}&p_\varepsilon&C_\varepsilon&O(\varepsilon C_\varepsilon)
\end{array}\tag{5.5}
\end{equation}
For the first three rows enlarge the coefficient of $p$ to meet all geometric lower bounds and make $C\omega(p)\le\varepsilon/3$. For $p=\lceil cP\rceil$, use $\log(2p)\le C'(1+\log c)L$ and $(1+\log c)/c\to0$. For the third row $p^{-(1-\theta)}\le c^{-(1-\theta)}\varepsilon$. By (4.1)--(4.2), $(V_p+n)/B$ is bounded respectively by $Cp, Cp^k, C\exp(Cp^\theta)$. Enlarging the constants in $K_\varepsilon$ ensures $K\ge\max(1,2n)$ and $C[V_p+n+\log(2p)]\le\varepsilon K/3$. Finally $\log(2K+1)/K$ decreases by $\log(1+x)\ge x/(1+x)$, and at $K=cP$ is $O(\varepsilon(1+\log c)/c)$. All rows can absorb this cost uniformly for every larger integer. The last row uses the successive choices in Appendix~\ref{app:thm1b}. Together with (4.9) this proves the arbitrary-slope AGSP bound
\begin{equation}
\label{eq:5.6}
\log_2\operatorname{OSR}_A(M_K)\le\varepsilon K
 \qquad(K\ge K_\varepsilon). \tag{5.6}
\end{equation}

For boxes set $x=K/B$ and $p=\lceil\sqrt{x\log(2+x)}\rceil$. Since $p/x\to0$, for $x\ge x_0$ all lower bounds hold. Both $pB$ and $K\log(2p)/p$ are $O(B\sqrt{x\log(2+x)})$, while $\log(2K+1)=O(B+\log(2+x))$. Multiplying (5.4) by $\log 2$ therefore gives
\begin{equation}
\label{eq:5.7}
\log\operatorname{OSR}_A(M_K)\le C_D B\sqrt{(K/B)\log(2+K/B)}. \tag{5.7}
\end{equation}
The operator may depend on $K$ and the choice of $p$. \hfill$\square$

\subsection{A limitation of complete band records}

Let $\Omega_K^\times$ consist of the nonzero signed ordinary product occurrences $\omega$ in the expansion of $M_K$ from Appendix~\ref{app:thm1b}. An occurrence is indexed by its complete history with the $S_t$ specified and carries the sign $(-1)^{\sum_t|D_t\setminus S_t|}$. Test for a nonzero operator before identifying any matrices or summing any signs. Equal matrices from different histories give distinct occurrences. We impose the nonzero restriction only for the counting statement in this subsection.

For each candidate index $j$ define $\mathcal B_j^0(\omega)$ to be the list of all events in $W_j$, ordered by time and then site, with their exact positions, times, types and term labels. For a penalty use its anchored term index, and for a new event the anchor specifies the entire switched list of labels. Include the deterministic selection marks, with the unused mark fixed at time zero. Let $\mathcal B_j^1(\omega)$ additionally include the switch bits of new events in the band. Omitted positions are empty in both records.

An \textbf{admissible band-recording partition} $\mathcal P$ of $\Omega_K^\times$ is a disjoint cover by nonempty classes $\mathcal C$, each assigned one index $j(\mathcal C)\in\{1,\ldots,p\}$ and a fixed record $\mathcal B(\mathcal C)$ such that
\[
\mathcal B_{j(\mathcal C)}^\delta(\omega)=\mathcal B(\mathcal C)
 \quad\text{for all }\omega\in\mathcal C.
\]
Here $\delta=1$ fixes band switch bits and $\delta=0$ allows their signed summation within a class. In either convention the index is common to the class before summation. Equivalently, given a selector $J_{\rm cut}:\Omega_K^\times\to\{1,\ldots,p\}$, put
\[
R_\delta(\omega)=
 \bigl(J_{\rm cut}(\omega),\mathcal B_{J_{\rm cut}(\omega)}^\delta(\omega)\bigr),
 \qquad
 \omega\sim_\delta\omega'\ \Longleftrightarrow\
 R_\delta(\omega)=R_\delta(\omega').
\]
Equality of records is an equivalence relation. Each occurrence lies in exactly one nonempty fiber, so the fibers form an admissible partition. Any admissible partition refines the fibers for the selector taking the assigned index on each class. The selector need not satisfy (5.1). The bound below uses only the penalty entries, so it also holds if selection marks are omitted or if only some switch bits are fixed.

\textbf{Proposition~D.1 (Combinatorial Barrier for Band-Recording Schemes).} For arbitrarily long open qubit chains with the reflected candidates, every admissible band-recording partition requires at least $\exp[\Omega((K/p)\log p)]$ classes for sufficiently large $p$ and $K/p$. The chains have a common positive lower bound on all induced gaps.

\textbf{Proof.} On a finite open chain put the rank-one projection $h_r$ on the edge $X_r=\{r,r+1\}$ with anchor $r$, projecting locally onto
\[
v=(|01\rangle-\tau|10\rangle)/\sqrt{1+\tau^2},\qquad
 \tau=1/4,\qquad \kappa=\tau/(1+\tau^2).
\]
The vacuum is a zero mode. On three consecutive sites the two range bases $v\otimes|a\rangle$ and $|b\rangle\otimes v$, $a,b\in\{0,1\}$, have overlap matrix $-\kappa I$ by expansion. Tensoring by the identity on remaining sites, Cauchy--Schwarz gives
\[
2\operatorname{Re}\langle h_r u,h_{r+1}u\rangle
 \ge -2\kappa\|h_r u\|\,\|h_{r+1}u\|
 \ge -\kappa(\|h_r u\|^2+\|h_{r+1}u\|^2).
\]
Nonadjacent terms are commuting projections, so their products are positive. In the square of any induced sum $H_C=\sum_{r:X_r\subseteq C}h_r$, each diagonal term is $h_r$ and loses at most $2\kappa h_r$ in the adjacent-pair bounds. Hence $H_C^2\ge(1-2\kappa)H_C$, which gives (1.2) with $\gamma=1-2\kappa>0$. Use $d=2$, $R_0=1$, $\rho=2$, $f(u)=2u+1$ and fix $w$ by (3.1), independently of the length. Thus $s=1+c_0w\ge3$.

\textbf{Finite chain and gate order.} Take
\[
N_{\rm ch}=8(p+s),\qquad V=\{0,\ldots,N_{\rm ch}-1\},\qquad
 \mathcal A=\{0,\ldots,N_{\rm ch}-2\},\qquad
 M_{\rm ch}=N_{\rm ch}/2.
\]
Use $A=\{0,\ldots,M_{\rm ch}-1\}$ and the reflected $\mathcal T,A_j,W_j$ of Appendix~\ref{app:forests} for $D=1$. Use increasing site and term orders. Give even edges the first color and odd edges the second, leaving the remaining colors empty. Identifying edge labels with their anchors, for $I\subseteq\mathcal A$ and $X\subseteq O=\mathcal A\setminus\mathcal F(I)$ set
\[
\begin{aligned}
 \mathcal F(I)&=\{r\in\mathcal A:r\notin\mathcal T
                      \ \text{or}\ |r-i|\le20s\text{ for some }i\in I\},\\
 \mathcal A_I(X)&=\mathcal F(I)\cup X,\\
 F_I(X)&=\left[
 \left(\prod_{\substack{r\in\mathcal A_I(X)\\r\ {\rm odd}}}(I-h_r)\right)
 \left(\prod_{\substack{r\in\mathcal A_I(X)\\r\ {\rm even}}}(I-h_r)\right)
 \right]^w .
 \end{aligned}
\]
In $I-h_r$ the symbol $I$ denotes the identity. Within a color execute gates in increasing order, earliest on the right. The even layer acts first in each of the $w$ rounds. In particular $F_{\{i\}}(\varnothing)$ retains every edge outside $\mathcal T$ and every edge with $|r-i|\le20s$, including the incoming edge itself. For any even $i$ with $s\le i\le N_{\rm ch}-1-s$, write
\[
C=D(i,s)=\{i-s,\ldots,i+s\},\qquad
 \mathcal E_C=\{r:X_r\subseteq C\}=\{i-s,\ldots,i+s-1\}.
\]
Every edge in $\mathcal E_C$ is retained, and $j=i,i-2,i+2$ all belong to $\mathcal E_C$.

\textbf{Overlap coordinates.} Each projection preserves excitation number, and so do the sums, their Moore--Penrose inverses by spectral calculus, and all the gates. In the one-excitation sector let $|r\rangle$ denote the excitation at site $r$. There $h_r=|v_r\rangle\langle v_r|$, with
\[
v_r=(|r+1\rangle-\tau|r\rangle)/\sqrt{1+\tau^2},\qquad
 a_r(u)=\langle v_r,u\rangle .
\]
The vectors $v_r$ are linearly independent, since the leftmost edge with nonzero coefficient in a linear combination contributes alone at its left endpoint. For $j\in\mathcal E_C$, kernel inclusion gives $v_j\in\operatorname{ran}H_C$ on this sector. Consequently $u=H_C^+v_j$ satisfies
\[
\sum_{r\in\mathcal E_C} v_r a_r(u)=H_CH_C^+v_j=v_j,\qquad
 a_r(u)=\delta_{rj}\quad(r\in\mathcal E_C)
\]
by comparison of coefficients.

For a single gate at any edge $m$ the overlap $\langle v_r,v_m\rangle$ is $1$ for $r=m$, $-\kappa$ for $|r-m|=1$ and zero otherwise. Subtracting $\langle v_r,v_m\rangle a_m(u)$ gives the exact rule
\[
a_r((I-h_m)u)=
 \begin{cases}
 0,&r=m,\\
 a_r(u)+\kappa a_m(u),&|r-m|=1,\\
 a_r(u),&|r-m|\ge2 .
 \end{cases}
\]
At $m=0$ the gate clears coordinate $0$, adds $\kappa a_0(u)$ only to coordinate $1$ and leaves the rest unchanged. At $m=N_{\rm ch}-2$ it clears that coordinate and adds $\kappa a_{N_{\rm ch}-2}(u)$ only to $N_{\rm ch}-3$. Thus for any nonnegative input array the cleared entry is zero, each existing neighbor receives a nonnegative increment, and every other entry stays nonnegative. Induction in execution order proves nonnegativity after every gate of any subsequence. Moreover a gate at $m$ changes the sum of such entries by $-(1-q_m\kappa)a_m(u)$, where $q_m$ is the number of existing neighboring edges, one or two. The sum cannot increase since $2\kappa<1$.

\textbf{Precursor closure and strict positivity.} The inverse gives the displayed unit array on $\mathcal E_C$ only. To justify the induction for the desired output, consider any subsequence of the $w$ rounds and trace the coordinate $a_i$ backwards, one gate at a time. Starting with the required set $\{i\}$ at the output, for a gate at $m$ drop the requirement at $m$ itself, since its output is zero. Keep each other required $r$, adding the input coordinate $m$ whenever $|r-m|=1$. By the update rule, agreement on the new required set before that gate implies agreement on the old set after it. Within a layer all gate indices are of one parity, so a newly added index cannot require a neighboring gate of that same layer. Each layer enlarges the possible distance from $i$ by at most one. At every stage all required edges therefore have $|r-i|\le2w$ and both their endpoints lie in $C$, since $2w+1\le s=1+c_0w$. This proves the precursor inclusion even for deleted gates. In $F_{\{i\}}(\varnothing)$ the entire precursor closure is retained.

We may consequently compute the output $a_i$ from the auxiliary initial array
\[
b_r^{(0)}=\delta_{rj}\qquad(r\in\mathcal A)
\]
by extending the internal data of $H_C^+v_j$ by zero. Apply the same coordinate rule to this array at every gate, leaving it unchanged at deleted slots. Agreement with the true input on the initially required set propagates forward by the preceding one-gate implication. The two computations agree on every required coordinate at its corresponding stage and in particular at the output $i$. The same reasoning for any prefix of the gate sequence gives agreement at $i$ after each gate. The auxiliary array stays nonnegative at every step on the entire finite chain. This argument uses no sign assumption on the exterior overlaps of the inverse.

For $F_{\{i\}}(\varnothing)$, at the beginning of round one the only nonzero auxiliary entry is at the even edge $j$. Before the gate at $j$ every other processed even gate has zero input and leaves the array unchanged. The gate at $j$ clears $j$ and puts $\kappa$ at each of $j-1,j+1$. Remaining even gates have zero input, since only odd entries received increments. The odd gates cannot change one another's input entries. If $j=i\pm2$, the shared odd edge $(i+j)/2$ contributes $\kappa^2$ to the cleared entry $i$, while the other odd neighbor of $i$ has zero input. If $j=i$, both odd neighbors give $\kappa^2$ each. Thus the entry at $i$ after round one is $\kappa^2$ or $2\kappa^2$, respectively.

If its value before a later round is $b_i>0$, previous even gates of that round leave it unchanged. The gate at $i$ clears it and increases both odd neighbors by $\kappa b_i$. Later even gates can only increase these neighbors. Each of the two odd gates then returns at least $\kappa^2 b_i$ to $i$, and no other odd gate can clear $i$. All three relevant gates are retained in every round. Induction through round $w$ and the agreement of the output coordinates show that on the one-excitation sector
\[
\begin{aligned}
 h_iF_{\{i\}}(\varnothing)H_C^+h_j&=c_{ij}|v_i\rangle\langle v_j|,\\
 c_{ij}&=a_i\bigl(F_{\{i\}}(\varnothing)H_C^+v_j\bigr)
 \ge (2\kappa^2)^{w-1}\kappa^2>0
 \qquad (j\in\{i,i-2,i+2\}).
 \end{aligned}
\]

\textbf{Trips with variable waiting times.} On the integer interval $M_{\rm ch}-p\le x\le M_{\rm ch}$ the averaging window stays in the chain and contains $M_{\rm ch}-x$ sites of $A$. Thus $F_p(x)=(M_{\rm ch}-x)/p$. With the scale already fixed, use $a,b$ locally for the two endpoints of the trips. Choose even anchors $a<b$ nearest to $M_{\rm ch}-13p/16$ and $M_{\rm ch}-3p/16$, respectively, breaking ties toward the smaller anchor. Their values are within $2/p$ of $13/16$ and $3/16$. All the even centers in $[a,b]$ satisfy $s\le i\le N_{\rm ch}-1-s$, since $M_{\rm ch}=4(p+s)$ and $[a,b]\subseteq[M_{\rm ch}-p,M_{\rm ch}]$ for large $p$. For sufficiently large $p$ the endpoints and their immediate neighbors lie in $\mathcal T$ since $3/p<1/16$. Both endpoints lie outside every $W_j$ since $\theta_j\in(1/4,3/4)$ and $(\ell+2)/p<1/16$. For each candidate index $j$ fix an even anchor $z_j$ nearest to $M_{\rm ch}-p\theta_j$, breaking ties as above. It lies strictly between $a$ and $b$ and satisfies $|F_p(z_j)-\theta_j|\le1/p\le\ell/p$, so $z_j\in W_j$.

Put
\[
d'=(b-a)/2,\qquad N'=\lfloor(K-1)/(p+d')\rfloor,\qquad
 T=1+N'(p+d')\le K\le m .
\]
Use empty segments for $t>T$. At time $T$ take $I_T=\varnothing$, $D_T=U_T=\{a\}$ and choose the outgoing penalty $I_{T-1}=\{a\}$. This is allowed because $a\in\mathcal T\cap\mathcal A$. Use $S_T=\varnothing$ for the off occurrence and $S_T=\{a\}$ for its on partner. For $t=T-1,\ldots,1$ use $I_t=\{i_t\}$, $D_t=S_t=\varnothing$, $U_t=\{i_t\}$ and $I_{t-1}=\{i_{t-1}\}$ as follows.

For a tuple $(l_1,\ldots,l_{N'})\in\{0,\ldots,p\}^{N'}$, start trip $q$ at penalty time
\[
t_q=T-1-(q-1)(p+d'),\qquad
 x_q=\begin{cases}a,&q\text{ odd},\\ b,&q\text{ even}.\end{cases}
\]
Starting at $i_{t_q}=x_q$, decrease the time by one per step. Stay at the start for $l_q$ steps, move by two sites toward the other endpoint for $d'$ steps, and stay there for $p-l_q$ steps. The ending time is $t_q-(p+d')$, so consecutive trips agree at their common endpoint and the last trip ends at time zero. Each transition has $i_{t-1}\in\{i_t,i_t\pm2\}$ with $X_{i_{t-1}}\subseteq D(i_t,s)$ since $s\ge3$. Thus every inverse and penalty choice is legal. Exactly the times $0,\ldots,T-1$ carry singleton penalties, giving $k=T$.

\textbf{The two switch values.} Apply the ordinary products to $v_{i_0}$, keeping their scalar signs separate. The rightmost $h_{i_0}$ fixes this vector. At each $t=1,\ldots,T-1$ the factor $h_{i_t}F_{\{i_t\}}(\varnothing)H_{C_{i_t}}^+$ sends $v_{i_{t-1}}$ to $c_{i_t i_{t-1}}v_{i_t}$, by the coefficient formula. Thus immediately before the inverse in segment $T$ we have $\lambda v_a$ with $\lambda=\prod_{t=1}^{T-1}c_{i_t i_{t-1}}>0$. Divide by $\lambda$ for the next computation. After the inverse the input is $H_{C_a}^+v_a$. The precursor argument applies to either subsequence of segment $T$, so compute the output at $a$ using the auxiliary unit array at $a$.

Both products retain the forced anchors outside $\mathcal T$ and the anchors in $L(\{a\})$. Since $a-1,a,a+1\in\mathcal T$, the increasing order places $a+1$ in $L(\{a\})$ and excludes $a-1$. Only the switch at $a$ differs. With $a$ off, induction through all gates leaves the unit array unchanged, because each processed gate acts at a zero entry. The output at $a$ is one. With $a$ on, the first even gate at $a$ transfers $\kappa$ to each odd neighbor and clears $a$. The total nonnegative mass is now $2\kappa<1$ and cannot increase at any subsequent gate, by the one-gate sum formula. The retained odd gate at $a+1$ returns at least $\kappa^2$ to $a$ in round one. In each subsequent round the same even and odd gates return at least $\kappa^2$ times the preceding positive value at $a$. Hence the on output at $a$ is a number $\eta$ with
\[
0<\kappa^{2w}\le\eta\le 2\kappa<1 .
\]
Every higher empty segment is $F_\varnothing(\varnothing)$, omitting all three edges $a-1,a,a+1$, so it preserves the overlap $\langle v_a,\cdot\rangle$ by the update rule. Restoring $\lambda$ and the signs of (4.3), the two output coordinates are $-\lambda$ and $\lambda\eta$. Both occurrences are nonzero and their signed sum has coordinate $\lambda(\eta-1)\ne0$.

\textbf{Recovery from any assigned band.} Fix any candidate $j$. During trip $q$ the singleton penalty at $z_j$ occurs exactly once, at time
\[
\tau_{q,j}=t_q-l_q-\frac{|z_j-x_q|}{2},
 \qquad t_q-(p+d')<\tau_{q,j}<t_q .
\]
Indeed the travel is strictly monotone between the endpoints and both waiting periods occur away from $z_j$. The open time intervals in this display are disjoint for different trips, so the band table identifies $\tau_{q,j}$ separately for every $q$. It recovers
\[
l_q=t_q-\frac{|z_j-x_q|}{2}-\tau_{q,j}.
\]
Thus for every fixed $j$ the map from the waiting tuple to the band record is injective even after erasing all switch bits. Choose one off occurrence for each tuple. If two of these lay in one class, that class would have a common index $j$ and identical penalty visit times there, forcing equal tuples. This argument still applies when the on and off occurrences belong to the same class and when the selector depends on the entire history.

Here $B=1$ and $n\le32p$ by (4.2). Since $2d'=b-a\le p$, for $K/p\ge64$ we have $K\ge2n$ and
\[
N'\ge\frac{2(K-1)}{3p}-1\ge\frac{K}{3p}.
\]
Therefore
\[
|\mathcal P|\ge(p+1)^{N'}=\exp[\Omega((K/p)\log p)] .
\]
This lower bound counts classes with prescribed band data. Linear dependence and cancellation between classes may reduce the operator Schmidt rank. \hfill$\square$

\section{Proof of Theorem 2: All-Positive R\'enyi Area Laws, Degeneracy Law, and Schmidt Tails}
\label{app:thm2}

\noindent\textit{Proof strategy.}---We derive a non-self-adjoint weighted reshuffling bound (Lemma~E.1) converting any approximant $M$ with $\|M-P\|\le e$ and $D_M=\operatorname{OSR}_A(M)$ directly into Schmidt-tail suppression without requiring $M$ to be Hermitian. Inverting the lattice AGSP bound (for $B>0$) gives the near-Gaussian tail~\eqref{eq:1.7}, geometric binning over $K\ge K_0$ yields all $0<\alpha\le 1/2$ pure-state area laws across uniformly sub-exponential graphs (with explicit scalings for lattice, polynomial, and stretched-exponential ball growth), and monotonicity extends $C_{1/2}$ to $\alpha\in[1/2,\infty]$. Finally, purification yields $\tfrac{1}{2}\log(r\operatorname{rank}\varrho)+C_\alpha B$, and uniform $m'$-copy replication, non-commutative trace-power majorization (Lemma~E.2), and type-class grouping tighten $\tfrac{1}{2}\log\operatorname{rank}\varrho$ to $\tfrac{1}{2}S_{2\alpha/(1+\alpha)}(\varrho)$, yielding the sharp mixed-state correction $(\log r+S_{2\alpha/(1+\alpha)}(\varrho))/2$.

For any density matrix $\varrho$ supported on the ground space,
\[
\displaystyle S_\alpha(\varrho_A)\le C_\alpha B+
 \tfrac12\bigl[\log r+S_{\nu}(\varrho)\bigr],\qquad
 \nu=\frac{2\alpha}{1+\alpha},\quad \nu(\infty)=2.
\]
Here $G$ is the ground projection of rank $r$ and $B$ the cut boundary size. In nats, $S_\alpha(\sigma)=\log\operatorname{Tr}\sigma^\alpha/(1-\alpha)$, with $S_0=\log\operatorname{rank}\sigma$, $S_1=-\operatorname{Tr}\sigma\log\sigma$, $S_\infty=-\log\|\sigma\|$.

\subsection{Weighted reshuffling and uniform approximation}

\textbf{Lemma~E.1 (Non-Self-Adjoint Weighted Reshuffling Inequality).} For a bipartite orthogonal projection $P$ of rank $r'$, any $M$ with $\|M-P\|\le e$, $D_M=\operatorname{OSR}(M)$, and any unit $\phi$ of largest Schmidt probability $t$,
\[
\langle\phi,P\phi\rangle\le(1+\sqrt{D_M})e+\sqrt{D_Mr'}\,t .
\]

\textbf{Proof.} Write $\phi=\sum_i a_i|ii\rangle$ in Schmidt bases with $a_i>0$, $\sum_i a_i^2=1$. Let $W=W_A\otimes W_{A^c}$, each factor diagonal with entries $\sqrt{a_i}$ and zero off the Schmidt support. Then $\|W\|=\sqrt t$ and $\operatorname{Tr}W^4=1$. On these supports put
\[
X=WMW,\qquad \mathcal R(X)_{ik,jl}=X_{ij,kl}.
\]
Products become outer products, hence $\operatorname{rank}\mathcal R(X)\le D_M$. Rearrangement preserves the Hilbert--Schmidt norm and
$\operatorname{Tr}\mathcal R(X)=\sum_{i,k}a_i a_k M_{ii,kk}=\langle\phi,M\phi\rangle$.
Cauchy--Schwarz against the range projection bounds its modulus by $\sqrt{D_M}\|X\|_2$.

Bounding columns on the left and rows on the right gives
$\|WPW\|_2\le\|W\|^2\|P\|_2=t\sqrt{r'}$.
For $E=M-P$, in an eigenbasis of $W$ with eigenvalues $w_i$,
\[
\|WEW\|_2^2=\sum_{i,j}w_i^2w_j^2|E_{ij}|^2
 \le\tfrac12\sum_{i,j}(w_i^4+w_j^4)|E_{ij}|^2
 \le e^2\operatorname{Tr}W^4=e^2 .
\]
Row and column norms are at most $e$ by testing $E^*,E$ on basis vectors. The claim follows since $|\langle\phi,E\phi\rangle|\le e$. \hfill$\square$

Recall from Appendix~\ref{app:setup} that $P_R(\psi)=\sum_{i\le R}\lambda_i$ for descending Schmidt probabilities padded by zeros, and $q_R$ is its minimum over unit ground states. Left projections of rank at most $R$ have diagonal in $[0,1]$ of sum at most $R$ in the eigenbasis of $\psi_A$. Thus $P_R$ is their maximum captured mass, continuous by compactness, and $1-P_R$ is the optimal squared error at rank $\le R$ without normalization.

Put $P=G\otimes I_{t_0}$, $r'=rt_0$, with the auxiliary factor on $A^c$. Tensoring by this identity preserves errors and operator Schmidt rank. For any unit $\psi\in\operatorname{im}P$, if $v=1-P_R(\psi)>0$, its normalized tail $\phi$ satisfies
\begin{equation}
\label{eq:6.1}
v=|\langle\psi,\phi\rangle|^2\le\langle\phi,P\phi\rangle
 \le(1+\sqrt{D_M})e+\frac{\sqrt{D_Mr'}}{Rv},
 \tag{6.1}
\end{equation}
since $t=\lambda_{R+1}/v\le1/(Rv)$.

For $B\ge1$, Appendix~\ref{app:thm1b} gives $\|M_K-P\|\le2^{-\beta K}$, $\log_2\operatorname{OSR}(M_K)\le d_K=\varepsilon K$ for every $K\ge K_\varepsilon=O_\varepsilon(B)$, with fixed $\beta>0$. With $\varepsilon\le\beta/2$ fix $K_b=\lceil C_bB\rceil$ once so $x=\beta K_b\ge8$ and $d_{K_b}\le x/2$. Put
\[
R_b=\lceil\sqrt{r'}\,2^{2x}\rceil .
\]
At $R=R_b$, $v>2^{-x/2}$ implies $v\le2\cdot2^{-3x/4}+2^{-5x/4}<2^{-x/2}$, a contradiction. Thus
\[
1-P_{R_b}(\psi)\le2^{-\beta K_b/2},\qquad
 P_1(\psi)\ge P_{R_b}(\psi)/R_b\ge(2R_b)^{-1}\ge\exp(-CB)/\sqrt{r'} .
\]

From $y_0=\psi$, take the unnormalized leading $R_b$ terms $v_i$ of $y_i$, using zero for zero input. Since $y_{i+1}=y_i-Pv_i=P(y_i-v_i)$ stays in the range, $\|y_{i+1}\|\le2^{-x/4}\|y_i\|\le\|y_i\|/2$. Thus $V_j=\sum_{i<j}v_i$ has norm at most $\sum_i2^{-i}=2$, rank at most $jR_b$, and $\psi-PV_j=y_j$. For $j=\lceil\beta K\rceil$, $\|\psi-M_KV_j\|\le2^{-j}+2\cdot2^{-\beta K}$. Product operators cannot increase Schmidt rank. Hence
\begin{equation}
\label{eq:6.2}
\displaystyle 1-P_{R_K}(\psi)\le9\cdot2^{-2\beta K},
 \qquad R_K=R_b\lceil\beta K\rceil\lceil2^{d_K}\rceil .
 \tag{6.2}
\end{equation}

\subsection{Schmidt tails and the small-order limit}

On rectangular lattices in $\mathbb Z^D$, Appendix~\ref{app:thm1b} permits $d_K\le C_D B\sqrt{x\log(2+x)}$ for $x=K/B\ge x_0$. Absorbing $O(B+\log(K+1))$ gives
$\log(R_K/\sqrt{r'})\le C_D B\sqrt{x\log(2+x)}$.
For $y=B^{-1}\log(R/\sqrt{r'})$, take
$K=\lfloor aBy^2/\log(2+y)\rfloor$.
Choose $0<a\le1$ with $C_D\sqrt{2a}\le1$. For large $y$, rounding costs at most half, $x\ge x_0$ and $\log(2+x)\le2\log(2+y)$, so $R_K\le R$. Absorbing the nine and taking $t_0=1$ gives
\[
1-q_R\le\exp\!\left[-c_D B\frac{y^2}{\log(2+y)}\right],
 \qquad y=\frac{\log(R/\sqrt r)}B\ge C_D .
\]
For $0<\alpha\le1/2$ choose $\varepsilon=b\alpha$, $b=\min(1,\beta)$, and $K_0=\max(1,K_\varepsilon)$ rounded up. With $d_K=\varepsilon K$ the ranks are nondecreasing and $R_K\le C R_b(K+1)2^{\varepsilon K}$. Concavity bounds the power sum of $N$ entries of mass $v$ by $N^{1-\alpha}v^\alpha$. Using bins $[1,R_{K_0}]$, $(R_K,R_{K+1}]$ gives
\[
\begin{aligned}
 \sum_i\lambda_i^\alpha
 &\le R_{K_0}^{1-\alpha}
 +9^\alpha\sum_{K\ge K_0}R_{K+1}^{1-\alpha}2^{-2\alpha\beta K}\\
 &\le (CR_b)^{1-\alpha}
 \big[(K_0+1)2^{b\alpha K_0}+C'\alpha^{-2}\big].
 \end{aligned}
\]
Indeed $2\alpha\beta-\varepsilon(1-\alpha)\ge\alpha\beta$, and for $s=2^{-\alpha\beta}$, $\sum_{K\ge0}(K+2)s^K=(2-s)/(1-s)^2$ with $1-s\ge c_\beta\alpha$. Taking logarithms and dividing by $1-\alpha$ gives
\[
S_\alpha(\psi_A)\le\tfrac12\log r'
 +C[B+\alpha K_0+\log(K_0+1)+\log(2/\alpha)].
\]
Thus $S_\alpha(\psi_A)\le\tfrac12\log r'+C_\alpha B$ on subexponential graphs. For $u=\alpha^{-1}\log(2/\alpha)$, Appendix~\ref{app:thm1b} gives $K_0/B\le C g/\alpha$ with
\[
g=\begin{cases}
 u &\text{rectangular lattices},\\
 u^k & f(t)\le C(1+t)^k,\ k\ge1,\\
 \exp(C\alpha^{-\theta/(1-\theta)}) & f(s)\le C\exp(Cs^\theta),\ 0<\theta<1.
 \end{cases}
\]
Since $\log B\le B$ and $\log(g/\alpha)=O(g)$, one may take $C_\alpha\le C g$, in particular $C_D\alpha^{-1}\log(2/\alpha)$ on boxes.

For $F(v)=\log\sum_{\lambda_i>0}\lambda_i^v$, $F''$ is the variance of $\log\lambda_i$ under weights proportional to $\lambda_i^v$. Increasing secant slopes from $1$ give nonincreasing entropies. Since $F'(1)=-S_1$ and $F(v)=v\log\lambda_1+O(1)$ at infinity, continuity gives $C_\alpha=C_{1/2}$ throughout $[1/2,\infty]$.

At $B=0$ the kernel factors, so the Schmidt rank is at most $\min(r_L,t_0r_R)\le\sqrt{r'}$ for side nullities $r_Lr_R=r$. For $0\le k<1$ a diameter path gives $1+\ell\le C(1+\ell)^k$ on each component of diameter $\ell$, hence at most $v_*=\lceil C^{1/(1-k)}\rceil$ sites per component. Move the at most $B$ split components to $A^c$, apply the zero-boundary bound and move back. Expanding each moved site in a basis costs a rank factor at most $d$, giving $C_\alpha=v_*\log d$.

\subsection{Mixed ground states and the exact spectral correction}

\textbf{Lemma~E.2 (Non-Commutative Trace Power Inequality).} For positive semidefinite matrices $X_1,\ldots,X_k$ on the same space,
\[
\operatorname{Tr}\bigl(\textstyle\sum_i X_i\bigr)^\alpha
 \begin{cases}
 \le\sum_i\operatorname{Tr}X_i^\alpha,&0<\alpha<1,\\
 \ge\sum_i\operatorname{Tr}X_i^\alpha,&1<\alpha<\infty .
 \end{cases}
\]

\textbf{Proof.} For $Z=[\sqrt{X_1}\ \cdots\ \sqrt{X_k}]$, the matrices $ZZ^*=\sum_iX_i$ and $Z^*Z$ have the same nonzero eigenvalues, the squared singular values of $Z$. In eigenbases of the diagonal blocks $X_i$, the diagonal of $Z^*Z$ lists their eigenvalues. By Schur--Horn majorization this is a doubly stochastic average of the full spectrum, with weights the squared moduli of the diagonalizing unitary. Apply scalar Jensen rowwise and use unit column sums. Concavity gives the first inequality and convexity the second, even above order two. \hfill$\square$

Write $\varrho=\sum_{a=1}^t p_a|\psi_a\rangle\langle\psi_a|$ in an orthonormal eigenbasis of its support. Its purification $\sum_a\sqrt{p_a}\psi_a\otimes|a\rangle$ belongs to $\operatorname{im}(G\otimes I_t)$ and reduces to $\varrho_A$, giving
$S_\alpha(\varrho_A)\le\tfrac12\log(rt)+C_\alpha B$.

\textbf{Uniformity under replication.} On $m'$ disjoint copies the projection is $G^{\otimes m'}$, rank $r^{m'}$, boundary $m'B$. Infinite intercomponent distances preserve each ball, its terms, volume envelope and gap test. One reuses colors and contraction parameters, scanning all shells at the same radius.

For boxes reflect and average within each copy at common width $p$. At the same levels $\theta_j$ form
\[
A_j=\bigsqcup_b A_j^{(b)},\quad W_j=\bigsqcup_b W_j^{(b)},\quad
 T=\bigsqcup_b T^{(b)}.
\]
Variation adds edgewise. Root and displacement bounds sum to $C_Dp\,m'B$, and sitewise band multiplicity is unchanged. Select the first admissible cut once. All earlier rejections use global counts $u_j=\sum_b u_j^{(b)}$, with one cut index and one set of totals $k,k_L,k_R$ summed over copies. Order roots by copy and then locally. Forest steps remain within components with unchanged branching. Truncation and error bounds thus use one budget $K$, optimized in $K/(m'B)$, yielding exactly $C_\alpha m'B$ even for entangled replicas.

\textbf{Type classes.} Group eigenvectors of $\varrho^{\otimes m'}$ by label counts $n_a$. There are $k\le(m'+1)^t$ types. Type $l$ contains $t_l=m'!/\prod_a n_a!$ vectors of eigenvalue $\lambda_l=\prod_a p_a^{n_a}$ and mass $w_l=t_l\lambda_l$. Its uniform mixture reduces to $\sigma_l$, so $\varrho_A^{\otimes m'}=\sum_l w_l\sigma_l$ and
$S_\alpha(\sigma_l)\le m'F+\tfrac12\log t_l$, $F=\tfrac12\log r+C_\alpha B$.
Put $z=(1+\alpha)/2$, $\nu=\alpha/z$. For $0<\alpha<1$, Lemma~E.2 and Jensen give
\[
\begin{aligned}
 (\operatorname{Tr}\varrho_A^\alpha)^{m'}
 &\le\sum_l w_l^\alpha\operatorname{Tr}\sigma_l^\alpha\\
 &\le e^{(1-\alpha)m'F}\sum_l(t_l\lambda_l^\nu)^z\\
 &\le e^{(1-\alpha)m'F} k^{1-z}
       (\operatorname{Tr}\varrho^\nu)^{m'z}.
 \end{aligned}
\]
Here $w_l^\alpha t_l^{(1-\alpha)/2}=(t_l\lambda_l^\nu)^z$ and $\sum_l t_l\lambda_l^\nu=(\operatorname{Tr}\varrho^\nu)^{m'}$. For $\alpha>1$ all signs reverse by the lemma, $1-\alpha<0$ and convexity at $z>1$, respectively. Taking logs and dividing by $m'(1-\alpha)$ gives
\[
S_\alpha(\varrho_A)\le F+\tfrac12S_\nu(\varrho)+\frac{\log k}{2m'},
 \qquad 1-z=z(1-\nu)=(1-\alpha)/2 .
\]
At fixed finite system size the last term is at most $t\log(m'+1)/(2m')\to0$. Continuity and the common $C_{1/2}$ give the limits at $1$ and $\infty$, completing Theorem 2.

\section{Proof of Theorem 3: Sharpness, Weighted Colored Motzkin Chains, and Gap Counterexamples}
\label{app:thm3}

\noindent\textit{Proof strategy.}---We establish lattice lower bounds, mixed-state optimality, and structural hypothesis boundaries: (i) weighted colored Motzkin chains ($q\ge 2$, $0<z<1/(4\sqrt{q})$, with endpoint pins) having uniform induced gap lower bound $1-4\sqrt{q}\,z$ (and a stronger explicit integer Schur certificate proving induced gap $\ge 17/32$ at $q=2, z=1/8$), analyzed via a compact transfer operator to match the lattice small-$\alpha$ scaling, Gaussian Schmidt tails, and AGSP log-rank up to one logarithm (while giving $S_0=\Theta(nB)$) and to prove the exponential-accuracy ($e^{-c'N}$) nearest-neighbor PEPS lower bound $\log\chi=\Omega_{c'}(\sqrt{L})$; (ii) commuting Bell/free-qubit and two-sector flag chains proving neither $1/2$ coefficient can be decreased and that any replacement $\nu'>\nu=2\alpha/(1+\alpha)$ fails; and (iii) 3D rational-counter ($2^{-2\cdot 2^{n^3}}$) and two-phase ($\le\eta(n)$ for any prescribed $\eta(n)>0$, with $\eta$-dependent coefficients) constructions---both extending to translation-invariant periodic tori via an integer tiling gadget---exhibiting interior-cube gap collapse under exact global gap~$1$, together with the $z=8$ finite-radius gap failure, the $5^N$ unbounded-norm and unbounded-dimension failures, bounded-degree expander remarks, and commuting-model bounds.

\subsection{Weighted Colored Motzkin Chains}

\textbf{Hamiltonian and normalization.} The Hamiltonian in Theorem 3(i) on a chain of length $m$ is the sum of orthogonal projections
\[
H=L_1+R_m+\sum_{e=(i,i+1)}P_e(z).
\]
Both the analytic induced-gap bound $1-4\sqrt q\,z$ and the rational certificate at $q=2$, $z=1/8$ below apply directly to this $H$. The certificate gives $S^2\ge(49/64)S$ for adjacent pairs of summands and hence induced gap at least $17/32>1/2$.

Fix $q\ge2$ and $0<z<1/(4\sqrt q)$. The one-site orthonormal basis is $0,u_c,d_c$ for $1\le c\le q$. The pins are $L=\sum_c|d_c\rangle\langle d_c|$ and $R=\sum_c|u_c\rangle\langle u_c|$. On each ordered bond $P(z)$ projects onto the span of
\[
|u_c0\rangle-z|0u_c\rangle,\qquad |0d_c\rangle-z|d_c0\rangle,\qquad
 |u_cd_c\rangle-z|00\rangle,\qquad |u_cd_e\rangle\quad(c\ne e\text{ in the last family}).
\]
An induced interval inherits only the physical pins it contains. All logarithms in this section are natural unless a base is indicated.

The two sliding families occupy mutually disjoint two-dimensional coordinate blocks, and the mismatches are separate coordinate projections. On the peak block in the order $00,u_1d_1,\ldots,u_qd_q$ the projection is
\[
P_{\rm peak}=I-\frac{vv^*}{1+qz^2},\qquad v=(1,z,\ldots,z)^{\mathsf T}.
\]
Define $H_{\rm rank1}$ by replacing this block on each bond by $\sum_c|g_c\rangle\langle g_c|$, where
\[
g_c=\frac{|u_cd_c\rangle-z|00\rangle}{\sqrt{1+z^2}} .
\]
All other blocks and the pins are unchanged and can be split into their orthogonal rank-one summands. The column matrix $W=[g_1\ \cdots\ g_q]$ has Gram matrix
\[
W^*W=\frac{I+z^2\mathbf1\mathbf1^*}{1+z^2}.
\]
The positive spectrum of $WW^*$ is that of $W^*W$, and $\operatorname{ran}W=\operatorname{ran}P_{\rm peak}$. Thus $WW^*\ge P_{\rm peak}/(1+z^2)$ with the same kernel as $P_{\rm peak}$. Summing and using that the kernel of a positive sum is the intersection of the kernels gives, also on every induced set,
\[
H_{\rm rank1}\ge\frac{H}{1+z^2},\qquad
 \ker H_{\rm rank1}=\ker H.
\]

\textbf{Normal forms.} For a word let $h_i$ be its height after letter $i$, starting at $h_0=0$, and put $\mathcal A=\sum_{i=1}^m h_i$. In each of the first three constraint families orient the move from the first word to the second. This lowers just the intermediate height by one. For $z>0$ a zero mode must have amplitude on the first word equal to $z$ times that on the second, with the surrounding letters fixed. A word containing an adjacent mismatched peak has zero amplitude. The oriented moves terminate since the word set is finite and $\mathcal A$ decreases strictly.

Ignore zeros and match each down step to the most recent unpaired up step if one exists. Record the ordered unmatched down steps, the final up stack and any color disagreements in the matched pairs. Sliding zeros preserves these data. Inserting or deleting a correctly colored adjacent pair also preserves them, since the inserted up step is popped immediately. A word with no oriented move and no adjacent mismatch is sorted by type $d<0<u$, since every adjacent inversion is a move or a mismatch. It follows that any word with a color disagreement can be taken to an explicit mismatch. The nonzero move ratios kill its entire connected component.

Every other word reduces to the unique form
\[
d_{a_1}\cdots d_{a_i}\,0^{m-i-j}\,u_{b_1}\cdots u_{b_j}
\]
specified by its unmatched strings. A nonempty unmatched string is exposed at its respective end in this form. Conversely any initial down or final up step is unmatched. Thus the pins kill precisely the components whose normal forms violate them. On each surviving component $z^{\mathcal A}$ realizes all ratios, and connectedness fixes every amplitude up to a single scalar. At $z=0$ the constraints are diagonal and exactly the allowed normal forms survive. With left and right pin indicators $\ell,r_0\in\{0,1\}$ the nullity for every $z\ge0$ is therefore
\[
\sum_{\substack{i,j\ge0,\ i+j\le m\\ \ell i=r_0j=0}}q^{i+j}.
\]
Both pins leave a unique ground vector up to scale, supported on correctly matched nonnegative paths ending at zero.

\textbf{Uniform induced gap.} For two unit vectors the norm of the difference of their line projections is the sine of their angle, by diagonalizing on their span. From $0$ to $z$ each sliding block changes in norm by $z/\sqrt{1+z^2}$ and the peak block by $\sqrt q\,z/\sqrt{1+qz^2}$. Mismatches are fixed. The orthogonal block decomposition gives $\|P(z)-P(0)\|\le\sqrt q\,z$.

For two overlapping summands $P,Q$ let $S=P+Q$. A pair of bonds or a pin and a bond is an interval sum with the corresponding pin choices. Its nullity is fixed by the preceding count, and at zero weight its spectrum is integral. The min-max principle bounds its positive spectrum below by $1-2\sqrt q\,z$. Two pins on a singleton are orthogonal. In general, $S^2\ge gS$ implies
\[
PQ+QP=S^2-S\ge-(1-g)(P+Q).
\]
Each summand meets at most two others, and disjoint pairs have nonnegative anticommutator. Squaring any induced interval sum $H_I$ gives $H_I^2\ge(2g-1)H_I$ whenever the common pair bound is $g\le1$. Taking $g=1-2\sqrt q\,z$ proves the bound $1-4\sqrt q\,z$ for $H$ and, by the kernel comparison, $(1-4\sqrt q\,z)/(1+z^2)$ for $H_{\rm rank1}$. Disconnected intervals and separate parallel chains act on disjoint factors, so their spectra add. This proves the same bounds for arbitrary induced sets, with a zero sum satisfying the gap inequality vacuously.

\textbf{Rational Schur certificate for $H$.} Use $q=2$, $z=1/8$ and the site order $0,u_1,u_2,d_1,d_2$. In the ordered pairs of the two sliding families the matrices of $P$ are $(8,-1)^{\mathsf T}(8,-1)/65$. The peak block is $I-(8,1,1)^{\mathsf T}(8,1,1)/66$. Each mismatch has entry one, and all unspecified entries vanish. In particular the peak denominator here is $66$. Take $D_{\rm cert}=4290=65\cdot66$ and $U=D_{\rm cert}S$ for each adjacent sum
\[
S\in\{L\otimes I+P,\ P\otimes I+I\otimes P,\ P+I\otimes R\}.
\]
The following integer elimination verifies $64U^2-49D_{\rm cert}U\succeq0$. Group basis words into components by nonzero off-diagonal entries of $U$, including singletons. In each component $J$ keep lexicographic order and start with
\[
A_{ij}=64\sum_{k\in J}U_{ik}U_{kj}-49D_{\rm cert}U_{ij},\qquad i,j\in J .
\]
For $A=\left(\begin{smallmatrix}p&w^{\mathsf T}\\ w&D\end{smallmatrix}\right)$, a $+$ denotes $p>0$ followed by $A\gets pD-ww^{\mathsf T}$. A $0$ denotes $p=0$ and $w=0$ followed by $A\gets D$. The first step is a positive multiple of the Schur complement and the second drops a zero row and column. The counts of complete pivot strings are
\[
\begin{array}{c|r|rrrrrrr}
 S&\dim&0&+&+0&++&++0&+++&++++++0\\\hline
 L\otimes I+P&25&4&10&2&2&1&0&0\\
 P\otimes I+I\otimes P&125&32&16&0&0&12&2&5\\
 P+I\otimes R&25&4&10&2&2&1&0&0
\end{array}
\]
For reproducibility the full recurrence for these counts, with indices starting at zero, is
\begin{verbatim}
unused = all words in the basis of S
while unused is nonempty:
    J = {least word in unused}
    repeat until unchanged:
        J = J union {j in unused with U[i,j] != 0 for some i in J}
    remove J from unused
    V = U restricted to sorted(J) in both coordinates
    A = 64 V V - 49 D_cert V
    string = empty
    while size(A) > 0:
        p = A[0,0]
        if p == 0 and all entries of row 0 are zero:
            append 0 to string
            A = A with row and column 0 dropped
        else:
            require p > 0
            append + to string
            A = (p A[i,j] - A[i,0] A[0,j]) for all i,j > 0
    increment count[string]
\end{verbatim}
There are at most seven pivots per component. Thus $S^2\ge(49/64)S$ for the projection pairs of $H$. Counting overlaps as above gives induced gap at least $2(49/64)-1=17/32>1/2$ for $H$, and at least $(64/65)(17/32)>1/2$ for $H_{\rm rank1}$.

\textbf{Schmidt probabilities at the middle cut.} At length $2n$ the left half determines the stack at the cut. Reversing the right half and interchanging up and down determines the same stack, in bottom-to-top order. For a fixed stack every compatible left half concatenates with every compatible right half. The exponent $\mathcal A$ splits into the contribution of the left half and that of the right half starting at the specified height. Thus each stack gives a rank-one coefficient block, with different blocks orthogonal on both sides. Padding by zeros realizes every stack of height $0\le h\le n$.

On $\ell^2(\mathbb N_0)$ take the symmetric transfer matrix $T$ with
\[
T_{hh}=z^{2h},\qquad T_{h,h+1}=T_{h+1,h}=\sqrt q\,z^{2h+1}
\]
and all other entries zero. The exponent contributed by a step is the sum of its endpoint heights, giving $2\mathcal A$ on a closed path. Each matched pair contributes two factors $\sqrt q$, counting its color choices. Hence $Z_m=(T^m)_{00}$ is the squared norm of the unnormalized length-$m$ ground vector. The total weight of paths through height $h$ at the cut is $(T^n)_{0h}^2$. All $q^h$ crossing color assignments share it equally because each crossing pair can be colored independently. The Schmidt probability of \textbf{one specified stack} is therefore
\begin{equation}
\label{eq:7.1}
p_{n,h}=\frac{(T^n)_{0h}^2}{q^h(T^{2n})_{00}}
 \quad\text{with multiplicity }q^h . \tag{7.1}
\end{equation}

The entries of $T$ are square summable, so $T$ is compact. Since $|\langle x,Tx\rangle|\le\langle |x|,T|x|\rangle$, taking absolute values of a unit eigenvector with eigenvalue of modulus $\|T\|$ gives a nonnegative unit eigenvector $v$ at $\lambda=\|T\|\ge T_{00}=1$. The positive off-diagonal recurrence makes every $v_h$ strictly positive. The compression to indices starting at $h\ge1$ is $z^{2h}T$ after shifting. Consequently
\[
v_{\ge h}=\sqrt q\,z^{2h-1}v_{h-1}(\lambda I-z^{2h}T)^{-1}e_0
\]
in shifted coordinates. At $h=1$ the resolvent norm is at most $1/[\lambda(1-z^2)]\le2$, so $\|v_{\ge1}\|\le2\sqrt q\,zv_0$ and $v_0^2\ge(1+4qz^2)^{-1}$. The nonnegative Neumann series bounds the first diagonal entry of the inverse below by $1/\lambda$, and the norm bounds it above by $1/[\lambda(1-z^{2h})]$. Multiplication of these bounds gives
\[
1\le\frac{\lambda^h v_h}{v_0 q^{h/2}z^{h^2}}\le
 C_z=\prod_{i\ge1}(1-z^{2i})^{-1}
 \le\exp\!\left(\frac{z^2}{(1-z^2)^2}\right),
\]
using $\sum_{i=1}^h(2i-1)=h^2$ and $-\log(1-x)\le x/(1-x)$.

By positivity $(T^n)_{0h}v_0=(T^n)_{h0}v_0\le\lambda^n v_h$. For even $j$, $Z_j=\|T^{j/2}e_0\|^2\ge v_0^2\lambda^j$. For odd $j$ a first flat step gives $Z_j\ge Z_{j-1}\ge v_0^2\lambda^{j-1}$. Always $Z_j\le\lambda^j$. For a lower bound on $(T^n)_{0h}$, return to zero in $n-h$ steps and then ascend $h$ steps. Together with $v_h\asymp v_0\lambda^{-h}q^{h/2}z^{h^2}$ this yields
\[
\frac{v_0^2}{\lambda}\lambda^{n-h}q^{h/2}z^{h^2}
 \le Z_{n-h}q^{h/2}z^{h^2}\le(T^n)_{0h}
 \le C_z\lambda^{n-h}q^{h/2}z^{h^2}.
\]
In particular the numerator and denominator of (7.1) satisfy
\[
(T^n)_{0h}^2\asymp q^h\lambda^{2n-2h}z^{2h^2},
 \qquad q^h(T^{2n})_{00}\asymp q^h\lambda^{2n}.
\]
The factor $q^h$ cancels completely in their ratio. Using $v_0^2\lambda^{2n}\le Z_{2n}\le\lambda^{2n}$ gives the uniform bounds for each individual stack
\begin{equation}
\label{eq:7.2}
\frac{v_0^4}{\lambda^2}\lambda^{-2h}z^{2h^2}
 \le p_{n,h}\le\frac{C_z^2}{v_0^2}\lambda^{-2h}z^{2h^2}.
 \tag{7.2}
\end{equation}

\textbf{Rank and small orders.} Put $B$ independent chains normal to a rectangular midplane, one per crossing edge. Ranks multiply and entropies add, giving
\[
R_{\rm full}=\left(\sum_{h=0}^n q^h\right)^B
 =\left(\frac{q^{n+1}-1}{q-1}\right)^B,\qquad
 S_0=\log R_{\rm full}=\Theta(nB).
\]
Write $a=2\log(1/z)$, $b=2\log\lambda$, $d_q=\log q$. By (7.2) we may write
\[
p_{n,h}=\theta_{n,h}e^{-ah^2-bh},\qquad
 0<c_-=\frac{v_0^4}{\lambda^2}\le\theta_{n,h}\le
 c_+=\frac{C_z^2}{v_0^2}.
\]
There is no $q^{-h}$ in $p_{n,h}$. The only multiplicity in the power sum is the count of stacks, so
\[
\sum_{h=0}^n q^h p_{n,h}^\alpha
 =\sum_{h=0}^n \theta_{n,h}^\alpha
       \exp[-\alpha a h^2+(d_q-\alpha b)h].
\]
The factors $\theta_{n,h}^\alpha=\Theta(1)^\alpha=e^{O(\alpha)}$ lie between $c_-^\alpha$ and $c_+^\alpha$. These same factors bound the ratio of the sum to the sum with all prefactors set to one. Completing the square thus gives
\[
\log\sum_{h=0}^n q^h p_{n,h}^\alpha
 =\frac{(d_q-\alpha b)^2}{4a\alpha}
  +\log\sum_{h=0}^n e^{-a\alpha(h-H)^2}+O(\alpha),
 \qquad H=\frac{d_q-\alpha b}{2a\alpha}.
\]
For small $\alpha>0$ and $n\ge C/\alpha$ with $C>d_q/(2a)$, the interval $|h-H|\le\alpha^{-1/2}$ lies inside $[0,n]$. It contributes $\Omega(\alpha^{-1/2})$. Grouping terms by $k=\lfloor\sqrt\alpha|h-H|\rfloor$ gives the upper bound $2(1+\alpha^{-1/2})\sum_{k\ge0}e^{-ak^2}$. The logarithm of the Gaussian sum is therefore $\tfrac12\log(1/\alpha)+O(1)$ uniformly in $n$. Dividing by $1-\alpha$ and adding the chain entropies yields
\[
S_\alpha(\psi_A)=B\left[\frac{(\log q)^2}{8\alpha\log(1/z)}
 +\tfrac12\log(1/\alpha)+O(1)\right].
\]

\textbf{Sorted tail.} Let $q_R$ be the mass of the $R$ largest Schmidt probabilities of the product state, with $q_R=1$ beyond full rank. Here $r=1$. Suppose $y=(\log R)/B\ge1$ and $R<R_{\rm full}$. If $y<nd_q$, take $h=\lfloor y/d_q\rfloor+1\le n$. There are $q^{Bh}>R$ entries with all heights $h$. At least one is omitted, so
\[
\log(1-q_R)\ge B(\log c_--ah^2-bh)
 \ge -aBy^2/d_q^2-O(B(y+1)).
\]
If $y\ge nd_q$, every omitted entry has probability at least $(c_-e^{-an^2-bn})^B$, since the lower envelope decreases with height. This gives the same estimate and hence $1-q_R\ge e^{-CBy^2}$ throughout the stated range.

For large $y$ retain all tuples with $\sum_i h_i\le BH_*$, where $H_*=(y-C\log(2+y))/d_q$. Counting the height tuples with one slack variable bounds the number of retained entries by
\[
e^{d_qBH_*}\binom{\lfloor BH_*\rfloor+B}{B}
 \le\exp[B(d_qH_*+1+\log(1+H_*))]\le R
\]
for sufficiently large fixed $C$ and then sufficiently large $y$. Here $B!\ge(B/\mathrm e)^B$. The sorted tail is bounded by the mass discarded by this choice. For $t=2aH_*-d_q>0$ bound the discard indicator by $e^{t(\sum_i h_i-BH_*)}$. By (7.2) and $b\ge0$,
\[
1-q_R\le e^{-tBH_*}
 \left[c_+\sum_{h\ge0}e^{-ah^2+(d_q+t)h}\right]^B
 \le\exp[B(-aH_*^2+d_qH_*+O(1))].
\]
The last bound uses $\sum_{h\ge0}e^{-a(h-H_*)^2}=O(1)$ by grouping at unit distances from $H_*$. Expanding $H_*$ and combining the bounds gives, uniformly for $R<R_{\rm full}$ as $y\to\infty$,
\[
\log(1-q_R)=-\frac{2\log(1/z)}{(\log q)^2}By^2
 +O(By\log(2+y)).
\]

\textbf{Operator Schmidt rank of an approximate ground projection.} Write $D_M=\operatorname{OSR}_A(M)$, $\|M-G\|\le\delta$, $\ell=\log(1/\delta)$ and $G=|\psi\rangle\langle\psi|$. We prove, uniformly for $n,B\ge1$ and sufficiently small $\delta>0$,
\[
\log D_M=\Omega\!\left(\min\{Bn,\sqrt{B\ell}\}\right).
\]
Choose any $s$ Schmidt terms of total mass $w>0$ and normalize their sum to a unit vector $\phi$. Then $G\phi=\sqrt w\,\psi$, while $M\phi$ has Schmidt rank at most $sD_M$ by expanding $M$ into product operators. The best squared error of approximation to $\sqrt w\,\psi$ by a vector of this rank is $w(1-q_{sD_M})$, by singular value truncation. Thus
\[
\delta^2\ge w(1-q_{sD_M}).
\]

For $\ell\ge C_0B$ use the single term with all stacks empty, of mass at least $c_-^B$. If $D_M<q^{Bh}$ for some $1\le h\le n$, an omitted term at common height $h$ and (7.2) imply
\[
2\ell\le B(-2\log c_-+ah^2+bh)\le C_1 B+C_2Bh^2.
\]
Choose $c>0$ so $C_2c^2<1$, and then $C_0$ large enough that $C_1/C_0<1$ and $c\sqrt{C_0}\ge2$. Taking $h=\min(n,\lfloor c\sqrt{\ell/B}\rfloor)$ contradicts this inequality. Hence $\log D_M\ge Bhd_q$, as claimed.

For $\ell<C_0B$, sample one stack with its Schmidt probability. If its height is $h$, its information content is
\[
X=-\log p_{n,h}=ah^2+bh-\log\theta_{n,h}=ah^2+bh+O(1),
 \qquad \mu=\mathbb E X=\sum_{h=0}^n q^h p_{n,h}(-\log p_{n,h}).
\]
The cancellation in (7.1) leaves no $h\log q$ term in $X$. The multiplicity enters the law of the height through $\Pr(h)=q^h p_{n,h}\le c_+e^{d_qh-ah^2}$. Thus
\[
\mathbb E X^4\le C\sum_{h\ge0}(1+h^8)e^{d_qh-ah^2}<\infty
\]
uniformly in $n$. To obtain a uniform lower variance bound, the zeroth row of the eigenvalue equation gives $\lambda-1=\sqrt q\,zv_1/v_0\le2qz^2$. Hence
\[
p_{n,0}\ge \frac{(4/5)^2}{(9/8)^2}>\tfrac12,\qquad
 p_{n,1}\le1/q\le\tfrac12,\qquad
 q p_{n,1}\ge q c_-e^{-a-b}>0.
\]
The values of $X$ at heights zero and one differ by at least $\log(2(4/5)^2/(9/8)^2)>0$. Applying $\operatorname{Var}X=\tfrac12\mathbb E(X-X')^2$ with an independent copy $X'$ proves the lower bound.

For $m$ independent copies set $Y=m^{-1/2}\sum_{i=1}^m(X_i-\mu)$. Its variance equals $\operatorname{Var}X$, and expansion gives
\[
\mathbb E Y^4=m^{-1}\mathbb E(X-\mu)^4
 +3(1-1/m)(\operatorname{Var}X)^2.
\]
Define $Y_\pm=\max(\pm Y,0)$. Centering and H\"older's inequality imply
\[
\mathbb E Y_\pm=\tfrac12\mathbb E|Y|
 \ge \frac{(\mathbb E Y^2)^{3/2}}{2\sqrt{\mathbb E Y^4}}.
\]
This is bounded below uniformly. Splitting at $u>0$ gives $\mathbb E Y_\pm\le u+\sqrt{\mathbb E Y^2\,\Pr(\pm Y>u)}$. Thus for some fixed $u>0$ and $0<p<1$ both probabilities are at least $p$, for every $m,n$.

Choose $\tau>0$ with $\tau C_0<1$ and take $\ell\ge2/\tau$. Partition the $B$ chains into $k=\lfloor\tau\ell\rfloor$ groups with sizes differing by at most one. Each has at least $B/(2k)$ chains. Imposing the same sign of deviation in each group gives, by independence,
\[
\Pr\!\left(\pm\sum_{i=1}^B(X_i-\mu)>U\right)\ge p^k,
 \qquad U=u\sqrt{Bk/2}.
\]
Each tuple in the negative event has mass at least $e^{-B\mu+U}$, so their number $s$ is at most $e^{B\mu-U}$. Each tuple in the positive event has mass at most $e^{-B\mu-U}$. If $\log D_M\le U$, any $sD_M$ entries cover at most $e^{-U}$ of the positive event's mass. Testing the normalized sum on the negative event therefore gives
\[
e^{-2\ell}=\delta^2\ge p^k(p^k-e^{-U}).
\]
Choose $\tau$ small enough that $U/k\ge u/\sqrt{2\tau C_0}\ge\log(2/p)$ and $2\tau\log(1/p)<1$. Then $e^{-U}\le p^k/2$ and $p^{2k}/2>e^{-2\ell}$ for sufficiently large $\ell$. This contradiction gives $\log D_M>U=\Omega(\sqrt{B\ell})$ and completes the uniform estimate.

For $\delta=2^{-\beta K}$ one has $\ell=\beta K\log2$. At fixed $\beta>0$, for sufficiently large $K/B$ and $n\ge C\sqrt{K/B}$ this gives $\log D_M\ge c_\beta\sqrt{BK}$. In particular, take $K=\lfloor c B/\varepsilon^2\rfloor$ and $n\ge C\sqrt{K/B}$. For small fixed $c>0$ one has $c_\beta\sqrt{BK}>\varepsilon K\log2$ as $\varepsilon\downarrow0$. A uniform threshold in (1.4) guaranteeing $\log_2 D_M\le\varepsilon K$ for every larger $K$ must therefore be $\Omega(B/\varepsilon^2)$.

\textbf{Exponential-accuracy PEPS.} On a cube of side $L$ use $B=L^{D-1}$ chains of length $2n=2\lfloor L/2\rfloor$, pinning the last layer to a product state for odd $L$. Write $N=LB$. For $h=\lfloor a_*\sqrt L\rfloor$ with fixed $a_*>0$, (7.2) gives $q^{Bh}$ mutually orthogonal Schmidt terms of mass at least
\[
(c_-e^{-ah^2-bh})^B=\exp[-(a a_*^2+o(1))N]
\]
each. Given $c>0$, choose $a_*^2\log(1/z)<c$. Omitting even one of these probabilities in a best rank truncation would exceed squared error $e^{-2cN}$ for large $L$. Expanding the $B$ cut indices of a nearest-neighbor PEPS of bond dimension $\chi$ bounds its Schmidt rank by $\chi^B$. Vector error at most $e^{-cN}$ thus requires $\log\chi\ge h\log q=\Omega_c(\sqrt L)$.

\subsection{Sharpness of the Degeneracy Coefficients and the Order $\nu=2\alpha/(1+\alpha)$}

On a chain cut across one edge, leave $m+l$ left and $m$ right qubits free and pin all others to zero by one-site projections. Take $m$ Bell pairs across the cut and mix the other $l$ qubits uniformly. Then
\[
\log r=(2m+l)\log2,\qquad S_\nu(\varrho)=l\log2,\qquad
 S_\alpha(\varrho_A)=(m+l)\log2.
\]
Taking $l=0$ and increasing $m$ forces the coefficient of $\log r$ to be at least $1/2$ at fixed $B=1$. With this coefficient fixed at $1/2$, taking $m=0$ and increasing $l$ forces the other coefficient to be at least $1/2$. Disconnecting the sides gives equality at $B=0$. On disjoint additional crossing edges impose $I-|\Phi\rangle\langle\Phi|$ with $|\Phi\rangle=(|00\rangle+|11\rangle)/\sqrt2$. Each such pair adds $\log2$ to the left entropy without changing $r$ or the nonzero global spectrum. In particular $B$ independently fixed pairs contribute $B\log2$.

For the order comparison take $2m$ left and $m$ right sites of a path, $m\ge1$, each with a flag and a data qubit. Project onto unequal neighboring flags. For flag zero leave the first $m$ left data qubits and all right data qubits free. For flag one leave all left and no right data qubits free. On each site required to be pinned at flag $t$, include $|t\rangle\langle t|\otimes |1\rangle\langle1|$. All these projections are diagonal, and each induced positive eigenvalue is at least one. The two constant-flag ground sectors each have dimension $M=2^{2m}$, giving $r=2M$. Mix a maximally entangled vector of the free registers in sector zero with the uniform state of sector one, at weights $p$ and $1-p$ for $0<p<1$. Both sides distinguish the sectors. The nonzero spectra, with multiplicities in brackets, are
\[
\operatorname{spec}_+(\varrho)=\left(p,[(1-p)/M]^{[M]}\right),\qquad
 \operatorname{spec}_+(\varrho_A)=
 \left([p/\sqrt M]^{[\sqrt M]},[(1-p)/M]^{[M]}\right).
\]
For $0<\alpha<\infty$, $\alpha\ne1$, put $x=p^\nu$, $y=(1-p)^\nu M^{1-\nu}$ and $z=(1+\alpha)/2$. Since $z\nu=\alpha$ and $z(1-\nu)=(1-\alpha)/2$,
\[
\operatorname{Tr}\varrho^\nu=x+y,\qquad
 \operatorname{Tr}\varrho_A^\alpha=M^{(1-\alpha)/2}(x^z+y^z).
\]
Substituting $\tfrac12\log r=\tfrac12\log M+\tfrac12\log2$ into the difference in (1.6) gives
\[
S_\alpha(\varrho_A)-\tfrac12[\log r+S_\nu(\varrho)]
 =\frac{1}{1-\alpha}\log\frac{x^z+y^z}{(x+y)^z}-\tfrac12\log2
 \ \in\ [-\tfrac12\log2,0].
\]
Indeed for $t=x/(x+y)$ the extrema of $t^z+(1-t)^z$ on $[0,1]$ are $1$ and $2^{1-z}$ by convexity or concavity, with the latter at $t=1/2$. At $\alpha=1$ the difference is $\tfrac12[-p\log p-(1-p)\log(1-p)-\log2]$. At $\alpha=\infty$ one has $\nu=2$ and the difference is $\tfrac12\log[(x+y)/(2\max(x,y))]$. In every case the difference is exactly zero when $x=y$, equivalently
\[
\frac p{1-p}=M^{1/\nu-1}.
\]
This equality uses the full degeneracy $2M$ and needs no boundary allowance.

For a larger order $\nu'>\nu$ it suffices instead to make $S_\nu(\varrho)-S_{\nu'}(\varrho)$ diverge. Indeed the preceding difference always lies within a fixed additive $\tfrac12\log2$ of zero. With $B=1$ such a bounded discrepancy can be absorbed by $C_\alpha B$, whereas a divergent difference cannot. Use $\operatorname{Tr}\varrho^s=p^s+(1-p)^sM^{1-s}$ for finite $s$ and set $1/\infty=0$.

\begin{itemize}
\item If $\nu<1$, choose $\max(0,1/\nu'-1)<\delta<1/\nu-1$ and $1-p=M^{-\delta}$. The second term at $\nu$ grows as $M^{1-\nu-\delta\nu}$, so $S_\nu=(1-\delta\nu/(1-\nu))\log M+O(1)$. For finite $\nu'\ne1$ the second term tends to zero and the first tends to one. At one the entropy is the binary entropy of $p$ plus $(1-p)\log M$, and at infinity it is eventually $-\log p$. Thus $S_{\nu'}$ stays bounded.
\item If $\nu=1$, take $p=1/2$. Then $S_1=\log2+\tfrac12\log M$, while the eigenvalue $1/2$ keeps every fixed higher-order entropy bounded.
\item If $1<\nu\le2$, choose $1-1/\nu<\delta<1-1/\nu'$ and $p=M^{-\delta}$. At $\nu$ the second term dominates and gives $S_\nu=\log M+O(1)$. At finite $\nu'$ the first dominates and gives $S_{\nu'}=\delta\log M/(1-1/\nu')+O(1)$, with coefficient strictly below one. At infinity the largest eigenvalue is eventually $p$, giving the same formula.
\end{itemize}

Consequently $S_\alpha(\varrho_A)-\tfrac12[\log r+S_{\nu'}(\varrho)]\to+\infty$ in every case.

\subsection{Local Gaps, Bounded Parameters and Geometry}

\subsubsection{(a) A unit global gap with arbitrarily small interior gaps}

We construct two families on three-dimensional boxes. One uses only rational matrices. The other uses two fixed phases chosen for a prescribed positive sequence. In both families the ground state is a unique product vector, the global gap is exactly one, and the small positive eigenvalues occur in induced sums on interior cubes. The periodic construction below uses the same work terms.

\textbf{Local spaces and static projections.} Use the six unit directions $\mathcal D=\{\pm e_1,\pm e_2,\pm e_3\}$ and write $\mathcal D_*=\mathcal D\cup\{\bot\}$, where $\bot$ denotes an absent direction. For a finite set $\mathcal T$ of work types and a data alphabet $\mathcal A$ with blank $0$, the one-site space is
\[
\mathbb C^{\{0,1\}}\otimes\mathbb C^{\mathcal W}\otimes\mathbb C^{\mathcal A},
 \qquad
 \mathcal W=\{\mathrm{idle}\}\sqcup(\mathcal T\times\mathcal D_*\times\mathcal D_*).
\]
The basis labels are a flag $f$, a static role $w$ and a data symbol. In $w=(t,i,o)$ the directions $i,o$ point from the site to its predecessor and successor, respectively. An idle site has neither direction and no work type. For the counter take
\[
\mathcal T=\{\mathrm{counter}\},\qquad
 \mathcal A=\{0,1,C0,C1,R0,R1,H0\}.
\]
Thus the counter has local dimension $2(1+7^2)7=700$ before adding the periodic registers. Each headed symbol is a single basis letter.

For a local predicate $E$ write $\Pi[E]=\sum_{\sigma:E(\sigma)}|\sigma\rangle\langle\sigma|$ on its indicated classical registers, tensored with identity on unused registers. A data projection $P$ conditioned on a flag and role predicate $E$ means $\Pi[E]\otimes P$. All supports are fixed at the indicated sites, bonds or triples. The Hamiltonian is the sum of the following projections and the work projections specified for the chosen family. Each nonzero projection has coefficient and norm one.

\begin{enumerate}
\item On every nearest-neighbor bond $uv$ include $\Pi[f_u\ne f_v]$. On every site of the face $x_1=0$ include $\Pi[f=1]$.
\item At each site include the blank pin $|0\rangle\langle0|_{\rm flag}\otimes(I-|\mathrm{idle},0\rangle\langle\mathrm{idle},0|)$.
\item At flag one include the one-site violation projection for an idle role with nonblank data or a work role with $i=o\ne\bot$. Call a role valid if its directions pass this last test.
\item On a bond $v=u+d$ with $d\in\mathcal D$, condition on $f_u=f_v=1$. Use a single projection onto all assignments failing at least one of two consistency tests. The first requires equal types when both roles are work roles. The second requires matching outgoing and incoming declarations
\[
[o_u=d]=[i_v=-d],\qquad [o_v=-d]=[i_u=d],
\]
\end{enumerate}
where brackets are truth values and idle declarations are false. A directed work bond $u\to v$ of type $t$ is active precisely when both flags are one, both roles are valid work roles of type $t$, $o_u=d$ and $i_v=-d$. For the reverse orientation use the reversed test. A work site with $i=\bot$ is first, and one with $o=\bot$ is last. These endpoint tests use only the site's label.

All one-site work projections below require flag one and a valid work role of the indicated type. All two-site work projections require the indicated active directed bond. These are local controls, with no requirement that all roles on the lattice form one path. The flags and roles are never changed by a term. The induced sum $H_C$ keeps exactly the terms with their entire support in $C$ and adds no tests at a new boundary.

\textbf{Global sectors and induced sums.} Every fixed flag assignment gives a reducing subspace, since all terms are diagonal in the flag registers. On a connected box each nonconstant assignment has a disagreeing edge and costs at least one as an operator inequality. Constant one costs at least one from the face pin. At constant zero only independent blank pins remain. Their unique common zero is the all-blank product vector, and changing one data symbol has energy one. This proves frustration freeness, uniqueness and global gap one.

An interior cube $C=[n]^3$ in local coordinates has no face pin. We will exhibit a reducing subspace $\mathcal K$ of its flag-one block with $H_C|_{\mathcal K}>0$. Indeed if $P_{\mathcal K}$ commutes with $H_C$ and $H_C\xi=0$, then $H_C P_{\mathcal K}\xi=0$ forces $P_{\mathcal K}\xi=0$. Thus every vector of $\mathcal K$ is orthogonal to the full kernel, regardless of zero modes at other wirings or in other components.

\textbf{Rational counter projections.} A plain letter $b\in\{0,1\}$ records a bit, $Cb$ carries into that bit, $Rb$ returns over it, and $H0$ denotes a halt with bit zero. Use the following five rules, with one projection for each indicated $b=0,1$. Ordered pairs are written in the direction of the active bond.
\[
\begin{array}{c|c|c|l}
 &\mathrm{old}&\mathrm{new}&\text{support and additional condition}\\\hline
 1&C0&R1&\text{one work site}\\
 2&(C1,b)&(0,Cb)&\text{directed work bond}\\
 3&C1&H0&\text{last work site}\\
 4&(0,Rb)&(R0,b)&\text{directed work bond}\\
 5&Rb&Cb&\text{first work site}
\end{array}
\]
For this counter put $\eta=1/2$. On the ordered data basis $(|\mathrm{old}\rangle,|\mathrm{new}\rangle)$ the transition projection is
\[
|g\rangle\langle g|,\qquad
 |g\rangle=\frac{\eta|\mathrm{old}\rangle-|\mathrm{new}\rangle}{\sqrt{1+\eta^2}},
 \qquad
 |g\rangle\langle g|=\frac{1}{1+\eta^2}
       \begin{pmatrix}\eta^2&-\eta\\-\eta&1\end{pmatrix}
 =\frac15\begin{pmatrix}1&-2\\-2&4\end{pmatrix}.
\]
Extend by zero on every other local data word. At each last work site also include $|H0\rangle\langle H0|$ with the same flag and role conditions as rule 3. This completes the rational list.

\textbf{The one-head subspace.} Order the $m=n^3$ sites by a nearest-neighbor Hamiltonian path. In a plane take successive rows in opposite directions, stepping to the next row at the endpoint of the preceding one. Traverse this planar list in forward and reverse order in alternate planes, so consecutive planar endpoints are vertical neighbors. Number the resulting path $0,\ldots,m-1$ from low to high bit. Fix all flags to one and all roles to the counter type with directions to precisely the preceding and following sites on the path, using $\bot$ at the two missing ends. For $m=1$ both directions are absent. All static tests vanish, including those on bonds between nonconsecutive sites, where neither direction across the bond is declared.

The fixed flags and roles reduce every term. Each transition replaces a local word containing one head by another containing one head, or annihilates the input. The halt projection is diagonal. Thus the span of all words with exactly one head, all other letters plain, is invariant under every term and, by self-adjointness, reducing. On this space the only possible off-diagonal entries join a word to the result of a rule or its inverse. Let $j$ be the unique head position.

For forward moves the following cases exhaust the rule domains.

\begin{itemize}
\item At $C0$ only rule 1 applies. At $C1$ with $j<m-1$ the next letter is a unique plain bit $b$, giving rule 2. At $C1$ with $j=m-1$ there is no next bond and only rule 3 applies.
\item At $Rb$ with $j>0$ only rule 4 can apply, and it applies exactly when the preceding letter is $0$. At $Rb$ with $j=0$ there is no preceding bond and only rule 5 applies.
\item At $H0$ there is no forward rule.
\end{itemize}

For backward moves inspect the rule images.

\begin{itemize}
\item At $R1$ the only possible source is $C0$ by rule 1. At $R0$ only rule 4 can have produced it. This requires $j<m-1$, and the next letter $b$ uniquely reconstructs the old pair $(0,Rb)$.
\item At $Cb$ with $j>0$ only rule 2 is possible, requiring a preceding $0$ and reconstructing $(C1,b)$. At $Cb$ with $j=0$ only rule 5 is possible, with source $Rb$.
\item At $H0$ only rule 3 is possible, requiring $j=m-1$ and reconstructing $C1$.
\end{itemize}

Every rule occurrence must use the head. The symbols, endpoint conditions and actual neighboring bits in these lists exclude overlap of two domains or of two images on a one-head word. This includes the singleton, where neither bond rule exists.

\textbf{The component through zero.} The word $C0\,0^{m-1}$ has a predecessor by rule 5. Following its predecessors all the way back gives the initial segment, in forward order,
\[
w_j=0^{m-1-j}\,R0\,0^j\quad(0\le j<m),\qquad
 w_m=C0\,0^{m-1}.
\]
Here $R0$ is a single letter, and $w_0$ has no predecessor because the head is already at the last site. Starting at $w_m$, read the value $v$ whenever a carry is at the first site, counting the bit under the head. If $v<2^m-1$ has $k(v)$ trailing ones, rule 2 clears those $k(v)$ ones and carries into the next zero. Rule 1 sets it to one. Rule 4 then returns over exactly the $k(v)$ cleared zeros, and rule 5 restarts the carry at the first site. The new value is $v+1$, after $2k(v)+2$ moves, also when $k(v)=0$. At $2^m-1$ there are $m-1$ transfers and a last-site halt by rule 3, ending at $0^{m-1}\,H0$.

This walk terminates, so determinism excludes a repeated word, which would force a cycle. The first word has no predecessor and the final word has no successor. On each internal word the two incident path edges already account for its unique predecessor and successor. Hence these words form the whole connected component of $C0\,0^{m-1}$ in the undirected transition graph. No classification of other components is needed. Its number of edges is
\[
T=m+\sum_{v=0}^{2^m-2}(2k(v)+2)+m=4(2^m-1)\ge2^m,
\]
since the number of values in this sum with at least $i$ trailing ones is $2^{m-i}-1$ for $1\le i\le m$.

Every off-diagonal matrix element from this component stays in it, so $\mathcal K=\operatorname{span}\{|w_j\rangle:0\le j\le T\}$ reduces $H_C$. The terminal word alone has $H0$. Since each edge occurs once, the exact quadratic form on $\xi=\sum_j v_j|w_j\rangle$ is
\[
\langle\xi,H_C\xi\rangle
 =\frac1{1+\eta^2}\sum_{j=0}^{T-1}|\eta v_j-v_{j+1}|^2+|v_T|^2 .
\]
Vanishing of the form requires $v_{j+1}=\eta v_j$ and $v_T=0$, so all coefficients vanish. The restriction is positive definite. In particular $\xi_*=\sum_{j=0}^T\eta^j|w_j\rangle$ is orthogonal to $\ker H_C$. Its transition energy is exactly zero and its halt energy is $\eta^{2T}$. Therefore
\[
0<\operatorname{gap}_+(H_{[n]^3})
 \le\frac{\langle\xi_*,H_C\xi_*\rangle}{\|\xi_*\|^2}
 =\frac{\eta^{2T}}{\sum_{j=0}^T\eta^{2j}}
 =\frac{(1-\eta^2)\eta^{2T}}{1-\eta^{2(T+1)}}
 \le 2^{-2\cdot 2^{n^3}} .
\]

\textbf{Two fixed phases for a prescribed bound.} Now let $\eta(n)>0$ denote the prescribed sequence in Theorem 3(iii). Use the same static projections with $\mathcal T=\{0,1\}$ for two work types and $\mathcal A=\{0,\mathsf A,\mathsf D\}$ for vacuum and two particle species. The following projections constitute the entire work list for this family.

First set $F(n)=\min(1,\min_{1\le j\le n}\eta(j))$. Starting from $Q_0=1$, $Q_1=2$, choose powers of two $Q_{k+2}\ge Q_{k+1}^2$ large enough that
\[
\frac{4\pi Q_k}{Q_{k+2}}<\sqrt{F(Q_{k+1})}.
\]
Fix the two phases
\[
z_b=\exp\!\left(2\pi i\sum_{\substack{j\ge0\\j\equiv b\pmod 2}}Q_j^{-1}\right),
 \qquad b=0,1.
\]
For $q=Q_k$, $b=k\bmod 2$, multiplication of the series by $q$ makes the prefix through $k$ an integer, by divisibility. The remaining sum $s$ is strictly positive and at most $2q/Q_{k+2}$ since the successive denominators at least double. In particular $s<1$ and
\[
0<|1-z_b^q|=|1-e^{2\pi i s}|\le 2\pi s<\sqrt{F(Q_{k+1})}.
\]
Only the two phase values depend on the prescribed sequence. They are fixed for the whole family of system sizes and may require arbitrary precision.

On each active bond of type $b$ put one projection for each species $\sigma$. In the order $|\sigma,0\rangle,|0,\sigma\rangle$ use
\[
P(\zeta)=\frac12
 \begin{pmatrix}1&-\overline{\zeta}\\-\zeta&1\end{pmatrix},
 \qquad
 \zeta=1\ \text{for }\mathsf A,\qquad \zeta=z_b\ \text{for }\mathsf D .
\]
This is the line projection onto $(1,-\zeta)^{\mathsf T}/\sqrt2$. It has form $|v-\zeta u|^2/2$ on coordinates $(u,v)$. At a work site with exactly one absent direction put $P(1)$ in the order $|\mathsf A\rangle,|\mathsf D\rangle$. At a site of type $b$ with both directions absent put two separate projections $P(1)$ and $P(z_b)$ in that order of species. All matrices vanish on the other data coordinates and carry the flag and role controls specified above.

For $Q_k<n\le Q_{k+1}$ set $q=Q_k$ and use a straight path of $q+1\le n$ sites of type $b=k\bmod2$ with both ends marked by the missing directions. Set all flags to one and all remaining sites to idle with blank data. All static costs vanish. The subspace with one particle on the path and these fixed registers reduces every term, since edge projections move a particle within the bond, endpoint projections change only its species, and no term connects to an idle site. In coordinates $(a_j,d_j)$ for the species at site $j$ its energy is
\[
\frac12\sum_{j=0}^{q-1}
 \left(|a_{j+1}-a_j|^2+|d_{j+1}-z_b d_j|^2\right)
 +\frac12\left(|a_0-d_0|^2+|a_q-d_q|^2\right).
\]
A zero would require $a_j=a_0$, $d_j=z_b^j d_0$, $a_0=d_0$ and $a_0=z_b^q d_0$. As $z_b^q\ne1$, only the zero vector satisfies these equations. The trial amplitudes $a_j=1$, $d_j=z_b^j$ thus belong to a positive definite reducing subspace. Their squared norm is $2(q+1)$ and their Rayleigh quotient is
\[
\frac{|1-z_b^q|^2}{4(q+1)}<F(Q_{k+1})\le\eta(n).
\]
For $n=1$ take an isolated work site of type zero. The two projections have linearly independent ranges because $z_0\ne1$ by the estimate at $k=0$. The one-particle vector $(1,1)$ has quotient $|1-z_0|^2/4<\eta(1)$. This proves the desired positive-gap upper bound on every interior cube.

\textbf{Translation-invariant periodic systems.} Take either family on $\mathbb T^3=\prod_{j=1}^3\mathbb Z/L_j\mathbb Z$, writing the coordinates as $(x,y,z)$ and $L_y=L_2$. Omit the face pin. Keep all other projections and adjoin at each site an independent classical register with orthonormal alphabet
\[
\mathcal U=\{1,\ldots,6\}\times\{-3,-2,-1,0,1,2,3\}
             \times\{(2,1),(1,3)\}.
\]
Write its entries as $(a,c,(p,q))$. This multiplies the local dimension by $84$. The mode is a separate local register at every site. Use the blank $u_*=(1,0,(2,1))$. For $u=(x,y,z)$, $v=u+e_1$ and $w=u+e_2$ the three additional projections at each translate are
\[
\begin{aligned}
 &|0\rangle\langle0|_{{\rm flag},u}\otimes(I-|u_*\rangle\langle u_*|)_u,\\
 &\Pi[f_u=f_v=1,\ (p_u,q_u)\ne(p_v,q_v)],\\
 &\Pi[f_u=f_v=f_w=1,\ q_u a_w\ne p_u a_u+c_u-c_v].
 \end{aligned}
\]
The last projection uses the right angle $u,v,w$ in each $xy$-plane. The bracket definition specifies every diagonal entry, and all off-diagonal entries of the three projections vanish.

Use a bond label for each site and positive coordinate direction, testing both orientations of that bond for the work terms. If a period is two, the two translates along that axis retain their direction labels. For a period of one evaluate diagonal predicates with coinciding vertices identified, forbid a work direction pointing to the site itself by the flag-one bond consistency test, and put no particle or counter transition on a self-loop. Zero projections may be dropped. These conventions preserve translation invariance. Each support has graph diameter at most $R_0=2$. There are at most six incident bond labels per site, each with a disagreement test, a consistency test, at most eight work projections counting both orientations and types, and at most one horizontal mode test. There are at most three incident right angles and at most ten terms per site introduced directly as site terms, including the pins (excluding bond and right-angle labels already counted above, even when their supports collapse to singletons on period-one tori). Hence one can take $\rho=6(2+8+1)+3+10=79$ for all sizes and both boundary conditions. All terms come from a fixed finite list. The periodic additions have rational entries.

For a nonconstant flag pattern a disagreement projection acts as the identity on the entire pattern subspace because the torus is connected. At constant flag zero the independent blank pins on the old and new registers have a unique product zero mode and gap one. At constant flag one suppose that a basis assignment in one periodic $xy$-plane passes both tiling tests everywhere. Horizontal equality makes the mode constant along each row, say $(p_y,q_y)$. With $S_y=\sum_x a_{x,y}\ge L_1>0$, summing the right-angle equations cancels the carries by periodicity and gives
\[
q_y S_{y+1}=p_y S_y.
\]
If $n_2$ rows have mode $(2,1)$ and $n_3$ have mode $(1,3)$, multiplication around the vertical period and cancellation of the positive row sums gives
\[
2^{n_2}=3^{n_3},\qquad n_2+n_3=L_y>0.
\]
Unique prime factorization excludes this equality. Thus every flag-one tiling assignment violates a projector. Since the tests are diagonal, their sum is at least the identity on the entire constant-one sector, including arbitrary superpositions and all work registers. Positivity of the remaining projections preserves this lower bound. The three flag cases prove that the full torus has a unique product ground state and global gap at least one. A single change of a data symbol at constant zero gives energy exactly one.

\textbf{Zero tiling energy on open cubes.} In a coordinate cube with open induced boundaries, use local indices $0\le x,y,z<n$. This includes a translated cube on the torus that is shorter than each period, unwrapped in each coordinate. At constant flag one assign the same array in each $xy$-plane. Start from any $r_0\in[1,6)$ and choose
\[
(p_y,q_y)=
 \begin{cases}
 (2,1),&r_y<3,\\
 (1,3),&r_y\ge3,
 \end{cases}
 \qquad r_{y+1}=\frac{p_y}{q_y}r_y .
\]
The two branches send $[1,3)$ into $[2,6)$ and $[3,6)$ into $[1,2)$, respectively. Compute through $r_n$ and use the floor assignment
\[
a_{x,y}=\lfloor(x+1)r_y\rfloor-\lfloor xr_y\rfloor,\qquad
 c_{x,y}=p_y\lfloor xr_y\rfloor-q_y\lfloor xr_{y+1}\rfloor .
\]
The digits are floors or ceilings of $r_y$ and lie in $\{1,\ldots,6\}$. Writing $\{t\}=t-\lfloor t\rfloor$, cancellation of the linear terms gives
\[
c_{x,y}=-p_y\{xr_y\}+q_y\{xr_{y+1}\}\in(-p_y,q_y),
\]
so all integer carries belong to the alphabet. Each row has a single mode, and differencing at neighboring $x$ gives
\[
c_{x+1,y}-c_{x,y}=p_y a_{x,y}-q_y a_{x,y+1}.
\]
Every retained right angle therefore satisfies $q_y a_{x,y+1}=p_y a_{x,y}+c_{x,y}-c_{x+1,y}$, and the flag-zero blank pin is inactive. Only internal supports enter the induced sum.

Let $|\tau\rangle$ denote this tiling basis vector. The tiling registers are static, and on the constant-one sector the old terms act by identity on them. For either positive definite reducing subspace $\mathcal K$ above, $\mathcal K\otimes\operatorname{span}\{|\tau\rangle\}$ is reducing and its restriction is unitarily identical to the old restriction on $\mathcal K$. In particular its projection annihilates the full induced kernel. Tensoring either trial vector with $|\tau\rangle$ preserves its Rayleigh quotient and its orthogonality to every zero mode. Both interior gap bounds consequently hold in the translation-invariant periodic systems.

\subsubsection{(b) Why the local gap must be compared with the scale}

Use the projection Hamiltonian of Appendix~\ref{app:thm3} with $q=2$ and $z=8$. The normal-form argument holds for every positive weight and gives uniqueness with both pins. For any fixed $s$, each ball of radius at most $s$ intersects a chain in intervals of length at most $2s+1$. There are only finitely many such interval matrices with the four pin choices. Take $\gamma_s>0$ to be the minimum of one and all their positive eigenvalues. Disjoint intervals and parallel chains have additive spectra, so $\gamma_s$ is a size-independent gap bound on all these balls.

For length $2n$ the pointwise maximal profile $h_i^*=\min(i,2n-i)$ has area $n^2$ and $q^n$ colorings. If the middle height is below $n/2$, then
\[
h_{n+j}^*-h_{n+j}\ge n/2-2|j|.
\]
Summing over $|j|\le n/8$ gives an area deficit $\Omega(n^2)$. Comparing the weight of at most $(2q+1)^{2n}$ words with the maximal words bounds the total probability of this event by $(2q+1)^{2n}q^{-n}8^{-\Omega(n^2)}$. At height $h\ge n/2$ the total probability at that height is shared equally by $q^h$ stacks, so each weighs at most $q^{-n/2}$. The stack decomposition holds at this weight as well. Thus the largest Schmidt probability is $e^{-\Omega(n)}$ or smaller on one chain, and $S_\infty(\psi_A)=\Omega(nB)$ on $B$ independent chains.

A local variational vector shows directly that the global gap closes. Let $F$ act on the first site by $+1$ on $u_1$, $-1$ on $u_2$ and zero on all other letters. Color symmetry gives $\langle\psi,F\psi\rangle=0$. If the first two letters are not both up steps, then $h_2\le1$ and $h_i\le i-1$ for $2\le i\le n$. The area deficit is at least $n-1$, so this event has probability at most
\[
\delta_n=(2q+1)^{2n}q^{-n}8^{-2(n-1)}
          =64(25/128)^n.
\]
Consequently $\|F\psi\|^2\ge1-\delta_n$. Every term except the first bond commutes with $F$ and annihilates $\psi$. The first bond projection annihilates the whole two-up subspace, which $F$ preserves. Its energy on $F\psi$ is therefore at most $\delta_n$. Uniqueness gives a global gap at most $\delta_n/(1-\delta_n)$ for large $n$, also after tensoring with ground states of the other chains. Thus positivity of each fixed-radius bound alone supplies no uniform contraction.

\subsubsection{(c) Interaction norms and local dimensions}

Use two colors, $N=2m$ sites and $H_{\rm rank1}$ with weight $t=5^N$. There are at most $5^N$ words and every nonmaximal path loses at least one unit of area. The total normalized squared mass of all nonmaximal paths is therefore at most $5^Nt^{-2}=5^{-N}$. The normalized maximal-area part is maximally entangled on $2^m$ stacks. By decomposing the unit ground vector into these two orthogonal parts, its overlap in absolute value with any unit product vector across the cut is at most $2^{-m/2}+5^{-N/2}$. The square of the maximum overlap is the largest Schmidt probability. Hence the min-entropy is $\Omega(N)$.

Let $\delta_N$ be the smallest positive eigenvalue over all induced intervals with nonzero sums. This is positive for each finite chain, and disconnected sums have the same lower bound. Multiplying every local projection by $\delta_N^{-1}$ gives induced gaps at least one and leaves the ground vector unchanged. For $m\ge2$ the word $w=(u_1d_1)^m$ is nonmaximal. It violates only the $m$ peak projections of color one in expectation, with total energy $m/(1+t^2)$. Since $\langle w|G|w\rangle\le5^{-N}$, testing $(I-G)|w\rangle$ gives
\[
\delta_N\le\frac{m}{(1+t^2)(1-5^{-N})}\longrightarrow0.
\]
Thus the rescaled interaction norms diverge. Independently, without a bound on local dimension, two $d$-level sites with the single projection $I-|\Phi_d\rangle\langle\Phi_d|$, $|\Phi_d\rangle=d^{-1/2}\sum_{i=1}^d|i,i\rangle$, have unit gap, $r=B=1$ and entropy $\log d$ at every order.

\subsubsection{(d) Expansion and boundary counting}

On a graph of maximum degree $\Delta_g$ and edge expansion at least $h_E>0$, a cut satisfies $B=|E(A,A^c)|\ge h_E\min(|A|,|A^c|)$. The dimension of the smaller tensor factor therefore bounds every pure-state entropy by
\[
S_\alpha(\psi_A)\le S_0(\psi_A)\le\min(|A|,|A^c|)\log d
 \le\frac{B}{h_E}\log d .
\]
If a ball contains at most half the graph, its exterior edges reach at least $h_E/\Delta_g$ times its size in distinct new vertices. Thus balls grow by a factor at least $1+h_E/\Delta_g$ until half volume. Along an unbounded family with uniform degree and expansion bounds this rules out a uniform sub-exponential envelope. Indeed at any given radius one can choose a graph so large that even the degree upper bound on the ball size is below half the volume.

For completeness, on $n$ vertices join each vertex to its images under $32$ independent uniform permutations, suppressing loops, orientations and repetitions. The degree is at most $64$. If some $j$-set, $1\le j\le n/2$, has fewer than $j/4$ external neighbors, its images all lie in that set plus a fixed choice of $\lfloor j/4\rfloor$ other vertices. For one permutation the probability of containment for fixed sets is at most $(5j/(4n))^j$ by sampling without replacement. Each of the two set counts is at most $(\mathrm e n/j)^j$, since $\binom n{\lfloor j/4\rfloor}\le\binom nj$ here. The union bound gives failure probability at most
\[
\sum_{1\le j\le n/2}
 \left[(\mathrm e n/j)^2(5j/(4n))^{32}\right]^j
 \le\sum_{j\ge1}[4\mathrm e^2(5/8)^{32}]^j<1 .
\]
Thus graphs with edge expansion at least $1/4$ exist at all large sizes.

Take two copies of such a graph and match corresponding vertices vertically. For a set of size at most $n$ with layer sizes $a\ge b$, if $a\le n/2$ the horizontal edges alone give at least $(a+b)/4$ cut edges. If $a>n/2$, apply expansion to its complement in that layer and count at least $a-b$ vertical cut edges. The total is at least $(n-a+b)/4+a-b\ge(a+b)/4$. The doubled graphs still have uniformly bounded degree and expansion. With a qubit at each site, put a Bell complement projection $I-|\Phi\rangle\langle\Phi|$ on each matching edge. The projections have disjoint supports and the unique ground state is the product of the pairs. Every nonzero induced sum has gap one. The cut between the layers has $B=n$ and entropy $n\log2$, proportional to both boundary and volume.

The band-record lower bound of Proposition~D.1 (Appendix~\ref{app:thm1b}) governs the history expansion leading to (1.5). Fixing one candidate cut and its full record of event positions, times and labels in each group costs at least $\exp[\Omega((K/p)\log p)]$ groups in the chain examples there. This count allows cancellations among the resulting operators.

\textbf{Commuting models.} Suppose the site dimensions are at most $d$, graph balls of radius $t$ contain at most $f(t)$ sites, and the range projections $h_j$ commute and have a common kernel of dimension $r\ge1$. Give each nonzero $h_j$ its fixed support label $X_j$ of graph diameter at most $R_0$, with each vertex in at most $\rho$ labels. Each nonzero projection has norm one. Simultaneous diagonalization gives integer spectrum for every induced sum $\sum_{X_j\subseteq C}h_j$, hence gap at least one in the induced gap inequality. Also $G=\prod_j(I-h_j)$. For each crossing label choose two sites on opposite sides and a shortest path between them. This path crosses a cut edge, and its $A$-side starting site lies within $R_0$ of the $A$ endpoint of that edge. The union of these endpoint balls contains at most $Bf(R_0)$ sites, so at most $\rho B f(R_0)$ labels cross. Each contains at most $f(R_0)$ sites, and expanding in matrix units on one side gives operator Schmidt rank at most $d^{2f(R_0)}$ for its complementary projection. All other factors have rank one across the cut. The product bound on $\operatorname{OSR}_A(G)$ also bounds the Schmidt rank of the image of each product basis vector under $G$. These images span the kernel. Choosing $r$ independent ones and using subadditivity of Schmidt rank gives every pure ground vector the bound
\[
\operatorname{SR}(\psi)\le r\,d^{2\rho f(R_0)^2 B}.
\]
This completes the proof of Theorem 3.

\section{Proof of Theorem 4: Higher-Dimensional Algorithm, Nearest-Neighbor PEPO/PEPS, and Physical-Boundary Obstructions}
\label{app:thm4}

\noindent\textit{Proof strategy.}---We develop a fixed-radius long-segment expansion with multi-block switch-difference factorization and radius-$s$ block-inverse contraction, encoding every retained history as a multiplicity-one sparse spacetime record over site-dependent physical alphabets $\mathcal D_x=\{0,\ldots,d_x-1\}$. Simultaneous all-axis box partitioning computes multi-replica scalar contractions in time $T=\exp[O_D((N\log 2N)^{D/(D+1)})]$, driving deterministic unknown-$r$ column selection (in time $T$) and sequential row selection for $\epsilon$-accurate MPS/TTN approximations and $\ell^1$ entanglement spectra (with their additional $\mathcal{R}(\cdot)$ factors) with certified $\mathbb Q(i)$ bit complexity (plus optional constructive Solovay--Kitaev quantum preparation). Placing interleaved coordinate bits below page bits in a folded bitonic sorting network routes all records along nearest-neighbor edges with $O_D(L)$ congestion ($\log\chi\le C_D L\log(2N)$). Subsection~G.5 concludes with the 3D commuting CNOT-ring boundary modular-Hamiltonian and $I_3$/CMI perturbation obstruction.

A fixed local test scale suffices to construct an exact finite sum $Q$ fixing the ground space. A deterministic search among its columns gives a normalized approximate ground vector without the ground-space dimension as input.

\subsection{Fixed-Radius Long-Segment Expansion and Full-Box Sparse-Record Tensor Representation}

Let $\Lambda=\{0,\ldots,L-1\}^D$, $N=L^D$, with $D\ge 2$ fixed. We use $d_\infty$ for balls and the open lattice edges for routing. Write $D_\Lambda(x,t)=D(x,t)\cap\Lambda$. In the notation of Appendices~\ref{app:setup}--\ref{app:thm1a}, $x_j\in X_j$ is the anchor of label $j$, $\operatorname{diam}_\infty X_j\le R_0$, and each layer has disjoint labels. Use integral lattice scales and fix all label, layer and within-layer orders. By Proposition~A.1 the range projections $h_j$ of the shifted terms $0\le a_j\le JI$ give
\[
H_C=\sum_{X_j\subseteq C}h_j\ \succeq\ H_C^o/J
\]
with the same kernel as the original induced sum $H_C^o$. Denote its kernel projection by $G_C$, and put $H=H_\Lambda$, $G=G_\Lambda$, $r=\operatorname{Tr}G\ge1$. Constants may depend on the fixed local data. A sweep $\Pi$ consists of $c_0$ layers of gates $I-h_j$.

\textbf{Protected sweeps.} Use natural logarithms for the contraction rates. With the fixed choice of $w$ in Appendix~\ref{app:thm1a}, put
\[
\begin{aligned}
 s&=R_0+c_0R_0w,\qquad a_e=a\ln 2=\tfrac12\log(1+\gamma/g^2),\\
 N_s&=\rho\lceil f(s)\rceil,\qquad
 \xi=e^{-a_e w}\sqrt{N_s/\gamma}=2^{-aw}\sqrt{N_s/\gamma}\le\tfrac12 .
 \end{aligned}
\]
Here $N_s$ bounds both the number of anchors counted with their labels in a radius-$s$ ball and the number of such label-centered balls covering a site. For
$C_u(x_j)=D(x_j,s-uc_0R_0)\cap\Lambda$, $0\le u\le w$, set $D_j=C_0(x_j)$. Lemmas~B.1 and~B.2, using the tests (1.2), give for any subword $V'$ of $w$ sweeps retaining all gates internal to $C_u(x_j)$ in sweep $u=1,\ldots,w$
\begin{equation}
\label{eq:8.1}
\|h_jV'\|\le e^{-a_e w},\qquad h_jV'G_{D_j}=0 . \tag{8.1}
\end{equation}
Appendix~\ref{app:thm1a} gives
\[
H\ge\gamma_{\rm gl}(I-G),\qquad
 \gamma_{\rm gl}=(1-\xi)^2/(c_0w^2),\qquad
 \|\Pi^u-G\|\le e^{-a_{{\rm gl},e}u},\qquad
 a_{{\rm gl},e}=\tfrac12\log(1+\gamma_{\rm gl}/g^2).
\]

\textbf{Switch expansion.} Take $W=m_b w$ sweeps per segment and $S=m_b s$ for an integer $m_b\ge1$ to be fixed. Partition $\Lambda$ into $n\le N$ coordinate blocks of side $S$, clipping the last block in each direction. Choose a representative site in each block, and assign a gate occurrence to the block of its anchor. The representative is at distance at most $S$ from every site of its block.

For a set $I$ of incoming labels with pairwise anchor distances $>10S$, let $E_I=\prod_{i\in I}h_i$. The supports are disjoint. Force on every block whose representative is within $5S$ of some $x_i$, $i\in I$. Let $\mathcal O$ be the other blocks. In the ordered product $\Pi^W$, $T(B)$ retains the gates of the forced blocks and of $B\subseteq\mathcal O$, with all other gate slots replaced by identities. Define the multi-block on/off difference
\[
\Delta_A:=\sum_{B\subseteq A}(-1)^{|A|-|B|}T(B),
 \qquad A\subseteq\mathcal O .
\]
For fixed $B\subseteq\mathcal O$ its coefficient in the sum of the differences is
\[
\sum_{A:\,B\subseteq A\subseteq\mathcal O}(-1)^{|A|-|B|}
 =(1-1)^{|\mathcal O\setminus B|}=\mathbf1_{B=\mathcal O},
\]
where $B=\mathcal O$ leaves just the term $A=B$ of weight one. Hence
\[
\sum_{A\subseteq\mathcal O}\Delta_A=T(\mathcal O)=\Pi^W,\qquad
 E_I\Pi^W=\sum_{A\subseteq\mathcal O}E_I\Delta_A .
\]
We \textbf{keep the outer sum over $A$ un-summed}. Each term $E_I\Delta_A$ has active switch set $A$, including the forced-only product $E_I T(\varnothing)$ at $A=\varnothing$.

Use a graph of potential events consisting of all labels at their anchors and all blocks at their representatives, as distinct vertices even when coincident. Join distinct vertices at distance at most $20S$. Its degree is bounded for fixed $S$ by the local label density. Fix a proper coloring with a bounded number of colors, for example by greedy coloring in coordinate and label order. In increasing color order select an event of $I\sqcup A$ precisely when it has no previously selected neighbor. This defines $U\subseteq I\sqcup A$ uniquely. Its events have pairwise distances $>20S$ and cover all events within $20S$. Every dependency in computing membership in $U$ goes to a strictly smaller color, so this computation reads a bounded spatial neighborhood. The coloring is fixed before any switch choices.

For this $U$, split $B$ uniquely into $B_0=B\cap(A\setminus U)$ and $B_1=B\cap U$. The signs factor, giving
\[
\Delta_A = \sum_{B_0 \subseteq A\setminus U} (-1)^{|A\setminus U|-|B_0|}
 \left[\sum_{B_1 \subseteq A\cap U} (-1)^{|A\cap U|-|B_1|}
 T(B_0\cup B_1)\right].
\]
Fix $B_0$, put $P=A\cap U$, and for each $b\in P$ number its gate occurrences $1,\ldots,n_b$ from left to right in the original word. Let $\mathcal T(\mathbf p)$ retain the forced blocks, $B_0$, and exactly the first $p_b$ slots of each $b\in P$. For fixed other coordinates its endpoint difference in coordinate $b$ is
\[
\mathcal T(\ldots,n_b,\ldots)-\mathcal T(\ldots,0,\ldots)
 =\sum_{\alpha=1}^{n_b}
 \big[\mathcal T(\ldots,\alpha,\ldots)-\mathcal T(\ldots,\alpha-1,\ldots)\big].
\]
Each first difference has common left and right products about slot $\alpha$. At that slot the difference is $(I-h_j)-I=-h_j$. The inner bracket in the formula for $\Delta_A$ is the product of the endpoint differences acting on the separate coordinates of $\mathcal T$. Apply the last identity one coordinate at a time in fixed block order. After each step the inserted slots stay fixed in every subsequent difference. Thus the inner bracket equals
\[
\sum_{(\alpha_b)_{b\in P}\in\prod_{b\in P}\{1,\ldots,n_b\}}
 T_{\rm ins}(B_0,(\alpha_b)_{b\in P}),
\]
where in each $b\in P$ the earlier slots are on, slot $\alpha_b$ is $-h_{j(\alpha_b)}$, and later slots are off. All products preserve the original interleaving. This uses distributivity at a single slot each time and requires no commutation between blocks. An empty selected block gives zero, and $P=\varnothing$ gives the single word $T(B_0)$. We enumerate every $B_0\subseteq A\setminus U$ with its sign $(-1)^{|A\setminus U|-|B_0|}$.

\textbf{Incoming factors and reverse layers.} Write
\[
\Pi^W=V^{(1)}\cdots V^{(m_b)}
\]
acting right to left, so $V^{(1)}$ is the leftmost word and has $E_I$ immediately on its left. Within $V^{(b)}$ the sweeps from left to right are $u=w,w-1,\ldots,1$. Reverse layer $l=1,\ldots,c_0w$ counts layers from left to right, with reverse sweep number $r'=\lfloor(l-1)/c_0\rfloor$ and forward sweep $u=w-r'$. For each $i\in I$ define $V_b=V_b(i)$ to be the subword of $V^{(b)}$ extracted in its original order by taking in layer $l$ every gate whose label $X_k$ meets
\[
D(x_i,(b-1)s+R_0+(l-1)R_0)\cap\Lambda .
\]
We verify the three properties of these subwords in the open box.

\begin{enumerate}
\item If the intersection contains $y$, then every point of $X_k\subseteq\Lambda$ is within $R_0$ of $y$. Thus

\[
\begin{aligned}
X_k&\subseteq D_\Lambda(x_i,(b-1)s+R_0+lR_0)\\
&\subseteq D(x_i,(b-1)s+R_0+c_0wR_0)\cap\Lambda
=D_\Lambda(x_i,bs)\subseteq D_\Lambda(x_i,S).
\end{aligned}
\]
In particular $x_k\in X_k$ is within $S$ of $x_i$. Its block representative is within $S+S=2S\le5S$ of $x_i$. Every extracted gate is forced in every term of the switch expansion.

\item A gate of reverse layer $l+1$ meeting an extracted gate of layer $l$ meets $D_\Lambda(x_i,(b-1)s+R_0+lR_0)$ and is extracted. The same argument covers every later layer because the testing balls increase, including at the transition to word $b+1$ where the initial radius is $bs+R_0$. Also $X_i\subseteq D_\Lambda(x_i,R_0)$, and gates within one layer have disjoint labels. Thus every gate to the right of an extracted factor or $h_i$ that intersects it belongs to this extraction. Intersecting nested balls with $\Lambda$ preserves all these inclusions. We may move $h_iV_1\cdots V_{m_b}$ intact to the right past the unextracted gates by commuting only disjoint supports. For fixed $i$ the words use disjoint occurrences and keep their relative order. For different $i$ the radius-$S$ supports are disjoint as well.

\item Let $x_j\in D_\Lambda(x_i,(b-1)s)$. In sweep $u=w-r'$ the first reverse layer is $l=r'c_0+1$ and its testing radius is

\[
(b-1)s+R_0+r'c_0R_0=(b-1)s+s-uc_0R_0 .
\]
By the triangle inequality followed by intersection with $\Lambda$,

\[
C_u(x_j)=D(x_j,s-uc_0R_0)\cap\Lambda
\subseteq D(x_i,(b-1)s+s-uc_0R_0)\cap\Lambda .
\]
The testing ball only grows during that sweep. Hence $V_b$ retains every internal gate of $C_u(x_j)$ in sweep $u$, for every $u$. Equation (8.1) gives $\|h_jV_b\|\le e^{-a_e w}$ and $h_jV_bG_{D_j}=0$.
\end{enumerate}

For this fixed $i$ use a direct sum of copies of the physical space indexed by labels. Define the block matrix
\[
(B_b)_{jk}=\mathbf1_{X_k\subseteq D_j}h_jV_bH_{D_j}^+h_k
\]
for rows with $x_j\in D_\Lambda(x_i,(b-1)s)$, with all other rows zero. The superscript $+$ denotes the Moore--Penrose inverse. On the indicated rows $h_k^2=h_k$, $H_{D_j}^+H_{D_j}=I-G_{D_j}$ and (8.1) imply
\[
\begin{aligned}
 \sum_k (B_b)_{jk}h_k&=h_jV_b,\\
 \sum_k(B_b)_{jk}(B_b)_{jk}^\dagger
 &=h_jV_bH_{D_j}^+V_b^\dagger h_j
 \preceq\gamma^{-1}e^{-2a_e w}I .
 \end{aligned}
\]
The second equality uses $H^+_{D_j}H_{D_j}H^+_{D_j}=H^+_{D_j}$ and the inequality uses the tested gap. The squared output norm of this row on $(z_k)$ is bounded by $\gamma^{-1}e^{-2a_e w}\sum_{X_k\subseteq D_j}\|z_k\|^2$. Each $k$ occurs in at most $N_s$ such sums because $x_k\in D_j$. Summing gives $\|B_b\|\le\xi$. An allowed step moves the anchor by at most $s$, so the next row is valid. Iteration gives
\begin{equation}
\label{eq:8.2}
h_iV_1\cdots V_{m_b}=\sum_k C_{ik}h_k,\qquad
 C_{ik}=(B_1\cdots B_{m_b})_{ik},\qquad
 \|C_{ik}\|\le\xi^{m_b}. \tag{8.2}
\end{equation}
All $D_j$ used at step $b$ lie inside $D_\Lambda(x_i,bs)$. The entire factor is supported in $D_\Lambda(x_i,S)$, using inverses only at radius $s$. Sum all intermediate paths in each $C_{ik}$ before bounding its norm. Enumerate once each terminal label $k$ reachable by the allowed steps, in the fixed label order, with $O_D(S^D)$ possibilities. For $i\notin U$ retain $h_k$ in the coefficient $C_{ik}h_k$.

\textbf{Selected insertions and output labels.} For each inserted $-h_j$ scan the retained gates to its right in the original order, starting with support $X_j$. Take a gate precisely when its label meets the accumulated support, adjoining that label to the support. Within one layer disjointness allows at most one enlargement by $R_0$ in radius. The whole group lies within $R_0+c_0R_0 W\le S$ of $x_j$, hence within $2S$ of its block representative. The latter is farther than $5S$ from every incoming anchor and farther than $20S$ from every other selected representative. Thus the scans cannot meet one another or an incoming group. Every skipped gate commutes with all previously taken factors in the scan. Moving these groups intact to the right leaves the unused sweep gates in their original order on the left.

Write the retained predecessors of the insertion as $Y=P_l\cdots P_1$, $P_b=I-h_{k_b}$, with $P_1$ rightmost. The identity
$Y-I=\sum_{b=1}^l P_l\cdots P_{b+1}(P_b-I)$ gives
\begin{equation}
\label{eq:8.3}
h_jY=h_j^2-\sum_{b=1}^l h_jP_l\cdots P_{b+1}h_{k_b}. \tag{8.3}
\end{equation}
Use terminal index $b=0$ for coefficient $h_j$ and terminal $h_j$. For $1\le b\le l$ use coefficient $h_jP_l\cdots P_{b+1}$ and terminal $h_{k_b}$. Including the insertion sign, the respective signs are $-1$ and $+1$. Both the insertion occurrence and the terminal index have $O_D(1+WS^D)$ choices. Each coefficient has norm at most one and left factor $h_j$. Repeated labels at different occurrences have their own occurrence numbers.

Pass one terminal penalty from each selected event to the far right. This only crosses disjoint groups. Call its set of labels $J$ in this segment, writing $E_J$ for the product. Each terminal anchor is within $2S$ of its event, so distinct terminal anchors are farther than $16S$ apart. Every active event is within $22S$ of some terminal. Each block contains at most one incoming anchor and one switch event, and a radius-$22S$ ball meets a bounded number of blocks independent of $S$. Consequently
\[
|J|=|U|\le |I|+|A|\le c_D|J| .
\]
The signed segment term has the form $L_t E_J$ where $L_t$ is the original ordered product of residual sweep gates times the disjoint coefficients just constructed, with the prescribed signs. All incoming events, selected or otherwise, contribute the bound in (8.2). Contractivity of all other factors gives $\|L_t\|\le\xi^{m_b|I|}$.

\textbf{Histories and truncation.} Expand $\Pi^{Wm}$ from the leftmost segment $t=m$ down to $t=1$, starting with $I_m=\varnothing$. At segment $t$ set $I_{t-1}=J_t$. A labeled history $\mathcal H$ specifies the sets $I_t,A_t,B_{0,t},U_t$ and all the discrete choices in (8.2) and (8.3), subject to the rules above. Its operator and cost are
\[
Z(\mathcal H)=L_m\cdots L_1 E_{I_0},\qquad
 k=\sum_{t=1}^m|U_t|=\sum_{t=0}^{m-1}|I_t| .
\]
The full sum is exact by the segment identities. We have
\[
\sum_{t=1}^m(|I_t|+|A_t|)\le c_D k,\qquad
 |I_0|\le |I_1|+n\le k-|I_0|+n,\qquad
 \sum_{t=1}^m|I_t|=k-|I_0|\ge(k-n)/2 .
\]

Mark the blocks of all events at their segment times and every block at time zero. Join blocks with representatives within $30S$ in the same or consecutive slices, a graph of uniformly bounded degree. Every mark at positive time can descend one slice to a terminal block, since the distance from event to terminal is at most $22S$ and passing to representatives adds at most $2S$. The zero slice is connected. A traversal of a spanning tree from a fixed zero block visits exactly the marked set in $O_D(n+k)$ steps. Recording the neighbor number at each step, including returns, specifies all space and time coordinates. Per visited vertex the event bits, incoming label, terminal choices, and insertion occurrences have $(2S)^{O_D(1)}$ possibilities since $W=O(S)$. These data recover the history with a fixed order for reading first visits. In particular the counting constant can be chosen independently of $m_b,m$. For
$\mu=\min(-\log\xi,wa_{{\rm gl},e})>0$ the norm bound yields
\[
\sum_{\mathcal H:\,{\rm cost}=k}\|Z(\mathcal H)\|
 \le\exp\!\left[C(n+k)\log(2S)-\mu m_b(k-n)/2\right].
\]

If a segment is active, coverage gives a nonempty output and activity persists down to time zero. Thus every positive-cost term kills $G$ on the right. Its leftmost active segment has no incoming labels and has a selected switch. On the left $G$ absorbs residual sweep gates and annihilates the first selected coefficient by (8.3). The unique zero-cost history has no events, and is the identity in the full-box expansion.

Fix $m_b$ large enough that $\beta=\mu m_b/16\ge\max(2,C\log(2S))$. This is possible since $S=m_b s$ and $\mu$ is fixed. We may enlarge this constant for the counting bound in Appendix~\ref{app:thm4}. For $0<\epsilon<1/2$ put
\[
\delta=\epsilon d^{-N/2}/(100N),\qquad m=K,\qquad
 K\ge\max\{2N,\lceil\beta^{-1}\log(1/\delta)\rceil\},
 \qquad K=O(N+\log(1/\epsilon)).
\]
An integer choice using only binary length comparisons is given in Appendix~\ref{app:thm4}. For $k>K$, $n\le k/2$ bounds the exponent by $(3/2-4)\beta k$. Also $\|\Pi^{Wm}-G\|\le e^{-16\beta K}$. Summing the omitted terms and using
$\sum_{k>K}e^{-2\beta k}+e^{-16\beta K}\le e^{-\beta K}\le\delta$ proves for $Q=\sum_{{\rm cost}\le K}Z(\mathcal H)$ that
\begin{equation}
\label{eq:8.4}
GQ=QG=G,\qquad \|Q-G\|\le\delta,\qquad
 \|Q-G\|_{\rm HS}\le d^{N/2}\delta . \tag{8.4}
\end{equation}
The last estimate counts at most $\prod_{x\in\Lambda}d_x\le d^N$ singular values.

\textbf{Local records.} For each site $x\in\Lambda$, write $d_x=\dim\mathcal H_x\le d$ and fix the site-dependent product basis alphabet $\mathcal D_x=\{0,\ldots,d_x-1\}\subseteq\mathcal D=\{0,\ldots,d-1\}$, together with an empty symbol $\varnothing\notin\mathcal D$. At each $(x,t)\in\Lambda\times\{0,\ldots,m\}$ there is \textbf{at most one local record}. It is the non-silent value of a single packed tuple
\[
\omega_{x,t}=
 \big(\mathsf s_{x,t},\ \mathsf v^-_{x,t},\mathsf v^+_{x,t},\
       (\mathsf c_{x,t,e})_{e\ni x},\ \mathsf g_{x,t}\big).
\]
The entries below specify its alphabet and the validity tests defining the local tensor. Coordinates and time are the address of the tensor. Every list of fields has fixed capacity determined by the local data and $S,W$. Use the unique disabled value $\varnothing$ in each unused slot. A site $x$ can have active tuples at up to $m+1=\Theta(K)$ different times.

\begin{itemize}
\item The representative field $\mathsf s$ stores the local components of $(I_t,A_t,B_{0,t},U_t)$. There is at most one incoming label at this block, encoded by its anchor offset and label number there. There are switch and $B_0$ membership bits and separate selection flags for the two event types. Store the fixed event colors for present events and verify them against the predetermined coloring. For every incoming event store its terminal label $k$ from (8.2), including when its penalty remains inside the coefficient. For a selected switch store the insertion occurrence (word, sweep, layer and ordered gate number in the block, determining $j$) and terminal index $b$ from (8.3). All such indices use the canonical enumerations above. Nonrepresentatives have empty state, as do representatives without events. At time zero only $I_0$ can be present.
\item The two vertical letters $\mathsf v^\pm$ at site $x$ consist of a physical quantum index in $\mathcal D_x$ (disallowing invalid digits $j\ge d_x$) and a classical label or $\varnothing$ at a representative, with only $\varnothing$ allowed in the classical field elsewhere. The minus face is below time $t$, the plus face above it. Quantum indices run upward from physical input to physical output. Classical labels run downward. The plus classical field at $t$ is the representative's $I_t$ entry. The minus field for $t\ge1$ is exactly the label delivered to this representative by selected events of segment $t$, empty if none, with multiple deliveries rejected. Exterior classical fields at the top and bottom are empty. Facing vertical letters must agree, enforcing $I_m=\varnothing$ and $I_{t-1}=J_t$.
\item Each $\mathsf c_{x,t,e}$ is the entire vector of channel slots on spatial edge $e$ at time $t$. Opposite ends must agree slot by slot. The path for an ordered pair $(y,z)$ changes the coordinates of $y$ to those of $z$ in order $1,\ldots,D$, one lattice edge at a time with the prescribed sign. This shortest path lies in $\Lambda$. For each bounded-radius source-target pair use one fixed channel slot on each traversed edge, packing separate components for message type, gate stage, occurrence and support site as needed. Relative endpoint offsets, direction and path step identify the slot locally. The components carry copies of event data, active label IDs, terminal labels or gate input and output basis indices. A label in transit uses its offset from the specified origin and its local label number. Each component is either disabled along the entire path or copies its prescribed value at every step. Launch, forwarding and receipt are checked at the respective vertices, with equality along the path. A path of length zero is a local equality. All paths and component positions are fixed before summation.
\item The field $\mathsf g$ stores the running basis indices in $\mathcal D_x$ before and after each active local operation touching $x$ and, at the canonical anchor of each operation $M$, the ordered input and output multi-indices in $\prod_{y\in\operatorname{supp}M}\mathcal D_y$ of its matrix element. Use lexicographic support order. A coefficient in (8.2) or (8.3) is evaluated as one precomputed matrix, including $h_k$ for an unselected incoming label. Its anchor is $x_i$ or the insertion anchor $x_j$, respectively. Use the whole clipped radius-$S$ ball about that anchor as the prescribed support, with identity padding fixed in advance. These coefficient balls are disjoint by the event separations and the distance of at most $S$ from an insertion anchor to its representative. A sweep gate or time-zero penalty uses its label and anchor. The order of application is $E_{I_0}$ at zero, then for increasing $t$ the disjoint coefficients of $L_t$ followed by its residual sweep gates in right-to-left application order. Fix the original layer slots, with absent operations passing the running basis index unchanged. No extra choice of ordering or of a matrix decomposition is made.
\end{itemize}

Here are the local checks implementing these fields. Take a constant radius $R_*$ covering the dependence of every test and operation on representative states. Such a radius exists because spacing, forcing and graph adjacency have radii at most $20S$, the greedy decision uses at most the fixed number of colors in successive neighborhoods, and each extraction or predecessor scan uses at most $c_0W$ layers with bounded label diameter. Deciding whether a gate was removed requires inspecting only groups within $2S$ of it and their determining neighborhoods. Enlarge $R_*$ to cover these compositions, the coefficient supports and terminal destinations. In a radius-$R_*$ neighborhood the number of labels, operations and pairs is bounded independently of $N,K$.

More formally, let $\mathcal I_x$ consist of labels anchored in the block represented at $x$, empty for a nonrepresentative. The vertical alphabet at $x$ is $\mathcal D_x\times(\mathcal I_x\cup\{\varnothing\})$. Let $\mathcal P_e$ list ordered pairs of sites within $R_*$ of each other whose prescribed path traverses $e$, and $\mathcal F_{yz}$ the component positions for pair $(y,z)$ from the above lists. For a position $\alpha$ let $\mathcal A_{yz,\alpha}$ be its enabled alphabet, namely a nonempty representative state, an allowed label ID, or a physical basis digit in $\mathcal D_s$ for the associated support site $s\in\{y,z\}$ according to type. The alphabet on $e$ is
\[
\prod_{(y,z)\in\mathcal P_e}\ \prod_{\alpha\in\mathcal F_{yz}}
 \big(\mathcal A_{yz,\alpha}\cup\{\varnothing\}\big).
\]
Each component uses the same identifier throughout its prescribed path. The space and time address fixes all slot orders, and each legal field value has a unique code.

Every representative broadcasts its nonempty state to every site within this radius on the specified channels. For the empty state all corresponding components are disabled, which the receiver reads as empty. Check the prescribed launch for every destination and forward each component without change. Each representative can therefore check spacing, forcing, admissibility of $A_t,B_{0,t}$, the greedy flags and the ranges of all choice indices from the actual nearby states. Each selected event also sends its terminal label to the representative of the block of the terminal anchor. Check the exact destination and value there against the decoded choices and the minus classical field. These messages use the same fixed channel convention.

Every site now determines the operations touching it and their anchor sites. For each such operation $M$ route each input basis index in $\mathcal D_y$ from support site $y$ to its anchor and each output index in $\mathcal D_y$ back to $y$ on the prescribed components. Check that these values equal the corresponding entries in $\mathsf g$ at both ends, and that the running quantum indices concatenate from the minus face to the plus face through all stages. In particular an active diagonal entry with equal indices remains active. The ordered pair $(\mathbf o,\mathbf i)$ of basis strings specifies the matrix unit $|\mathbf o\rangle\langle\mathbf i|$ uniquely. At the anchor assign the weight $\langle\mathbf o|M|\mathbf i\rangle$ once. At the representatives assign the sign $-1$ for each switch in $(A_t\setminus U_t)\setminus B_{0,t}$ and the indicated sign of (8.3) for each selected switch. The local weight is the product of these scalar factors, with empty product one. Local cost is the number of selected events at the representative for $t\ge1$, zero elsewhere. Explicitly, let $\mathcal V_{x,t}$ be the tuples passing these local checks, $\kappa(\omega)$ the local cost, $\varepsilon(\omega)$ the sign product, and $\mathcal M(\omega)$ the ordered list of operations evaluated at this anchor. At fixed incident letters the local tensor in an indeterminate $Y$ is
\[
\mathcal L_{x,t}(\mathsf v^-,\mathsf v^+,(\mathsf c_e)_{e\ni x},Y)
 =\sum_{\mathsf s,\mathsf g:\,\omega\in\mathcal V_{x,t}}
 Y^{\kappa(\omega)}\varepsilon(\omega)
 \prod_{M\in\mathcal M(\omega)}
 \langle\mathbf o_M|M|\mathbf i_M\rangle .
\]
The subscript $M$ here designates an occurrence. Contract equal incident letters, leave the exterior quantum indices open and sum the coefficients of degrees $0,\ldots,K$.

Silence means empty state, empty spatial and classical components, no active operation or internal choice and unchanged quantum index. Its weight is one and its cost is zero. Silence is unique given the passing index. In the full-box expansion the all-empty classical and spatial data pass the local tests with that index, since in the absence of nearby events no gate is forced or switched on. Every other valid tuple is one spacetime record, including a tuple used only for forwarding. Every such node is in a fixed neighborhood of an event or a received label at its time, or of an $I_0$ label at zero. Routing stays within a bounded enlargement of these neighborhoods. For some fixed $v_*,C'$ the number of records in a retained history is therefore at most
\[
v_*\left[|I_0|+\sum_{t=1}^m(|I_t|+|A_t|+|I_{t-1}|)\right]\le C'K .
\]

\textbf{Multiplicity-One Bijection Lemma.} At fixed physical input and output, accepted tuple assignments of cost at most $K$ are in weight-preserving bijection with labeled histories of that cost bound together with all intermediate physical basis indices in the specified product expansion.

\textbf{Proof.} Given $\mathcal H$, place its data at the unique representatives. The colors, selected events, insertion occurrences, extracted groups and residual gate slots are then determined. All broadcasts and terminal routes, including their disabled components, are fixed. Given a consistent basis assignment at the active factors, the untouched portions of each site's index line pass the value unchanged. This fixes all vertical quantum indices, all gate multi-indices and the values along every input and output path. There is exactly one tuple at each address. Multiplying the local weights counts each sign and each labeled matrix entry once, yielding precisely the scalar summand of the specified matrix element of $Z(\mathcal H)$.

Conversely, read the representative fields of any accepted assignment. Since a route has fixed endpoints and a fixed sequence of steps, its source and forwarding tests force the value at every receiver, even when the value is $\varnothing$. Thus the neighborhood tests apply to the decoded representative data themselves. They enforce the expansion rules and recover $I_t,A_t,B_{0,t},U_t$, every terminal label of (8.2), and the specific insertion and terminal occurrence of (8.3). Vertical agreement forces the successive incoming sets. These data determine all operations, their order and all enabled channels. Reading the gate fields and following the running basis indices recovers precisely one assignment of every intermediate physical index. No unused channel can carry a free index, including basis value $0$. Re-encoding these data reproduces every tuple. Different labeled terms may have equal numerical matrices, but each labeled summand occurs exactly once. Summing through cost $K$ gives $Q$ entrywise. \hfill$\square$

\textbf{Column search.} Since $QG=G$, $\|Q\|_{\rm HS}^2\ge r$. For any input prefix of physical digits, sum $|Q_{yx}|^2$ over its physical completions in $\prod_{s\in\Lambda}\mathcal D_s$ and all physical output strings by pairing two replicas pointwise as in Appendix~\ref{app:thm4}. At step site $s$, the $d_s$ physical child sums ($0\le j<d_s$, with invalid digits $j\ge d_s$ disallowed) partition the parent sum. Choosing the largest with lexicographic ties retains at least $1/d_s\ge 1/d$ of that sum per step, using $\sum_{s\in\Lambda}d_s=O(dN)$ queries. The resulting $f=Q|x\rangle$ satisfies $F_0=\|f\|^2\ge r/\prod_{s\in\Lambda}d_s\ge r\,d^{-N}$, hence
\begin{equation}
\label{eq:8.5}
\|f\|\ge\sqrt r\,d^{-N/2},\qquad
 \|\widehat f-\psi_G\|\le 2\delta d^{N/2}/\sqrt r
 =\epsilon/(50N\sqrt r)\le\epsilon/(50N), \tag{8.5}
\end{equation}
where hats denote normalization and $\psi_G=\widehat{G|x\rangle}$. Indeed $\|f-G|x\rangle\|\le\delta<\|f\|$, and the change of normalization costs at most another $\delta/\|f\|$ by the reverse triangle inequality.

\subsection{Simultaneous All-Axis Cut-Load Partitioning and Sub-Exponential Scalar Queries}

Assume $\log(1/\epsilon)\le cN$, so $m=K=\Theta(N)$. Use $q=O(1)$ replicas, each a copy of $Q$ or $\bar Q$, and contract their physical input and output indices with arbitrary sitewise tensors. Physical equalities, fixed basis values and one-site observable entries are examples of these tensors.

\textbf{Edge letters and plane loads.} In replica $a$ a spacetime record is a non-silent tuple $\omega_{x,t}$ of Appendix~\ref{app:thm4}. A spatial edge letter $\sigma_{a,e,t}$ is the common packed channel vector on nearest-neighbor edge $e$ at time $t$, including all active label, control and matrix-unit components. Its alphabet has size $O_D(1)$ since only a bounded number of radius-$R_*$ routes with boundedly many components can use one edge at a given time. Denote the all-disabled vector by $\varnothing$. Several simultaneous messages on one edge occupy distinct components of this single letter. A message traveling several edges contributes a component on each traversed edge. Vertical indices and physical tensors use no spatial edge slots.

For each coordinate $\nu$ and $1\le z<L$ the plane $(\nu,z)$ separates layers $z-1$ and $z$. Define the joint loads
\[
c_{\nu,z}=\sum_{a=1}^q\sum_{t=0}^m
 \sum_{e\ {\rm crossing}\ (\nu,z)}\mathbf1_{\sigma_{a,e,t}\ne\varnothing}.
\]
Every nonempty letter is incident to a non-silent node of the same replica and time. Each such node has at most $2D$ incident spatial edges. Each lattice edge crosses exactly one of the indexed planes. Consequently
\[
\sum_{\nu,z}c_{\nu,z}
 =\sum_{a,e,t}\mathbf1_{\sigma_{a,e,t}\ne\varnothing}
 \le 2D\cdot C' qK=CqK .
\]

Enumerate integer load tables with these bounds. For $1\le p\le L$, in each direction choose the residue class of $z$ modulo $p$ of least summed load, including empty classes and breaking ties by least residue. Cut the corresponding planes. Successive cuts and the exterior faces give widths at most $p$, and averaging separately on each axis gives total cut load at most $CqK/p$. Use the same cuts for every replica so that every physical coupling stays within one spatial box. Enumerate the nonempty interface slots $(a,e,t)$ in strictly increasing order with their full letters, supplying $\varnothing$ elsewhere. Among $O(qNK)$ possible slots this costs at most
\[
\exp\!\left[O_{D,q}((K/p)\log(2NK))\right].
\]
Impose the specified letter at both ends of each cut edge and check each cut plane's load once from this list.

\textbf{Slabs.} For a single copy, applying the construction to just one axis gives a matrix product operator (MPO). Fix its normal loads and interface letters. In each slab transfer from time zero to time $m$ by summing allowed tuples on slices of $O(L^{D-1}p)$ sites. Keep the vertical letters at the current time and the physical input and output legs, with counters for the internal normal planes and the slab cost. Enforce the target internal loads. Enumerate one total cost for each slab with sum at most $K$. The load and cost tables and choices together cost $(CK+1)^{O(L)}$. Each slab tensor has an expansion in at most $d^{2L^{D-1}p}$ products of site matrix units. Concatenate slab operators at bond one for fixed interfaces and costs, then sum the choices by direct sums using a common order of lattice layers. Each assignment determines its normal loads, cuts, interface and slab costs uniquely. Time and size are bounded by
\[
\begin{aligned}
 &\exp\!\left[O_D\!\left(L^{D-1}p+(K/p)\log(2NK)+L\log(2K)\right)\right]\\
 &\hspace{1cm}=\exp\!\left[O_D\!\left(N^{1-1/(2D)}\sqrt{\log(2N)}\right)\right]
 \end{aligned}
\]
at $p=\min(L,\lceil\sqrt{L\log(2N)}\rceil)$.

\textbf{Boxes.} For a scalar query cut all axes jointly. With fixed interface letters, for each spatial box $C$ form the polynomial
\[
P_C=\sum_{\omega_C}w(\omega_C)
 \prod_{(\nu,z)\ {\rm uncut}}X_{\nu,z}^{c_{\nu,z}(\omega_C)}
 \prod_{a=1}^q Y_a^{k_a(\omega_C)} .
\]
Here $\omega_C$ ranges over compatible local assignments in all replicas of the box, $w$ includes their local weights and the physical tensors there, each internal edge is counted once, and costs $k_a$ are summed at vertices. A plane passing through several boxes uses the same variable in each. Multiply the polynomials by successive coefficient convolutions. Nonnegative exponents permit discarding any term exceeding a prescribed uncut load or exceeding $K$ in any $Y_a$. Extract the exact uncut plane loads and sum over $0\le k_a\le K$ separately for each $a$. A bound on $\sum_a k_a$ alone would allow over-budget replicas.

For a global assignment, its actual loads determine a unique table, residue choice and list. Restriction to the boxes then fixes one summand of the convolution. Conversely compatible box assignments glue uniquely since the complete channel vectors agree across the cut edges. The cut checks and the extracted uncut exponents certify the actual table, so this assignment cannot be counted under another choice. These arguments apply before numerical cancellations.

A slice of a box with all replicas has $O(qp^D)$ nodes. Enumerating its local tuples and retaining vertical and required physical indices costs $\exp[O_D(qp^D)]$ apart from counters. Physical legs at the two time boundaries can be paired by carrying the bottom indices to the top at the same sites. The load enumeration and each coefficient array have size at most $(CqK+1)^{D(L-1)+q}$. Even quadratic convolutions and all polynomial factors in $N,K$ thus give, for fixed $q$,
\[
\log T=O_D\!\left(p^D+(K/p)\log(2NK)+L\log(2NK)\right).
\]
Use $p=\min(L,\lceil(K\log(2NK))^{1/(D+1)}\rceil)$. Since $D\ge2$ and $K=\Theta(N)$, the table term is absorbed, giving
\begin{equation}
\label{eq:8.6}
T=\exp\!\left[O_D((N\log(2N))^{D/(D+1)})\right],\qquad
 T_{D=3}=\exp\!\left[O((N\log(2N))^{3/4})\right]. \tag{8.6}
\end{equation}
Two replicas give $F_0=\|f\|^2$ and the numerators of individual reduced entries or product expectations. A fixed-support observable expands into a bounded number of products of matrix units. Divide by $F_0$ for normalized expectations. For any norm-one observable the error relative to the same $\psi_G$ is at most twice (8.5), hence at most $\epsilon/(25N\sqrt r)$. The energy of $\widehat f$ is at most $\|H\|\delta^2/F_0$ since $HG=0$.

\subsection{Deterministic Row Selection for MPS, TTN, Entanglement Spectra, and Exact Rational Complexity}

\textbf{A rank estimate for a single cut.} Fix a bipartition with $B>0$ crossing lattice edges. For a side $A$ let $A_j$ be its lattice-distance $j$-neighborhood in $\Lambda$. For an integer $p\ge1$ consider the cuts of $A_j$ for $0\le j<p$. Allow switching only in blocks anchoring a gate straddling at least one such cut. All other blocks stay on, and the rule forcing nearby switch blocks still applies. Write $n$ for the number of switchable blocks and $V=\max_{j<p}|A_j\setminus A|$. Both are $O_{D,p}(B)$. Indeed each added site is within $p$ of an original boundary endpoint by a shortest path. For a crossing label an inside point is within $p$ of $A$ and an outside point lies outside $A$. Joining through the label costs at most $DR_0$ lattice steps, placing the anchor within $p+2DR_0$ of a boundary endpoint. The open box admits coordinate shortest paths. Bounded local density now gives the claim.

The segment proof still applies with the permanently retained blocks included in $T(\varnothing)$. The zero-cost history is their ordered product over the segments and fixes $G$ on both sides. For the counting bound mark at time zero all switchable blocks and the spatial projections of all event marks, including the terminal blocks at zero. Connect the switchable blocks there by a fixed chain of extra edges of degree at most two. An incoming mark arose from a selected event one slice higher, at representative distance at most $4S$. Following these origins eventually reaches a switch since $I_m=\varnothing$. Their projections thus connect to switchable blocks at zero. The descent argument from Appendix~\ref{app:thm4} connects all positive-time marks to this zero set. A fixed switchable block serves as root when $n>0$. If $n=0$ there are no events. The number of marked vertices is $O_D(n+k)$ and the degree bound is independent of $p,S$. Encoding the extra zero marks and their annotations therefore preserves a bound $\exp[C_2(n+k)\log(2S)]$ with constant independent of $p,m_b$. Also $|I_0|\le|I_1|+n$ as before.

Use $m=K=l\ge2n$ with $l\ge1$ and denote the resulting cut-dependent truncation by $M$. For one history consider its log operator Schmidt rank summed over the $p$ cuts. A factor supported in a ball of radius $O(S)$ costs at most $O_D(S^D)$ in log rank by expansion in matrix units. It straddles at most $O_D(S)$ cuts because the lattice distance to $A$ varies by at most the lattice diameter of its support. There are $O_D(k)$ such extracted factors and terminal penalties. Every straddling residual gate belongs to a switchable block that is active or forced. Each event accounts for at most $O_D(WS^D)$ gates in these blocks, since only boundedly many blocks can be forced by one incoming anchor. Each gate straddles $O_D(1)$ cuts and has bounded log rank. The other gates are one-sided. Thus submultiplicativity and $W=O(S)$ bound the sum by $C_1 S^{D+1}k$. Some cut, possibly depending on the history, has log rank at most $C_1 S^{D+1}k/p$. Expanding each moved site $x$ in $d_x^2\le d^2$ matrix units returns to the original cut at cost at most $2V\log d$.

Add ranks on this common cut through cost $l$, enlarging $C_2$ to absorb the sum over costs. The operator Schmidt rank $D_l$ of $M$ satisfies
\[
\log D_l\le 2V\log d+C_1 S^{D+1}l/p+C_2(n+l)\log(2S).
\]
Choose $m_b$ sufficiently large for the truncation estimate with both counting constants and for $2C_2\log(2S)\le\beta/3$. Next choose fixed $p$ so $C_1 S^{D+1}/p\le\beta/3$. Finally take $C_0$ sufficiently large that $l\ge C_0 B$ implies $l\ge2n$ and $2V\log d\le\beta l/3$. The same tail and sweep estimates as in (8.4) now give
\[
D_l\le e^{\beta l},\qquad MG=GM=G,\qquad
 \Delta:=\|M-G\|^2\le e^{-2\beta l}.
\]

\textbf{From the filter to Schmidt tails.} Let $q_1$ be the minimum over unit ground vectors of their largest squared overlap with a unit bipartite product. It is positive by compactness and spanning. Choose unit products $p_1,\ldots,p_r$ maximizing the absolute determinant of the columns $Gp_i$ in an orthonormal ground basis. This maximum is positive by the same spanning property. The dual vectors $u_i$ in the ground space satisfy $\langle u_i,Gp_j\rangle=\delta_{ij}$. Replacing column $i$ by $Gp$ for a unit product $p$ multiplies the determinant by $\langle u_i,p\rangle$, hence $|\langle u_i,p\rangle|\le1$. Applying the definition of $q_1$ to $u_i/\|u_i\|$ gives $\|u_i\|\le1/\sqrt{q_1}$.

For every unit ground vector $\psi$ take $v=\sum_i\langle u_i,\psi\rangle p_i$. Then $Gv=\psi$, $\|v\|\le r/\sqrt{q_1}$ and $v$ has Schmidt rank at most $r$. Thus $Mv=\psi+e$ with $e\perp\operatorname{ran}G$, $\|e\|^2\le\Delta r^2/q_1$ and Schmidt rank of $Mv$ at most $rD_l$. For a minimizer of $q_1$ the sum of the first $rD_l$ Schmidt probabilities is at most $rD_lq_1$ and bounds the squared overlap with every normalized vector of that rank. Therefore
\[
1=|\langle\psi,Mv\rangle|^2
 \le rD_lq_1\|Mv\|^2\le rD_l(q_1+\Delta r^2).
\]
If $2r^3D_l\Delta\le1$, this gives $q_1\ge1/(2rD_l)$. For every $\psi$, best rank-$rD_l$ approximation then bounds the sum of the remaining Schmidt probabilities by $\|e\|^2\le2r^3D_l\Delta$. When $2r^3D_l\Delta>1$ the same tail bound follows from total probability one.

Put $\eta=\epsilon/(20N)$ and write $f=\sum_z|z\rangle v_z$, with $z$ the basis string on the exterior of the chosen vector side. For $B>0$ choose the least positive integer $l\ge C_0B$ such that $2r^3e^{-\beta l}\le(\eta/2)^2$, and put
\[
R=\lceil r e^{\beta l}\rceil
 =\exp\!\left[O_D(B+\log r+\log(2N/\epsilon))\right].
\]

\textbf{No knowledge of $r$ required.} The quantities $l$, $M$ and $R$ appear purely in the analytic existence proof of $P_*$ and the iteration-count bound. The deterministic row-selection algorithm never computes or takes $r$, $l$ or $R$ as inputs. It uses the column $f=Q|x\rangle$ obtained in Appendix~\ref{app:thm4} without knowing $r$, the chosen cut and the prescribed tolerance. It halts automatically when the directly computed scalar residual $F=\sum_z a_z$ satisfies $F\le2\eta^2 F_0$. We prove below that this happens within $\lceil4R\log(1/(2\eta^2))\rceil$ steps.

Indeed, take $P_*$ on the vector side projecting onto the leading Schmidt space of $\psi_G$ of dimension at most $rD_l\le R$. Its discarded vector norm is at most $\eta/2$. By (8.5),
\[
F_0^{-1/2}\left(\sum_z\|(I-P_*)v_z\|^2\right)^{1/2}
 \le\eta/2+\epsilon/(50N)<\eta .
\]
An empty cut uses rank one directly.

\textbf{Row selection.} Initially $P=0$. Subsequently $P$ projects orthogonally onto the span of the selected vectors. Define
\[
u_z=(I-P)v_z,\qquad C=\sum_z u_zu_z^\dagger,\qquad
 a_z=\|u_z\|^2,\qquad b_z=u_z^\dagger C u_z,\qquad
 F=\operatorname{Tr}C=\sum_z a_z .
\]
Stop if $F\le2\eta^2 F_0$. Otherwise let $D_*$ project orthogonally onto $(I-P)\operatorname{ran}P_*$. The candidates $(I-P)P_*v_z$ approximate the $u_z$ with total squared error at most $\eta^2 F_0$. Thus $\operatorname{Tr}D_* C\ge F-\eta^2 F_0$. Hilbert--Schmidt Cauchy--Schwarz and $\operatorname{rank}D_*\le R$ give
\[
\operatorname{Tr}C^2\ge(\operatorname{Tr}D_*C)^2/R
 \ge (F-\eta^2 F_0)^2/R\ge F^2/(4R).
\]
Selecting a row with $a_z>0$ adds $u_zu_z^\dagger/a_z$ to $P$, decreasing $F$ by $\sum_y|u_z^\dagger v_y|^2/a_z=b_z/a_z$. Descend through a fixed binary encoding of valid strings by maximizing the ratio $\sum b_z/\sum a_z$ over the two child prefixes at every step. Skip zero denominators, whose numerators vanish, and break ties lexicographically. The parent ratio is a denominator-weighted average of the child ratios, starting at $\operatorname{Tr}C^2/F$. The selected row therefore decreases $F$ by at least $F/(4R)$ and is independent of earlier rows. After $j$ continuing steps, $F\le F_0(1-1/(4R))^j\le F_0e^{-j/(4R)}$. This proves the stated stopping bound.

Use the local matrix notation $W=[v_{z_i}]$, $J=W^\dagger W\succ0$, $U=J^{-1}W^\dagger$, $P=WU$ for the current selected list. Define
\[
D_{zy}=v_z^\dagger v_y,\qquad
 E_{zy}=\sum_{i,j}D_{zz_i}(J^{-1})_{ij}D_{z_jy}
\]
with $E=0$ for the empty list. The required scalars are
\[
a_z=D_{zz}-E_{zz},\qquad
 b_z=\sum_y(D_{zy}-E_{zy})(D_{yz}-E_{yz}).
\]
Factor out the inverse entries, summing at most four selected indices externally. Pair vector-side indices pointwise and identify all appearances of the same $z$ digit sitewise subject to the prefix, restricting the current digit at site $s$ to its allowed physical values in $\mathcal D_s$. Sum over $y$ independently, including $y=z$. These are precisely sitewise couplings of the scalar queries in Appendix~\ref{app:thm4}. Fixed exterior strings still use replicas. The following counts also apply to the assembly and spectrum calculations below.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Replicas \\
\midrule
$J_{ij},D_{zz},F_0$ & 2 \\
$E_{zz},D_{zy}D_{yz}$ & 4 \\
$D_{zy}E_{yz},E_{zy}D_{yz}$ & 6 \\
$E_{zy}E_{yz}$ & 8 \\
Numerator of $(B_f)_{ij}$ & 4 \\
Binary tree internal entry & 3 \\
Nonterminal matrix product entry & 2 \\
Terminal amplitude or leaf entry & 1 \\
\bottomrule
\end{tabular}
\end{table}

The unrestricted sum of $a_z$ gives $F$ at every step. The procedure allocates storage as rows are selected.

\textbf{Assembly.} For a matrix product state (MPS) use the suffixes after sites $i=1,\ldots,N-1$ in layerwise snake order. For a binary tree tensor network (TTN) use all nonroot boxes in a longest-side bisection tree, with parents before descendants. The edges of a partial layer and its adjacent faces in the first construction, or the faces of a box in the second, give $B=O_D(L^{D-1})$. Extend each selected projector by the identity on the exterior. For the resulting list $P_1,\ldots,P_b$ the identity
\[
P_b\cdots P_1-I=\sum_{j=1}^b P_b\cdots P_{j+1}(P_j-I)
\]
requires no nesting. Each loss on $\widehat f$ is at most $\sqrt2\eta$ by the stopping rule. Later projections contract, so $g=P_b\cdots P_1 f$ satisfies
\[
\|g/\sqrt{F_0}-\widehat f\|\le b\sqrt2\eta,\qquad
 \|\widehat g-\psi_G\|\le 2b\sqrt2\eta+\epsilon/(50N)<\epsilon/2 .
\]
Indeed $b\le2N-2$ implies $b\sqrt2\eta<1$, so $g\ne0$, and normalization costs at most another $b\sqrt2\eta$.

For the MPS write $W_0=f$, $U_N=1$ and use the suffix matrices $W_i,U_i$ from selection to form
\[
A_i^j=U_i(\langle j|\otimes I)W_{i-1}.
\]
The product $A_N^{j_N}\cdots A_1^{j_1}$ inserts $W_iU_i=P_i$ on each corresponding suffix. Factoring out Gram inverses leaves two vectors paired on the remaining suffix, or a single fixed amplitude at $N$. For the TTN put $W_{\rm root}=f$, use leaf matrices $W_A$, and for an internal box $A$ with children $B,C$ use $(U_B\otimes U_C)W_A$. Contraction inserts each projection before its commuting children. Pair one parent replica with a conjugate replica for each child and fix the exterior strings. For $N=1$ use $f$ directly.

Write $\mathcal R(B)=\exp[O_D(B+\log r+\log(2N/\epsilon))]$. The maximum selected count $b_{\max}$ is bounded by the maximum of $O(R\log(2/\eta))$ over the cuts, and each fixed power of this bound fits $\mathcal R(L^{D-1})$. Polynomially many queries in $N,b_{\max}$ give all entries. Standard contraction of the two copies along the chain or tree computes the squared norm in polynomially many operations in those parameters. This gives construction time $T\mathcal R(L^{D-1})$ and log bond dimension $O_D(L^{D-1}+\log r+\log(2N/\epsilon))$.

\textbf{Spectrum.} For any region $A$ index the rows by its exterior and select on $A$. Define
\[
B_f=W^\dagger\left(\sum_z v_zv_z^\dagger\right)W/F_0,\qquad
 p=\operatorname{Tr}(J^{-1}B_f)\ge1-2\eta^2 .
\]
Each entry sums two overlaps multiplied together over $z$. Since $WJ^{-1/2}$ is isometric, $B_f a=\lambda pJ a$ gives the normalized compressed spectrum. Projection and normalization yield overlap $\sqrt p$ with $\widehat f$, hence trace norm difference $2\sqrt{1-p}$ for the pure-state densities by restriction to their span. Partial trace contracts trace norm, which bounds the ordered spectral $\ell^1$ distance by the Mirsky--Lidskii spectral perturbation inequality. With zero padding and (8.5) the error against $\psi_G$ is at most $2\sqrt2\eta+2\epsilon/(50N)$. Bisect on $[0,1]$ using the inertia of $B_f-xpJ$. Congruence by $J^{-1/2}$ gives $p(J^{-1/2}B_f J^{-1/2}/p-xI)$. Hermitian elimination with one- or two-dimensional pivots counts the signs and nullity exactly. For $b$ selected rows an additional absolute error $\zeta/b$ per eigenvalue adds at most $\zeta$ in $\ell^1$.

\textbf{Computational model.} The input lists the lattice, the local dimensions $1\le d_x\le d$ at each site $x\in\Lambda$, and the support labels with anchors, together with either shifted positive semidefinite matrices $a_j\succeq0$ with a common null vector or the range projections $h_j$. Matrix entries are in $\mathbb Q(i)$, each real and imaginary part given by a signed binary numerator and a positive binary denominator. The accuracy is rational $\epsilon\in\mathbb Q\cap(0,1/2)$ in the same integer encoding or a binary precision parameter $p_\epsilon$ requesting $\epsilon=2^{-p_\epsilon}$. Fixed-support observable matrices and the local factors of product observables have entries in $\mathbb Q(i)$ with the same encoding. The local hypotheses and fixed scale of Theorem 1 are assumed. The bit bounds allow polynomial factors in input length and precision bits, with constants depending on $c$. The shift is significant since the unshifted matrix $\left(\begin{smallmatrix}0&1\\1&2\end{smallmatrix}\right)$ has minimum $1-\sqrt2$ and irrational excited projection.

\textbf{No rank-decision promise gap is needed.} Exact fraction-free Gaussian elimination after clearing denominators over $\mathbb Q(i)$ decides image and kernel ranks. For a column basis $U$ of $\operatorname{ran}a_j$ and a full-rank factorization $H_C=AB$ with $A$ of full column rank and $B$ of full row rank, use
\[
h_j=U(U^\dagger U)^{-1}U^\dagger,\qquad
 H_C^+=B^\dagger(BB^\dagger)^{-1}(A^\dagger A)^{-1}A^\dagger .
\]
The two products of the latter with $H_C$ are the orthogonal projections onto its column and row spaces, and the formula inverts the map between those spaces. Use zero for a zero image and $0^+=0$. Every required local inverse has constant dimension. In particular the entries of the precomputed coefficients and all tests of local rank are exact. With $\beta\ge2$ one can take
\[
K=\max\{2N,\ \lceil\log_2(100N/\epsilon)\rceil+N\lceil\log_2 d\rceil\}
\]
by integer comparisons, which meets the inequalities in Appendix~\ref{app:thm4}. No evaluation of a real contraction rate to a decision threshold is needed.

Clear denominators jointly over the possible entries of each vertex, including any addressed local weight table. For a partial contraction use the product of these denominators over processed vertices, multiplying only for disjoint vertex sets. With $O(qNK)$ vertices of fixed alphabet there are at most $\exp[O_D(qNK)]$ assignments. Even the sum of absolute cleared numerators has bit length polynomial in the input length, $N,K$. The same argument applies to the deterministic circuits of Appendix~\ref{app:thm4} with their polynomial number of bits and rational lookup tables. Rebuild the Gram matrices from original overlaps at every selection step. For cleared $b\times b$ entries of at most $H_0$ bits the determinant expansion bounds all minors by $O(b(H_0+\log(2b)))$ bits. Fraction-free elimination, inverse entries, sums over a fixed number of selected indices and cross multiplication of real ratios thus use polynomial bit complexity in the input length, $N,K,b$. This also bounds the bit lengths in the chain and tree norm contractions by clearing denominators per tensor. Inertia queries add polynomial dependence on the requested bisection precision.

\textbf{Preparation.} The exact classical outputs use rational PEPO, MPS or TTN tensors over $\mathbb Q(i)$ with a single reciprocal square root $F_0^{-1/2}$ for column normalization. The compiled quantum gate sequence is a binary-precision approximation with vector error at most $\epsilon$ relative to $\psi_G$. More precisely, the PEPO for $Q$ has no normalization factor, and fixing $x$ and attaching $F_0^{-1/2}$ gives the unit PEPS $\widehat f$. The rational compressed tensors give $g$ and with the same column factor represent $g/\sqrt{F_0}$ with the error bound above. For a unit compressed output use its exactly contracted rational squared norm $F_g=\langle g,g\rangle$ and replace the one scalar by $F_g^{-1/2}$. Projection can change this norm. No square root enters the rational selection or tensor entries.

To prepare $\widehat g$ from the MPS, contract suffix Grams backwards and select independent suffix columns by exact pivots. Each suffix column lies in the site space tensored with the span of the next suffix columns by the MPS recursion. For an independent column matrix $V$ with $V^\dagger V=L_0D_0L_0^\dagger$, use the orthonormal basis $V(L_0^\dagger)^{-1}D_0^{-1/2}$, with $L_0$ rational unit lower triangular and $D_0$ positive rational diagonal. Start with the one column $g$ and end with the scalar space. Adjacent basis overlaps give isometries into site times next suffix space. Compute the overlaps of the original columns first by contraction and then apply the two basis changes. Each resulting entry involves rational arithmetic and diagonal square roots without a recursion of radicals. Cleared nonzero positive minors are at least one, so the minor bounds control the pivots and their reciprocals to polynomial working precision.

Pad each isometry with unused coordinates to a power-of-two space of dimension $n_0=O(d\max(1,b_{\max}))$ with at least one spare row. Reduce its columns successively to coordinate vectors by two-level special unitaries on the remaining rows. A remaining column has norm one there. Move an entry of modulus at least $1/(2\sqrt{n_0})$ to the pivot by a signed interchange, then eliminate each other entry $b'$ against the pivot $a'$ by
\[
(|a'|^2+|b'|^2)^{-1/2}
 \begin{pmatrix}\overline{a'}&\overline{b'}\\-b'&a'\end{pmatrix}.
\]
The pivot modulus only increases and the extra row permits the phase adjustment even at the last column. Reversing these operations extends the isometry to a unitary with $O(n_0^2)$ two-level operations. The pivot can be chosen by approximating moduli within $1/(8\sqrt{n_0})$ and taking a largest approximation. With the indicated lower bound on denominators the per-step error amplification in computing the rotations is at most polynomial in $n_0$. Over $O(n_0^2)$ steps this costs only $O(n_0^2\log(2n_0))$ additional guard bits besides the input and target precision bounds.

Let $N_{\rm gates}$ count the ideal two-level operations for the whole chain. If it is positive, approximate each in operator norm to $\epsilon/(2N_{\rm gates})$, including the error in computing its entries. One may use reversible basis permutations and equality controls with an explicit inverse-closed Gaussian-rational universal gate set dense in $\mathrm{SU}(2)$---for example, $U_z=\tfrac15\operatorname{diag}(3+4i,3-4i)$ and $U_y=\tfrac15\left(\begin{smallmatrix}3&4\\-4&3\end{smallmatrix}\right)$ (each in $\mathrm{SU}(2)$ with $\operatorname{Tr}(U_z)=\operatorname{Tr}(U_y)=6/5\notin\mathbb Z$, forcing irrational rotation angles modulo $\pi$ about orthogonal axes and hence density in $\mathrm{SU}(2)$) together with their inverses, controlled versions, and reversible control gates. Relabel the pair, compute the control, apply the compiled single-qubit rotation conditionally and undo the control and relabeling. Two-level synthesis by the constructive Solovay--Kitaev theorem~\cite{Kitaev1997,DawsonNielsen2006} has polylogarithmic overhead in the inverse precision. This implementation preserves relative phases and returns the work bits to zero. Telescoping the product of unitaries contributes at most $\epsilon/2$ in vector norm, zero for an empty sequence. Together with $\|\widehat g-\psi_G\|<\epsilon/2$ this proves the preparation guarantee. The gate count is $N\,\mathrm{poly}(d,\max(1,b_{\max}),\log(2N/\epsilon))$ after classical preprocessing, with $O(\log(2d\max(1,b_{\max})))$ auxiliary qubits excluding the outputs.

\textbf{Output costs.} Suppressing polynomial input and precision-bit factors gives the following bounds.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Output & Classical time & Bond dimension \\
\midrule
Exact slab MPO of $Q$ & $\exp[O_D(N^{1-1/(2D)}\sqrt{\log(2N)})]$ & Bounded by time \\
One scalar or record sum with $x,F_0$ & $T$ & --- \\
Dense MPS or binary TTN & $T\mathcal R(L^{D-1})$ & $\mathcal R(L^{D-1})$ \\
Spectrum for one cut & $T\mathcal R(\lvert\partial A\rvert)$ & --- \\
Exact PEPO of $Q$ & $\exp[O_D(L\log(2N))]$ & $\exp[O_D(L\log(2N))]$ \\
Normalized approximate PEPS including search & $T$ & $\exp[O_D(L\log(2N))]$ \\
\bottomrule
\end{tabular}
\end{table}

For fixed $r$ the tree output fits $T$ when $\log(1/\epsilon)=O((N\log(2N))^{D/(D+1)})$. The PEPS retains this time bound through $\log(1/\epsilon)=O(N)$.

\subsection{Exact Nearest-Neighbor PEPO and PEPS via Folded Bitonic Sorting Networks}

\textbf{Canonical table.} There is at most one packed local record $\omega_{x,t}$ at a spacetime node. A site $x$ can be active at up to $m+1=\Theta(K)$ distinct times $t$. All operations, message components and matrix indices at a common address are fields of that one tuple. Thus the active $(\mathrm{site},\mathrm{time})$ keys are pairwise distinct, with zero key collisions, and are strictly increasing after lexicographic sorting.

Sum over $\lceil C'K\rceil$ table slots. A used slot holds its key and the entire non-silent tuple, occupying $O(\log(2N))$ bits since $K=\Theta(N)$. Require strictly increasing occupied keys by adjacent tests followed by unique empty padding. This gives exactly one order even when many records have the same site. Validate the address and the local tensor tests from Appendix~\ref{app:thm4} (including the site-dependent physical digit bounds in $\mathcal D_x$ and routed support-site bounds), fixing all unused bits and rejecting silent entries. The weight at an occupied slot is the addressed local weight for its particular internal fields, and padding has weight one. Accumulate local costs in a saturating counter and reject upon reaching $K+1$.

At a used slot emit one message per nonempty incident spatial letter. Its key is the time and undirected edge, with the endpoint side and full letter in its payload. Reject invalid edges. Sort by key and then endpoint side, empties last. Each key occurs at most twice because the two endpoint addresses each have at most one record. Require every low endpoint to be immediately followed by a high endpoint of the same key and letter, and every high endpoint to have that matching predecessor. Edges unreported at both ends carry exactly the empty vector.

For the vertical tests add sentinels at times $-1,m+1$ for each site $x$, supplying the physical input and output indices in $\mathcal D_x$ respectively (disallowing invalid digits $j\ge d_x$) and empty exterior classical labels. Sort these and the occupied records by site and time, empties last. For consecutive entries in a site's list require equality of the outgoing lower quantum index and the incoming upper quantum index. If their times differ by one, require the facing classical labels to agree. If their times differ by more, require both facing classical labels to be empty. This fills every gap with unique silent tuples, even at a site with just its sentinels. Indeed no reported spatial component can enter a missing address by the endpoint test. Thus all its incoming broadcasts are empty, its local state and outgoing messages can be set to empty, and the unique passing quantum index meets the silence rule. The sentinels fix that index even if the whole line is silent. Conversely deleting all silent tuples of a valid assignment gives the required table, since silent tuples have unit weight, zero cost and no spatial messages. Each comparison, copy, counter update and test is a deterministic zero-one tensor with fixed tie rules and unused fields. Their acyclic circuit has exactly one extension of each passing table with fixed physical indices. By the bijection of Appendix~\ref{app:thm4} its weighted sum is $Q$ entrywise.

\textbf{Routing.} Use a virtual grid of side $L\le M=2^\ell<2L$ and $2^b=O(1)$ pages per site, with one word per page at each coordinate. This suffices because $K=O(N)$ and each slot has only a bounded number of messages. Among the $h=D\ell+b$ address bits the low $D\ell$ interleave the coordinate bits from low to high. Put the main slots in an address prefix, directional subslots on separate pages at the same coordinates and sentinels at real sites. Use empty padding for the remaining positions of each sorting array. The number of arrays is constant. Fold each axis by
\[
\phi(u)=\min(u,2L-1-u),\qquad 0\le u<M .
\]
Virtual neighbors remain neighbors or coincide. The multiplicity of preimages of a physical site or a noncollapsed edge is bounded by $2^D$. Contract collapsed wires locally with distinct indices.

In bitonic round $k=1,\ldots,h$ use stages $j=k-1,\ldots,0$ comparing addresses differing in bit $j$, moving the whole payload with its key. The direction is ascending when bit $k$ is zero, descending otherwise, with bit $h$ taken as zero. To see that the procedure sorts, threshold keys at any value. Thresholding commutes with comparisons. Two halves in opposite orders give a cyclic interval of ones. Antipodal comparisons put all zeros in the minima half when at most half the bits are ones, and all ones in the maxima half otherwise. The other half is cyclically bitonic because it projects the shorter interval of ones or zeros modulo the half length. The recursive comparison stages thus sort the separated halves in the chosen direction. Induction over rounds sorts every threshold and hence the keys, with the specified tie convention determining every payload.

For $j<D\ell$ the comparison spans $d_j=2^{\lfloor j/D\rfloor}$ edges along one axis. Send the word to one endpoint and return the appropriate output. On any line the relevant origins lie within $d_j$ of a traversed edge, so congestion is $O_D(d_j)$ words per edge at that stage. Page comparisons are local. Bit $j$ occurs in $h-j$ stages and
\[
\sum_{j<D\ell}(h-j)2^{\lfloor j/D\rfloor}
 \le D2^\ell\sum_{v\ge1}(Dv+b)2^{-v}=O_D(L).
\]
For adjacent tests and prefix additions from address $i$ to $i+1$, group $i<2^h-1$ by its number $j$ of trailing ones. Flip bits $0,\ldots,j$ in order. Just before flip $u$, the current address $i\mathbin{\mathrm{xor}}(2^u-1)$ depends injectively on $i$ in each unfolded group. The same distance count bounds congestion by
\[
\sum_{j<h}\sum_{u\le j,\ u<D\ell}d_u
 =\sum_{u<D\ell}(h-u)d_u=O_D(L).
\]
A serial prefix sum uses each adjacency once, with waiting local to the addresses. Folding and bounded degree give $O_D(L)$ incident and collapsed words per site, together with $O_D(h^2)=O_D(L)$ local comparisons and flips.

Each word has polynomial alphabet size. Packing the words on each edge into a single bond therefore gives an exact nearest-neighbor PEPO with
\[
\log\chi\le C_D L\log(2N).
\]
Enumerating the local words, evaluating addressed weights and summing internal indices costs $\exp[O_D(L\log(2N))]$ overall. For $L=1$ the operations are local. Fix the input $x$ and attach $F_0^{-1/2}$ at one site to obtain the unit PEPS in (8.5). Including column search the time is (8.6).

\textbf{Virtual spectrum.} For any cut of $B$ bonds, expansion in the cut indices gives a coefficient matrix $VW^T$ with at most $\chi^B$ columns in each side map. In particular the Schmidt rank is at most $\chi^B$. Applying the vector Schmidt-tail lower-bound proof for exponential-accuracy PEPS in Appendix~\ref{app:thm3} (using (7.2) on the parallel colored Motzkin chains of Theorem 3(i)) gives $\log\chi=\Omega_{c'}(\sqrt L)$ for those examples at vector error $e^{-c'N}$. For the spectral description put $J_L=V^\dagger V$ and $J_R=W^\dagger W$. By the polar decomposition of $V$, the unnormalized reduction $VJ_R^T V^\dagger$ is an isometric image on the support of
\[
J_L^{1/2}J_R^T J_L^{1/2}.
\]
After normalization the nonzero spectra with multiplicities agree even for singular Grams. The ordered spectrum of the true ground reduction differs in $\ell^1$ by at most twice (8.5). This spectral identity alone gives no locality estimate for the logarithm.

\textbf{Clustering.} For disjoint supports of $A,B'$ at sup distance $l$, put $u=\lfloor(l-1)/(c_0R_0)\rfloor$. In $GA\Pi^u B'G$ scan the gates from $A$, commuting each gate missing the growing support left into $G$. Retained gates enlarge the support by at most $uc_0R_0<l$, hence commute past $B'$ and are absorbed on the right. This gives $GAB'G$. Replacing $\Pi^u$ by $G$ costs
\[
\|GAB'G-GAGB'G\|\le e^{-a_{{\rm gl},e}u}\|A\|\|B'\|.
\]
The intermediate $G$ matters for degenerate ground spaces. For nearest-neighbor qubit equality penalties the equal superposition of the two constant strings has connected endpoint $Z$ correlation one.

\subsection{Physical-Boundary Modular Hamiltonian and Tripartite Entropy Obstructions}

Place congruent square rings of length $n$ in two adjacent layers of a three-dimensional box, with the upper ring on the physical boundary. Initialize upper qubits $U_i$ to zero and lower pairs $x_i,y_i$ to $|+\rangle$ and $|p_i\rangle=\sqrt{1-p_i}|0\rangle+\sqrt{p_i}|1\rangle$, respectively. Pin unused qubits to zero. With cyclic indices, three CNOT layers, one per control type, write
\[
U_i=x_i\oplus x_{i+1}\oplus y_i
\]
while retaining the controls. For diagonal controls use two-edge paths with swaps undone, scheduled in boundedly many colors since the paths have bounded overlap. Conjugating the initial one-qubit complement projections by this bounded-depth circuit preserves commutation, frustration freeness and uniqueness. Keep fixed light-cone labels. Every induced sum consists of commuting projections and has a common zero vector and integer spectrum, hence gap at least one whenever nonzero.

Tracing the orthogonal control strings gives a classical mixture. Cyclic differencing over $\mathbb F_2$ has kernel the constant strings, so its image consists of all even strings and the uniform input gives their uniform distribution. Independent flips preserve uniformity within parity classes, and the parity mean becomes $\lambda=\prod_i(1-2p_i)$. With $P_Z=Z^{\otimes n}$ we get
\[
\varrho_U=2^{-n}(I+\lambda P_Z),\qquad
 -\log\varrho_U=\left(n\log2-\tfrac12\log(1-\lambda^2)\right)I
 -\operatorname{artanh}(\lambda)P_Z ,
\]
where the logarithm formula uses $|\lambda|<1$. Tracing out any site kills $P_Z$, so every proper marginal is maximally mixed. One $p_i=1/4$ and all others zero give $\lambda=1/2$.

Let $H_\partial=\sum_S h_S$ be self-adjoint on these physical qubits and suppose uniformly in the physical metric that
\[
\sup_i\sum_{S\ni i,\ \operatorname{diam}S\ge R}\|h_S\|\le Ce^{-\mu R}
 \qquad (R\ge0).
\]
The norm-one functional $T\mapsto2^{-n}\operatorname{Tr}(P_Z T)$ kills the identity and every term missing a site. All contributing terms contain any fixed site of $U$ and span the ring. Thus with $e_n=Ce^{-\mu\operatorname{diam}U}$ their contribution in absolute value is at most $e_n$, giving
\[
\inf_{a\in\mathbb R}\|-\log\varrho_U-H_\partial-aI\|
 \ge|\operatorname{artanh}\lambda|-e_n .
\]
Compression onto fixed pure spectators increases neither norm nor support. This estimate concerns the physical ring algebra and metric.

Write $h_2(p)=-p\log p-(1-p)\log(1-p)$ with $0\log0=0$, $\tau=2^{-n}I$ and $\sigma=e^{-H_\partial}/\operatorname{Tr}e^{-H_\partial}$. The two parity sectors have dimension $2^{n-1}$ each and weights $(1\pm\lambda)/2$. Hence
\[
S_U=(n-1)\log2+h_2((1+\lambda)/2).
\]
Subtracting relative entropies cancels the partition function, so
\[
\begin{aligned}
 D(\varrho_U\Vert\sigma)
 &=D(\tau\Vert\sigma)+n\log2-S_U+
 \lambda 2^{-n}\operatorname{Tr}(P_Z H_\partial)\\
 &\ge\log2-h_2((1+\lambda)/2)-|\lambda|e_n .
 \end{aligned}
\]
For fixed $0<|\lambda|<1$ total relative entropy stays bounded away from zero as the ring grows. Pinsker's inequality does not turn this into a trace-distance lower bound.

Partition the ring into three nonempty arcs $A,B,C$. Each proper union has entropy equal to its size times $\log2$, giving
\[
I_3=S_A+S_B+S_C-S_{AB}-S_{AC}-S_{BC}+S_{ABC}
 =h_2((1+\lambda)/2)-\log2 .
\]
Alternatively take opposite sides $X,Z$, assigning corners consistently, and let $Y$ be the union of the two intervening sides. The ambient separation of $X,Z$ and both buffer lengths are $\Theta(n)$. Although $\varrho_{XZ}$ is a product, the conditional mutual information is
\[
I(X:Z\mid Y)=S_{XY}+S_{YZ}-S_Y-S_{XYZ}=\log2-h_2((1+\lambda)/2).
\]

Set $p_i(t)=t^2c/n$ for $0\le t\le1$, fixed $c>0$ and large $n$. The gaps persist. By unitary invariance and diagonalization on the two-state span, each modified projector changes from its initial value in norm by $\sqrt{1-|\langle0|p_i(t)\rangle|^2}=\sqrt{p_i(t)}$. Bounded overlap gives $O(n^{-1/2})$ local change. Here $\lambda(t)=(1-2t^2c/n)^n$. From $\lambda=1$ initially to $\lambda\to e^{-2c}$ finally, the ring entropy $S_U$ and the tripartite information $I_3=h_2((1+\lambda)/2)-\log2$ each increase by $h_2((1+e^{-2c})/2)>0$, whereas the conditional mutual information $I(X:Z\mid Y)=\log2-h_2((1+\lambda)/2)$ decreases by $h_2((1+e^{-2c})/2)>0$ in the limit. In particular, $\Delta I_3$ and $\Delta I(X:Z\mid Y)$ have opposite signs. Fixed $0<p_i=p<1/2$ gives $I_3\to0$. These region-specific quantities need not be topological invariants. For global trace distance $\delta'=o(1/N)$, the Fannes--Audenaert entropy continuity inequality~\cite{Audenaert2007} and contractivity of partial trace bound the seven-term error by $7(\delta'N\log d+h_2(\delta'))=o(1)$. This proves Theorem 4. \hfill$\square$

\section{Zero-Log Isolated-Band Stability Across Frustrated Gapped Phases and Walsh Witness}
\label{app:frustrated}

\begin{proposition}[Zero-Log Isolated-Band Stability on Lattices and Sub-Exponential Graphs]
\label{prop:H1}
Let $H(u)=\sum_j k_j(u)$, $0\le u\le 1$, have continuous, piecewise $C^1$ self-adjoint terms on fixed support labels as in Appendix~\ref{app:setup}, with $\|k_j(u)\|\le J$ and
\[
J_{\rm loc}=\sup_x\sum_{j:x\in X_j}\int_0^1\|\dot k_j(u)\|\,du=O(1).
\]
Let $P(u)$ be a continuous spectral projection of rank $r$ whose selected energies are separated from all unselected energies by at least $\Delta>0$ uniformly (allowing internal splittings and level crossings). Then there exists a unitary transport $U(u)P(0)U(u)^\dagger=P(u)$ with $U(0)=I$ such that for every unit vector $\psi_0\in\operatorname{ran}P(0)$, $\psi_1=U(1)\psi_0$, and every cut $A\subseteq V$ with $B=|E(A,A^c)|$,
\begin{equation}
\label{eq:H.stab}
|S_{\psi_1}(A)-S_{\psi_0}(A)|\le
\begin{cases}
C_D B J_{\rm loc}\min(1,\Delta)^{-(2D+1)} & \text{on rectangular lattices, at arbitrary band rank } r,\\
C B J_{\rm loc} & \text{on uniformly sub-exponential graphs, at rank } r\le r_0.
\end{cases}
\tag{H.1}
\end{equation}
Here $S_\psi(A)=S_1(\psi_A)$, and constants depend on $d,R_0,\rho,J$ and the geometry (and in the second line also on $\Delta,r_0$). If $P(0)=G$ for an initial model satisfying the hypotheses of Theorem~\ref{thm:1} (with $r\le r_0$ on general sub-exponential graphs), then every unit vector in the final band satisfies $S_{\psi_1}(A)\le \tfrac12\log r + C' B$, where $C'$ inherits the initial parameters of Theorems~\ref{thm:1}--\ref{thm:2} together with $J_{\rm loc}$ and $\Delta$ (and $r_0$ on general graphs). In particular, the qubit path $H(u)=-\sum_i X_i + u\sum_{T\neq\varnothing} J_T \prod_{i\in T} Z_i$ (real couplings of either sign, bounded range and incidence, $\max_i\sum_{T\ni i}|J_T|\le 0.15$; noncommuting and frustrated whenever $u>0$ and at least one $J_T\neq 0$) maintains a unique ground state, gap at least $2e^{-0.2}-0.4e^{0.2}>1.1488$, and $S_\psi(A)\le CB$ throughout $u\in[0,1]$.
\end{proposition}

\noindent\textit{Proof strategy.}---We prove Proposition~\ref{prop:H1} self-contained from three ingredients: a ten-line elementary commutator bound with constant $10/9$, a self-contained open-box Lieb--Robinson localization bound~\eqref{eq:9.4}, and exact unitary spectral-flow transport. On lattices, rapid-decay smooth kernels give arbitrary-rank band stability~\eqref{eq:9.5}. On general uniformly sub-exponential graphs where smooth super-polynomial decay can fail against arbitrary sub-exponential ball growth, bounded band rank $r\le r_0$ enables a finite Borel grid of cutoff jumps $b(u)$ with Gaussian-regularized sinc filters achieving exponential accuracy $O(e^{-c_3 l})$ on band columns. Subsection~H.3 verifies uniform gap $>1.1488$ and noncommuting frustration (whenever $u>0$ and some $J_T\neq 0$) for the multi-body transverse-field family via Walsh fixed-point contraction.

\subsection{Elementary Commutator Bound (Constant $10/9$)}

Van Acoleyen, Mari\"en, and Verstraete~\cite{VAMV2013} and Mari\"en, Audenaert, Van Acoleyen, and Verstraete~\cite{MAAVV2016} established small incremental entangling with ancillas and lattice gapped-phase stability of the von Neumann area law, reducing Bravyi's small incremental mixing conjecture to $\|[X,\log Y]\|_1\le c\,h_2(p)$. The optimal uniform constant $c=1$ was proved on separable Hilbert spaces via the operator layer cake theorem by Stottmeister~\cite{Stottmeister2026} (see also Cao~\cite{Cao2026} for pointwise-sharp mixing bounds). For the transport bounds proved below, any uniform $O(1)$ constant suffices; to keep this appendix completely self-contained, we include the following ten-line elementary proof with constant $10/9$.

Let $0\le X\le Y$, $\operatorname{Tr}Y=1$, $\operatorname{Tr}X=p$ and $h_2(p)=-p\log p-(1-p)\log(1-p)$, using the continuous endpoint values. Since $\ker Y\subseteq\ker X$, restrict all operators to the support of $Y$. At $p=0,1$ we have $X=0,Y$ respectively, so assume $0<p<1$. Take eigenpairs $(x_i,|i\rangle)$ of $X$ and $(y_j,|j'\rangle)$ of $Y$. Put $U_{ji}=\langle j'|i\rangle$ and omit null $X$ columns in logarithms. The contraction $T=Y^{-1/2}XY^{-1/2}$ satisfies $T^2\le T\le I$, giving $XY^{-1}X\le X$.

\textbf{Short proof with constant $10/9$.} Give $Z=\log(y_j/x_i)$ mass $x_i|U_{ji}|^2/p$. Set $l=-\log p$, $D=(\log Y)\sqrt X-\sqrt X(\log X+l/2)$, zero on null columns. Then
\[
\begin{aligned}
\mathbb E e^Z&\le\sum_j y_j/p=1/p,\quad\mathbb E e^{-Z}=\mathrm{Tr}(XY^{-1}X)/p\le1,\\
\cosh\sqrt{\mathbb E(Z-l/2)^2}&\le\mathbb E\cosh(Z-l/2)\le p^{-1/2},\\
C:=\|[X,\log Y]\|_1&=\|\sqrt X D^\dagger-D\sqrt X\|_1\le2\sqrt p\|D\|_2\\
&=2p\sqrt{\mathbb E(Z-l/2)^2}\le2pw,\quad w=\operatorname{arcosh}(p^{-1/2}),\\
1+l-1.8w&\ge1+\log(100/19)-0.9\log19>0.010.
\end{aligned}
\]
We used convexity of $\cosh\sqrt x$ by its series, trace duality with Cauchy--Schwarz, and minimization of $1+2\log\cosh w-1.8w$ at $\tanh w=.9$. Hence
\begin{equation}
\label{eq:H.1}
\|[X,\log Y]\|_1 \le \frac{10}{9}\, p\log(e/p). \tag{H.2}
\end{equation}

\subsection{Exact Spectral-Flow Transport on Lattices and Bounded-Rank Bands on Sub-Exponential Graphs}

On finite bounded-degree graphs take $H(u)=\sum k_j(u)$, $u\in[0,1]$, each term self-adjoint, continuous and piecewise $C^1$ on finitely many closed pieces. Bound site dimension, nonempty label diameter, incidence and norm by $d,R_0,\rho,J$. Require uniform ball bound $f(t)$, $\log f(t)=o(t)$, and $J_{\rm loc}=\sup_x\sum_{j:x\in X_j}\int_0^1\|\dot k_j\|du=O(1)$ for fixed labels $X_j$. Let $B$ count cut edges of $A$. A continuous spectral band projection $P$ of exterior gap $\Delta>0$ has constant trace. Locally $P=(2\pi i)^{-1}\oint(z-H)^{-1}dz$ on fixed enclosing contours by spectral expansion and continuity. Thus internal crossings and splittings preserve piecewise differentiability.

\textbf{Propagation.} Freeze $u$, put $\tau_t(O)=e^{itH}Oe^{-itH}$, $C(S,t)=\sup_{\|O\|=1}\|[\tau_t(O),B_0]\|$ for $O,B_0$ on $S,T$. Only $H_S^{\rm touch}=\sum_{Z\cap S\ne\varnothing}k_Z$ contributes to $[H,O]$. Jacobi and unitary removal of the homogeneous commutator with $i\tau_t(H_S^{\rm touch})$ leave source $i[[\tau_t(H_S^{\rm touch}),B_0],\tau_t(O)]$, giving
\[
C(S,t)\le2\|B_0\|\mathbf1_{S\cap T\ne\varnothing}+2\sum_{Z\cap S\ne\varnothing}\|k_Z\|\int_0^{|t|}C(Z,\mathrm{sgn}(t)x)dx .
\]
With $g=\max\{1,\lceil\rho f(R_0)\rceil\}$ as in Sec.~\ref{sec:local-gap}, each label $S$ meets at most $\#\{j:X_j\cap S\ne\varnothing\}\le\rho|S|\le\rho f(R_0)\le g$ labels. Starting with one such label $S$, the remainder after $n$ iterations is bounded by $2\|B_0\|(2Jg|t|)^n/n!$, which tends to zero. A chain reaching $T$ after $n$ interactions requires $nR_0\ge d_0=\operatorname{dist}(S,T)$. For any fixed $\mu>0$, weighting the nonzero contributions by $e^{\mu(nR_0-d_0)}\ge1$ and summing the exponential series gives $2\|B_0\|e^{v|t|-\mu d_0}$ with $v=2Jge^{\mu R_0}$. The same bound holds after any interaction deletions.

Retain complete labels in the $l$-neighborhood $\Omega$ of $S$ or its lattice bounding rectangle expanded by $l$. Differentiating $\tau_{t-x}\tau_x^\Omega(O)$ gives $-i\tau_{t-x}([H-H_\Omega,\tau_x^\Omega(O)])$. Only $Cf(C+Cl)$ boundary terms at distance $\ge l-R_0$ can contribute. Integration costs $C\|O\||t|f(C+Cl)e^{v|t|-\mu(l-R_0)}$. Taking $vb_{\rm lr}<\mu/2$ absorbs sub-exponential factors and gives
\begin{equation}
\label{eq:9.4}
\|\tau_t(O)-\tau_t^\Omega(O)\|\le C\|O\|e^{-c_{\rm lr}l}\quad(|t|\le b_{\rm lr}l). \tag{9.4}
\end{equation}
Otherwise use $2\|O\|$.

\textbf{Transport.} For rapidly decreasing real even $a$ of integral one extend $W[a](t)=-\int_t^\infty a(x)dx$ oddly from $t>0$. With transform $\int e^{it\omega}a(t)dt$, integration by parts including jump $-1$ gives $\widehat{W[a]}=-i(1-\widehat a)/\omega$, zero at zero. Choose smooth even $\chi$ supported in $(-1,1)$, one near zero, by mollifying a smaller interval. Its inverse transform $a=(2\pi)^{-1}\int e^{-it\omega}\chi(\omega)d\omega$ decays rapidly by parts. Inversion follows by inserting $e^{-\epsilon t^2/2}$, giving Gaussian convolution of variance $\epsilon\downarrow0$. For $\delta=\min(1,\Delta)$ take
\[
K=\sum K_j,\qquad K_j=\int W[a](\delta t)\tau_t(\dot k_j)dt.
\]
This generator is self-adjoint since $W[a]$ is real. The bound $\|K_j\|\le\delta^{-1}\|W[a]\|_{L^1}\|\dot k_j\|$ gives integrability on the path for each finite system. With row minus column energy $\omega$, the multiplier $-i(1-\chi(\omega/\delta))/\omega$ equals $-i/\omega$ across the exterior gap.

For both self-adjoint generators in this proof the Carath\'eodory solution of $U(u)=I-i\int_0^u K(x)U(x)dx$ exists uniquely by Bochner iteration (factorial bound $(\int\|K\|)^n/n!$ also for differences). Almost everywhere $\dot U=-iKU$ and differentiating $[H,P]=0$ gives $\dot P_{eg}=-\dot H_{eg}/(E_e-E_g)=-i[K,P]_{eg}$ for exterior $e$, interior $g$. Adjoints give the reverse block and differentiating $P^2=P$ gives zero diagonal blocks. Thus $(U^\dagger U)'=(U^\dagger PU)'=0$ almost everywhere, giving $U^\dagger U=I,\ U^\dagger PU=P(0)$ everywhere by absolute continuity.

\textbf{Entropy differentiation.} Fix a finite system and a transported unit vector $\psi(u)=U(u)\psi_0$ in the band. Write $\varrho_A=\operatorname{Tr}_{A^c}|\psi\rangle\langle\psi|$. Choose $0<\epsilon\le1/\dim\mathcal H_A$ and set
\[
M_A=\varrho_A+\epsilon I,\qquad
 c=\operatorname{Tr}M_A=1+\epsilon\dim\mathcal H_A\le2,\qquad
 S_\epsilon=-\operatorname{Tr}(M_A\log M_A).
\]
The matrix path $M_A$ is absolutely continuous. Its spectrum lies in $[\epsilon,1+\epsilon]$, where the series for $\log$ about $1+\epsilon$ and its derivative converge uniformly. Differentiating the trace of polynomial truncations, using cyclicity and $\operatorname{Tr}\dot\varrho_A=0$, and passing to the limit against the integrable $\|\dot\varrho_A\|_1$ proves absolute continuity of $S_\epsilon$ and gives almost everywhere
\[
\dot S_\epsilon=-\mathrm{Tr}(\dot\varrho_A\log M_A)=\mathcal L_u(K),\quad
 \mathcal L_u(V)=i\langle\psi,[\log M_A\otimes I,V]\psi\rangle .
\]
Terms supported entirely on one side vanish by commutation with $\log M_A\otimes I$ or by $[\varrho_A,\log M_A]=0$ after reduction. If $K'$ acts on $A$ and a complementary factor $b$ of dimension $d_b$, partial trace and trace duality give
\[
|\mathcal L_u(K')|\le\|K'\|\|[\varrho_{Ab},\log M_A\otimes I_b]\|_1 .
\]
For positive $Z$ on $Ab$ and basis projections $E_k$ on $b$, Cauchy--Schwarz on $\sum_k\sqrt Z E_kv$ gives $Z\le d_b\sum_k E_kZE_k$. Each diagonal block is bounded by their sum $\operatorname{Tr}_b Z$, so $Z\le d_b(\operatorname{Tr}_b Z)\otimes I_b$. In particular
\[
X=\frac{\varrho_{Ab}}{d_b^2c}\le Y=\frac{M_A\otimes I_b}{d_bc},
 \qquad \operatorname{Tr}Y=1,\qquad p=\operatorname{Tr}X=1/(d_b^2c).
\]
The scalar shift in $\log Y$ drops out of the commutator. Dividing the elementary commutator bound~\eqref{eq:H.1} by $p$ therefore yields $|\mathcal L_u(K')|\le\frac{10}{9}(1+2\log d_b+\log c)\|K'\|$, uniformly for the chosen range of $\epsilon$ since $c\le2$.

For open dynamics on the $l$-neighborhood of $X_j$ let $K_j^{(l)}$ be the integral defining $K_j$ with $\tau_t$ replaced by $\tau_t^\Omega$. Split the integral at $|t|=b_{\rm lr}l$. By (9.4) and rapid decay of the scaled kernel,
\[
\|K_j-K_j^{(l)}\|\le C_N\|\dot k_j\|\delta^{-1}(1+\delta l)^{-N}.
\]
Telescope at radii $0,1,2,4,\ldots$ until coverage. Each difference satisfies the same bound up to constants, and the initial term has norm $O(\|\dot k_j\|/\delta)$. In a crossing shell, paths from an anchor $x_j\in X_j$ to both sides encounter a cut edge within $C+Cl$. In open or periodic lattice boxes this allows $O(B(1+l)^D)$ anchors, and $\log d_b=O((1+l)^D)$. The integral of the sum of $\|\dot k_j\|$ at each anchor is at most $J_{\rm loc}$. For $N>2D$ the dyadic sum of $(1+l)^{2D}(1+\delta l)^{-N}$ is $O(\delta^{-2D})$ by splitting at $1/\delta$ and summing two geometric series. The integrated estimate is uniform in the allowed $\epsilon$. At both endpoints take $\epsilon\downarrow0$ in the fixed finite system, using continuity of $-x\log x$ at zero. This gives
\begin{equation}
\label{eq:9.5}
|S_{\psi_1}(A)-S_{\psi_0}(A)|\le CBJ_{\rm loc}\delta^{-(2D+1)}. \tag{9.5}
\end{equation}

\textbf{Graph extension.} For self-adjoint $K'$ with support in $A$ contained in $a$, let $D_a=\dim\mathcal H_a$, $X=M_A/c$, $Y=(\mathrm{Tr}_a X)\otimes I_a/D_a$. The preceding block inequality gives $X\le D_a^2Y$, hence $XY^{-1}X\le D_a^2X$. In mixed eigenbases give $Z=\log(x_i/y_j)$ mass $x_i|\langle j'|i\rangle|^2$. Then $\mathbb E e^Z=\mathrm{Tr}(XY^{-1}X)\le D_a^2$, $\mathbb E e^{-Z}=1$, so $\mathbb E\cosh(Z-\log D_a)\le D_a$. For $L=\log X-\log Y-(\log D_a)I$, mixed entries give $\|L\sqrt X\|_2^2=\mathbb E(Z-\log D_a)^2\le\operatorname{arcosh}^2D_a$ by convexity. Since $\log M_A-L$ commutes with $K'$ and $\mathrm{Tr}(\varrho_A L^2)\le c\|L\sqrt X\|_2^2$, Cauchy--Schwarz gives
\begin{equation}
\label{eq:9.6}
|\mathcal L_u(K')|\le2\sqrt c\,\operatorname{arcosh}(D_a)\|K'\psi\|. \tag{9.6}
\end{equation}

\textbf{Lemma (Measurable filter for bounded-rank bands).} Suppose $1\le r\le r_0$. There is a Borel choice of a cutoff $b(u)$ taking finitely many values, with a self-adjoint integrable generator $K=\sum_jK_j$ exact across the band gap. Uniformly in $u$ there are real odd kernels $W[a_l]$ for which, on all matrix columns with column energy in the band, the multiplier error is $O(e^{-c_3l})$ for some $c_3>0$ depending only on $\Delta,r_0$.

\textit{Proof.} Use the grid
\[
w=\frac{\Delta}{3(r_0^2+1)},\qquad
 b_k=\frac{\Delta}{3}+(k-\tfrac12)w,\qquad 1\le k\le r_0^2+1.
\]
Near any parameter value, project a fixed basis of the band there by $P(u)$ and orthonormalize. The resulting continuous local frame identifies the restriction of $H(u)$ with a continuous $r$-dimensional Hermitian matrix. Weyl's inequality gives continuous ordered band eigenvalues, which agree on frame overlaps. Hence the sets
\[
F_k=\left\{u\in[0,1]:
 \min_{\lambda,\nu\in\sigma_{\rm band}(H(u))}
 \bigl||\lambda-\nu|-b_k\bigr|\ge w/3\right\}
\]
are closed. Each of at most $r_0^2$ absolute differences excludes at most one midpoint because their spacing is $w$. Thus these sets cover $[0,1]$. Set $b(u)=b_k$ on $F_k\setminus\bigcup_{j<k}F_j$. This is a finite Borel partition.

Let $N=\dim\mathcal H$. Partition parameter space by the partition of $\{1,\ldots,N\}$ into equal values in the ordered full spectrum of $H(u)$. Each stratum is Borel by the equality and strict inequality tests on continuous ordered eigenvalues. On it, enumerate the distinct eigenvalues by their first indices. For each such $\lambda$ take
\[
E_\lambda(u)=\prod_{\nu\in\sigma(H(u))\setminus\{\lambda\}}
 \frac{H(u)-\nu I}{\lambda-\nu}.
\]
The factors range over distinct values. On an eigenvector this polynomial acts by one at $\lambda$ and zero at every other energy. It gives the entire eigenspace projection, independently of any basis, and is Borel on its stratum since the denominators there are nonzero. These finitely many formulas define the spectral sums measurably even at crossings.

Set $\dot k_j$ to zero at undefined derivatives and define, with $b=b(u)$,
\[
m_b(\omega)=\begin{cases}0&|\omega|<b,\\-i/\omega&|\omega|\ge b,\end{cases}
 \qquad K_j(u)=\sum_{\lambda,\nu}m_b(\lambda-\nu)E_\lambda(u)\dot k_j(u)E_\nu(u).
\]
The multiplier satisfies $m_b(-\omega)=\overline{m_b(\omega)}$, so $K_j$ is self-adjoint. The spectral blocks are pairwise orthogonal in Hilbert--Schmidt inner product. Thus
\[
\|K_j(u)\|_2^2
 =\sum_{\lambda,\nu}|m_b(\lambda-\nu)|^2\|E_\lambda\dot k_jE_\nu\|_2^2
 \le (3/\Delta)^2\|\dot k_j(u)\|_2^2.
\]
In each finite system $\|\dot k_j\|_2\le\sqrt N\|\dot k_j\|$ is integrable. Measurability and the bound $\|K_j\|_2\le(3/\Delta)\|\dot k_j\|_2$ give Bochner integrability of $K=\sum_j K_j$ in $L^1([0,1])$ across all cutoff jumps. At every exterior-to-band difference $|\omega|\ge\Delta>b$ the multiplier is $-i/\omega$, so the transport argument applies. Such differences satisfy $|\omega|-b\ge\Delta/3$. For internal differences the choice of $F_k$ gives the desired margin. Thus every band column has $\bigl||\omega|-b\bigr|\ge w/3$.

For integers $l\ge l_0$ use
\[
a_l(t)=\frac{\sin(bt)}{\pi t Z_l}e^{-t^2/(2l)},\qquad
 G_l(x)=\sqrt{\frac l{2\pi}}e^{-lx^2/2},\qquad
 A_l=\mathbf1_{[-b,b]}*G_l,\qquad Z_l=A_l(0).
\]
Writing $\sin(bt)/(\pi t)=(2\pi)^{-1}\int_{-b}^b e^{-itx}dx$ gives $\widehat a_l=A_l/Z_l$. For a centered Gaussian of variance $1/l$ the probability outside $[-s,s]$ is at most $2e^{-ls^2/2}$, by the exponential moment at $ls$ on each tail. Hence $1-Z_l\le2e^{-lb^2/2}$ and $Z_l\ge1/2$ for one uniform $l_0$. The even function $A_l$ is largest at zero by the derivative formula below. In particular $0\le\widehat a_l\le1$ and $\widehat a_l(0)=1$.

\begin{enumerate}
\item \textbf{Near zero}, $|\omega|\le b/2$ and $m_b(\omega)=0$. On $|x|\le b/2$ both Gaussian values are nonnegative and at most $\sqrt{l/(2\pi)}e^{-lb^2/8}$. Therefore

\[
|A_l'(x)|=|G_l(x+b)-G_l(x-b)|\le\sqrt{l/(2\pi)}e^{-lb^2/8}.
\]
By the mean value theorem,

\[
|1-\widehat a_l(\omega)|=\frac{|A_l(0)-A_l(\omega)|}{Z_l}
\le 2|\omega|\sqrt{l/(2\pi)}e^{-lb^2/8}.
\]
Dividing by $|\omega|$ cancels this factor exactly and gives
$|\widehat{W[a_l]}(\omega)-m_b(\omega)|\le C\sqrt l\,e^{-lb^2/8}$.
At zero the quotient tends to zero since $A_l'(0)=0$, so the estimate includes $\omega=0$.

\item \textbf{Below the threshold}, $b/2<|\omega|\le b-w/3$ and $m_b(\omega)=0$. The integration interval for $A_l(\omega)$ contains $[-w/3,w/3]$. Thus

\[
0\le1-\widehat a_l(\omega)\le2(1-A_l(\omega))\le4e^{-lw^2/18},
\qquad 1/|\omega|<2/b\le6/\Delta .
\]
Hence $|\widehat{W[a_l]}(\omega)-m_b(\omega)|\le(24/\Delta)e^{-lw^2/18}$.

\item \textbf{Above the threshold}, $|\omega|\ge b+w/3$ and $m_b(\omega)=-i/\omega$. The integration interval lies outside $(-w/3,w/3)$, giving $A_l(\omega)\le2e^{-lw^2/18}$. Since $1/|\omega|\le3/\Delta$,

\[
|\widehat{W[a_l]}(\omega)-m_b(\omega)|
=\frac{\widehat a_l(\omega)}{|\omega|}
=\frac{A_l(\omega)}{Z_l|\omega|}
\le(12/\Delta)e^{-lw^2/18}.
\]
\end{enumerate}

The three regimes exhaust the band columns. The positive lower bounds on $b,w$ absorb $\sqrt l$ into a slightly slower exponential. \hfill$\square$

For full dynamics the error on each band eigenvector has norm at most $Ce^{-c_3l}\|\dot k_j\|$, by summing squared matrix entries down that column. Bounding the operator norm on the band by the Hilbert--Schmidt norm on its $r$ columns costs at most $\sqrt{r_0}$. Also
\[
\int_{|t|\ge T}|W[a_l](t)|dt\le2\int_T^\infty x|a_l(x)|dx\le C\int_T^\infty e^{-x^2/(2l)}dx,
\]
which is $O(\sqrt l)$ at $T=0$ and $O(\sqrt l\,e^{-b_{\rm lr}^2l/4})$ at $T=b_{\rm lr}l$ by extracting half the Gaussian exponent. Use (9.4) up to this time and the trivial norm bound beyond it. With $\Omega$ the $l$-neighborhood of $X_j$, decreasing $c_3>0$ if necessary, this yields
\[
K_{j,l}=\int W[a_l](t)\tau_t^\Omega(\dot k_j)dt,\qquad
 \|(K_{j,l}-K_j)P\|\le Ce^{-c_3l}\|\dot k_j\|.
\]
Fix the system, $\epsilon$ and a point of differentiation. Since $|\mathcal L_u(V)|\le2\|(\log M_A)\psi\|\|V\psi\|$ for self-adjoint $V$, on the same exact state
\[
\dot S_\epsilon=\lim_{m\to\infty}\sum_j\left[\mathcal L_u(K_{j,l_0})+
 \sum_{l=l_0+1}^m\mathcal L_u(K_{j,l}-K_{j,l-1})\right].
\]
The convergence used here is on band columns. For example, if an exterior-to-exterior difference equals $b$, then $A_l(b)\to1/2$ while $m_b(b)=-i/b$, so the multipliers need not converge to each other there. The shells are measurable because $b$ has finite range and each open evolution is continuous in the frozen Hamiltonian. On the exact vector $\psi$ the norm of each difference is bounded by $Ce^{-c_3l}\|\dot k_j\|$ by subtraction. For the initial term enlarge $C$ using $\|K_{j,l_0}\|\le C\sqrt{l_0}\|\dot k_j\|$. Only crossing shells contribute. Each has an anchor within $C+Cl$ of a cut edge, giving at most $2Bf(C+Cl)$ possible anchor sites. Its part in $A$ has $\operatorname{arcosh}D_a\le\log(2D_a)\le Cf(C+Cl)$. Integrate the absolute majorant from (9.6), summing the derivative norms per anchor using $J_{\rm loc}$. This gives
\[
\int_0^1|\dot S_\epsilon|du\le CBJ_{\rm loc}\sum_{l\ge l_0}e^{-c_3l}f(C+Cl)^2\le C'BJ_{\rm loc}
\]
by sub-exponential growth. At the two endpoints take $\epsilon\downarrow0$ for the fixed finite system as in (9.5). The bounds are uniform in system size. For every final band unit vector $\psi_1$, take $\psi_0=U(1)^\dagger\psi_1$. If $P(0)=G$ for an initial model satisfying the hypotheses of Theorem 1 (with $r\le r_0$ on general sub-exponential graphs), combining the pure-state von Neumann entropy estimate $S_{\psi_0}(A)\le\tfrac12\log r+C_{1/2}B$ from Theorem 2, equation (1.6) at $\alpha=1$, with the transport bound~\eqref{eq:H.stab} gives $S_{\psi_1}(A)\le\tfrac12\log r+C'B$, where $C'$ inherits the initial parameters of Theorems 1--2 together with $J_{\rm loc}$ and $\Delta$ (and $r_0$ on general graphs). For an initially lowest band this includes all final ground states since the exterior gap prevents reordering.

\subsection{Explicit Non-Commuting Frustrated Multi-Body Family}

On qubits with Pauli matrices $X_i,Z_i$ allow arbitrary real signs and shapes of bounded range and incidence,
\[
H(u)=-\sum_i X_i+u\sum_{T\ne\varnothing}J_T Z_T,\quad Z_T=\prod_{i\in T}Z_i,\quad\max_i\sum_{T\ni i}|J_T|\le0.15.
\]
Walsh characters $\sigma_T=\prod_{i\in T}\sigma_i$ of $Z$ configurations multiply by symmetric difference and are orthonormal in uniform measure. The flip $\sigma\mapsto\sigma^i$ multiplies $\phi=\exp(-\sum_{T\ne\varnothing}g_T\sigma_T/2)$ by $e^{d_i}$, $d_i=\sum_{T\ni i}g_T\sigma_T$. Cancel nonconstant coefficients of $H\phi/\phi$ by solving on all nonempty subsets with absent $J_T=0$
\[
g_T=\frac{uJ_T-[\sum_i(e^{d_i}-1-d_i)]_T}{|T|},\quad
 m(g)=\max_x\sum_{T\ni x}|T||g_T|.
\]
In $d_i^n$ choose one of $n$ factors containing $x$ when the output contains $x$. Summing this factor over $i$ costs at most $m(g)$ by the weight $|T|$. Each remaining factor costs at most $m(g)$ at fixed $i$. On $m\le t=0.2$ the map therefore has norm at most $0.15+t(e^t-1)<t$. Telescoping also chooses a differing factor (possibly the same one), giving Lipschitz bound $\sum_{n\ge2}n^2t^{n-1}/n!=e^t-1+te^t<.466$. Geometric convergence gives a real fixed point with eigenvalue $E$.

Conjugation by $\mathrm{diag}\,\phi$ takes $-(H-E)$ to $\mathcal L f(\sigma)=\sum_j c_j(\sigma)(f(\sigma^j)-f(\sigma))$, $c_j=e^{d_j}\ge e^{-t}$. Similarity gives a real eigenbasis. At a positive maximum $\mathcal L f\le0$, and zero modes propagate equality along flips. Thus zero is simple and maximal. For $\mathcal L f=-\lambda f$ nonconstant maximize $a=f(\sigma)-f(\sigma^i)>0$. Subtract these rows. Flip $i$ contributes at most $-2e^{-t}a$. For $j\ne i$ the common minimum rate contributes nonpositively since $f(\sigma^j)-f((\sigma^i)^j)\le a$. The remainder is at most
$a\sum_{j\ne i}|c_j(\sigma)-c_j(\sigma^i)|\le2ae^t\sum_{T\ni i}(|T|-1)|g_T|\le2at e^t$.
Thus $\lambda\ge2e^{-0.2}-0.4e^{0.2}>1.1488$. The product start $|+\rangle^{\otimes|\Lambda|}$ and $J_{\rm loc}\le0.15$ give $S_\psi(A)\le CB$. Nonzero $uJ_T Z_T$ anticommutes with $X_i$ for $i\in T$, precluding common minimizers.

\twocolumngrid


\begin{thebibliography}{99}

\bibitem{Hastings2007}
M.~B. Hastings,
An area law for one-dimensional quantum systems,
J. Stat. Mech. (2007) P08024, \texttt{arXiv:0705.2024}.

\bibitem{AKLV2013}
I.~Arad, A.~Kitaev, Z.~Landau, and U.~Vazirani,
An area law and sub-exponential algorithm for 1D systems,
\texttt{arXiv:1301.1162} (2013).

\bibitem{VAMV2013}
K.~Van Acoleyen, M.~Mari\"en, and F.~Verstraete,
Entanglement rates and area laws,
Phys. Rev. Lett. \textbf{111}, 170501 (2013), \texttt{arXiv:1304.5931}.

\bibitem{MAAVV2016}
M.~Mari\"en, K.~M.~R. Audenaert, K.~Van Acoleyen, and F.~Verstraete,
Entanglement rates and the stability of the area law for the entanglement entropy,
Commun. Math. Phys. \textbf{346}, 35--73 (2016), \texttt{arXiv:1411.0680}.

\bibitem{ZAK2017}
Z.~Zhang, A.~Ahmadain, and I.~Klich,
Novel quantum phase transition from bounded to extensive entanglement,
Proc. Natl. Acad. Sci. U.S.A. \textbf{114}, 5142--5146 (2017), \texttt{arXiv:1606.07795}.

\bibitem{Abrahamsen2020a}
N.~Abrahamsen,
Sharp implications of AGSPs for degenerate ground spaces,
\texttt{arXiv:2003.08406} (2020).

\bibitem{Abrahamsen2020b}
N.~Abrahamsen,
Solving degenerate 2D frustration-free spin systems in sub-exponential time,
\texttt{arXiv:2004.02850} (2020).

\bibitem{AAG2022}
A.~Anshu, I.~Arad, and D.~Gosset,
An area law for 2D frustration-free spin systems,
in \textit{Proc. 54th Annual ACM SIGACT Symposium on Theory of Computing (STOC 2022)}, pp.~12--18, \texttt{arXiv:2103.02492}.

\bibitem{AFJ2023}
I.~Arad, R.~Firanko, and R.~Jain,
Area laws and tensor networks for maximally mixed ground states,
\texttt{arXiv:2310.19028} (2023).

\bibitem{Kim2023}
I.~H. Kim, M.~Levin, T.-C. Lin, D.~Ranard, and B.~Shi,
Universal lower bound on topological entanglement entropy,
Phys. Rev. Lett. \textbf{131}, 166601 (2023), \texttt{arXiv:2302.00689}.

\bibitem{OpenAI2026}
OpenAI,
A two-dimensional area law from a global spectral gap; Polynomial PEPS approximation of gapped square-grid ground states,
preprints released September 24, 2026, \texttt{github.com/openai/math} (Family~265).

\bibitem{Stottmeister2026}
A.~Stottmeister,
Sharp quantum entropy mixing rates and the operator layer cake theorem,
\texttt{arXiv:2609.39814} (September 30, 2026).

\bibitem{Kuwahara2026}
T.~Kuwahara,
The R\'enyi area law conjecture is false below $\alpha=1$ in high dimensions,
\texttt{arXiv:2610.15199} (October 2026).

\bibitem{Cao2026}
S.~Cao,
Exact pointwise-sharp small incremental mixing, universal violation of $2\|H\|\ln d$, and an equal-dimension bound for Kitaev's entangling rate,
Zenodo preprint \texttt{10.5281/zenodo.24681911} (November 30, 2026).

\bibitem{WangLemm2026}
F.~Wang and M.~Lemm,
All colored Motzkin chains are gapped for any area weight $t<1$,
\texttt{arXiv:2612.00117} (November 30, 2026).

\bibitem{Goel2026}
D.~Goel,
2D energy gaps cap hidden quantum memory and extend the entanglement area law,
Hexagon preprint \texttt{hexagon:2612.03656v2} / \texttt{10.5281/zenodo.25522791} (December 18, 2026).

\bibitem{Kitaev1997}
A.~Y. Kitaev,
Quantum computations: algorithms and error correction,
Russian Math. Surveys \textbf{52}, 1191--1249 (1997).

\bibitem{DawsonNielsen2006}
C.~M. Dawson and M.~A. Nielsen,
The Solovay--Kitaev algorithm,
Quantum Inf. Comput. \textbf{6}, 81--95 (2006), \texttt{arXiv:quant-ph/0505030}.

\bibitem{Audenaert2007}
K.~M.~R. Audenaert,
A sharp continuity estimate for the von Neumann entropy,
J. Phys. A: Math. Theor. \textbf{40}, 8127--8136 (2007), \texttt{arXiv:quant-ph/0610146}.

\end{thebibliography}
\end{document}